\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage{newtxtext,newtxmath}
\usepackage[width=6.24in,height=9.07in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{enumitem,fancyhdr}
\usepackage[hypertexnames=false,hidelinks,pdftitle={Binary quintic forms and the mean number of 5-torsion elements in class groups of quadratic fields}]{hyperref}
\usepackage{xurl}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}\newcommand{\LL}{\mathcal L}
\newcommand{\DD}{\mathcal D}\newcommand{\V}{\mathcal V}
\newcommand{\U}{\mathcal U}
\newcommand{\Cl}{\mathrm{Cl}}\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Nm}{\operatorname{N}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SL}{\mathrm{SL}}\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\disc}{\operatorname{disc}}\newcommand{\pr}{\mathrm{prim}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Hess}{\mathcal H}\newcommand{\tr}{\mathcal G}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\eM}{\mathrm e}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\newcommand{\ind}{\mathbf 1}

\newcommand{\Sp}{\mathrm{Sp}}\newcommand{\Ad}{\operatorname{Ad}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\wt}{\widetilde}
\newcommand{\cD}{\mathcal D}\newcommand{\cF}{\mathcal F}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\inv}{\operatorname{Inv}}

\newcommand{\PP}{\mathbb P}
\allowdisplaybreaks[1]
\title{Binary quintic forms and the mean number of
$5$-torsion elements in class groups of quadratic fields}

\author{Manjul Bhargava and Fatemehzahra Janbazi}

\date{December 14, 2026}
\begin{document}
\maketitle

\vspace{-.225in}
\begin{abstract}
We prove that, when real quadratic fields are ordered by discriminant,
the average size of the $5$-torsion subgroups of their class groups is
$6/5$. This confirms a new case of the Cohen--Lenstra heuristics for
real quadratic fields. We also give a new proof of Pagano's theorem that the corresponding average for imaginary quadratic fields is $2$; it is his theorem that inspired this work.

We prove these results by counting equivalence classes of irreducible integral binary quintic forms whose normalized Hessians are cubes of primitive integral binary 
quadratic forms. Our counting method combines a geometric averaging procedure on two lattices naturally associated to a binary quintic form with a two-prime equidistribution argument from homogeneous dynamics, which applies uniformly to both signatures.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a number field $K$ and integer $r\geq 1$, let $\Cl(K)[r]$ denote the subgroup of elements
of order dividing~$r$ in the ideal class group of $K$. In \cite{P},
Pagano made a significant breakthrough on the Cohen--Lenstra
heuristics \cite{CL} by showing that the average size of $\Cl(K)[5]$
over imaginary quadratic fields $K$ is $2$.\footnote{In
\cite[\S1.5]{P}, Pagano describes the role of the Cogentic system,
using an internal version of Gemini~4, in discovering and formalizing
the proof.}
The purpose of this article is to give a different interpretation
of Pagano's argument, in terms of binary quintic forms, which enables
us also to determine the corresponding average for real quadratic fields. Specifically, we prove the following theorem.

\begin{thm}\label{thm:real}
When real quadratic fields $K$ are ordered by discriminant, the mean 
size of $\Cl(K)[5]$ is~$6/5$.
\end{thm}

Theorem~\ref{thm:real} confirms a new case of the Cohen--Lenstra
heuristics. For each odd prime $\ell$, Cohen and Lenstra \cite{CL}
predicted an average of $1+1/\ell$ for $|\Cl(K)[\ell]|$ in the real
quadratic case and $2$ in the imaginary quadratic case.
Our proof of Theorem~\ref{thm:real} also yields Pagano's theorem.

\begin{thm}[Pagano \cite{P}]\label{thm:imag}
When imaginary quadratic fields $K$ are ordered by absolute discriminant,
the~mean size of $\Cl(K)[5]$ is $2$.
\end{thm}

Write $\DD^+(X)$ and $\DD^-(X)$ for the sets of discriminants $d$ of
real and imaginary quadratic fields, respectively, for which $|d|\le X$,
and write $h_5(d)=|\Cl(\Q(\sqrt d))[5]|$. Equivalently, our results are
\begin{equation}\label{eq:mainsums}
 \sum_{d\in\DD^+(X)}h_5(d)=\frac{18}{5\pi^2}X+o(X),\qquad
 \sum_{d\in\DD^-(X)}h_5(d)=\frac{6}{\pi^2}X+o(X).
\end{equation}
We use ordinary ideal classes throughout. The averages are unchanged
for narrow classes, since the kernel of the map to the ordinary
class group has order dividing two. They are also unchanged upon
restricting discriminants to any set of classes modulo a fixed
integer, provided the resulting family has positive density
(Corollary~\ref{cor:local}). \pagebreak

What difficulty arises in passing to real quadratic fields?
In an imaginary quadratic field the norm of an element is the
square of its length. In a real quadratic field it is the product
of the two real conjugates. Thus $(T,\pm T^{-1})$ has norm $\pm1$
for arbitrarily large $T$. Even in a fixed ideal, multiplication
by powers of a totally positive unit of infinite order gives
infinitely many elements of any represented nonzero norm.

We overcome this difficulty by counting marked quintics in two ways.
For the main term we mark a primitive vector in each of two lattices
and count the marks in discs away from the axes. The marks have the
expected density unless one of the lattices has a short vector.
To bound the number of such quintics we take shortest vectors as
our marks. Two identities satisfied by the quintic give a bound in
terms of their lengths, even when both norms are small in comparison
with the squares of the lengths (Section~\ref{sec:real}).

\subsection{Binary cubic and binary quintic forms}

Davenport and Heilbronn \cite{DH} proved that the corresponding
averages for $3$-torsion are $4/3$ for real and $2$ for imaginary
quadratic fields. Binary cubic forms enter this theorem in two ways.
One can count cubic fields of fundamental discriminant $d$, each
giving a pair of nontrivial cubic characters of the class group of
$\Q(\sqrt d)$. Alternatively, the composition law for binary cubic
forms \cite[\S3.4]{B1} allows one to count the elements of order
dividing $3$ themselves, as in the treatment of general quadratic orders in \cite{BV}.

The analogue of the correspondence in \cite[\S3.4]{B1} and \cite{BV} for 5-torsion yields certain special binary quintic forms. 
For a binary quintic form $f$ with ordinary integer coefficients put
\[
    \Hess(f)=\frac{f_{XY}^2-f_{XX}f_{YY}}{400}.
\]
We are interested in forms $f$ for which
\begin{equation}\label{eq:criterion}
                 \Hess(f)=q^3
\end{equation}
for a primitive integral binary quadratic form $q$. This $q$ is unique.
We write $d(f)=\disc(q)$. The usual discriminant of $f$ is $5^5d(f)^6$
and thus loses the distinction between the two signatures.

Two forms are equivalent if they differ by a substitution in $\SL_2(\Z)$.
Let $N^\pm(X)$ count equivalence classes of integral binary quintic forms
irreducible over $\Q$ satisfying \eqref{eq:criterion} with
$d(f)\in\DD^\pm(X)$. Our main counting theorem is as follows.

\begin{thm}\label{thm:count}
We have
\[
         N^+(X)=\frac{15}{\pi^2}X+o(X)
    \qquad\text{and}\qquad
         N^-(X)=\frac{3}{\pi^2}X+o(X).
\]
\end{thm}

The two counts are related to the class groups by the identities
\begin{equation}\label{eq:orbitintro}
 N^+(X)=\sum_{d\in\DD^+(X)}(5h_5(d)-1),\qquad
 N^-(X)=\sum_{d\in\DD^-(X)}(h_5(d)-1).
\end{equation}
Of the five orbits above the principal class of a real quadratic
field, the four corresponding to nontrivial elements of
$\OO_K^\times/\OO_K^{\times5}$ are \emph{irreducible} as polynomials over $\Z$. This explains
the subtraction of just one in the first formula.

\begin{samepage}
For example, the quintic
\[
 f=X^5-10X^4Y-40X^3Y^2+40X^2Y^3+70XY^4-5Y^5
\]
has $\Hess(f)=(2X^2+XY+6Y^2)^3$, and hence $d(f)=-47$.
The quadratic form represents $2$ but does not represent $1$,
as the normalized norm form of a principal ideal would. Thus the
associated ideal class is nonprincipal and $f$ is irreducible
(Section~\ref{sec:arith}).
\end{samepage}

The primitivity condition in \eqref{eq:criterion} is imposed on $q$.
The coefficients of $f$ have a common factor in a limiting proportion
of $1/30$ of the irreducible orbits in either signature
(Corollary~\ref{cor:content}).

\subsection{An outline of the proof}

The composition law has a simple description in every odd degree.
Write $d$ for a nonsquare quadratic discriminant, $\OO_d$ for the
order of discriminant $d$ in $K=\Q(\sqrt d)$, and $\pi(a)=(a-\bar a)/\sqrt d$.
Let $I$ be an invertible ideal of $\OO_d$ with $I^5=(\delta)$.
After scaling $I$ we may take $\Nm\delta>0$.
For a suitably oriented basis $e_1,e_2$ of $I$, we have
\[
                 f(X,Y)=\pi\big((e_1X+e_2Y)^5/\delta\big).
\]
Composition multiplies the ideals and the chosen generators.
Conversely, an integral quintic satisfying \eqref{eq:criterion} with
$d(f)=d$ determines the pair up to scaling. In particular, every such integral binary quintic form is necessarily classically integral, i.e., of the form
\[
f(X,Y)=t_0X^5+5t_1X^4Y+10t_2X^3Y^2
+10t_3X^2Y^3+5t_4XY^4+t_5Y^5,
\]
where \(t_0,\ldots,t_5\in\mathbb Z\).

How does one count these quintics? Pagano's idea \cite[\S1.2]{P}
is to record an ideal class $C$ together with $C^2$. The two
relations $C\cdot C=C^2$ and $C^2\cdot C^2=C^{-1}$ can then be
expressed by a pair of doubly-symmetric cubes as in \cite[\S2.5 \& \S3.5]{B1}.
A quintic already occurs in this construction. In the proof of
\cite[Proposition~3.24]{P}, Pagano obtains its six binomial
coordinates from the two cubes.

We start with the ordinary coefficients of a single quintic on
a lattice $L$. The Hessian condition gives an integral symmetric
$5$-linear form $T$. The second lattice is simply
\[
 M=\Sym^2 L/\ker\bigl(T:\Sym^2 L\longrightarrow(\Sym^3 L)^\vee\bigr).
\]
Take a fifth root of $\delta$ in $K\otimes_\Q\R$ and identify $L$
with $\delta^{-1/5}I$. Multiplication identifies $M$ with $L^2$,
where products of lattices denote the integral span of the products
of their elements. The two relations become $L^2=M$ and $M^2=\bar L$.

We mark one primitive vector $x$ in $L$ and one primitive vector $t$
in $M$. A marked quintic has five integer coordinates
\[
 v=\pi(x^2\bar t),\quad w=\pi(xt^2),\quad
 y=\Nm x,\quad s=\pi(x^3t),\quad r=\pi(x\bar t^3).
\]
For example, when $vw\ne0$ and $(v,w)=1$, the congruences on $y$ are
\[
     yv^2\equiv s^2\pmod w,\qquad
     yw^2\equiv v^2w^{-2}r^2-sr\pmod {v^3}.
\]
Apart from the nonvanishing conditions in Proposition~\ref{prop:lift},
these suffice if at nonfundamental discriminants we replace
the two lattice equalities by the inclusions $L^2\subset M$ and
$M^2\subset\bar L$. We use this enlargement in the sieve.

Put $Q=X^{1/4}$. In the main region $v,w$ have order $Q$, so the
modulus for $y$ has order $Q^4$, whereas its range has length of
order $Q^2$. Poisson summation in $y$ leaves frequencies of order
$Q^2$. The zero frequency gives the main term. After discarding
small tails we write each remaining frequency as a bounded factor
times $k$. Two more Poisson summations give a quintic in a quotient
of two integers modulo $k$. For the cancellation we prove a form of
Pagano's equidistribution theorem \cite[Theorem~5.7]{P}
(Theorem~\ref{thm:PG}).

\subsection{The passage to real quadratic fields}\label{sec:real}

How can the same exponential sum serve for both signatures?
Two choices allow the signature to enter only through a smooth weight.

First, a generator of $I^5$ fixes the position of the lattice.
Taking the unique real fifth roots in both embeddings gives
\[
                    (a^5\delta)^{-1/5}aI=\delta^{-1/5}I
                    \qquad(a\in K^\times).
\]
Thus the five orbits above an ideal class give five well-defined
lattices in the plane. No regulator occurs.

Second, we can choose the marks $x,t$ differently in the two counts.
For the main term we use large dilates of two small discs in the
positive quadrant. After normalization each pair of lattices contributes
one in the limit, uniformly when both rescaled shortest lengths are
bounded below. We choose the discs so that the change of variables
is nonsingular and the weight obtained after Fourier transformation
satisfies the hypotheses of Theorem~\ref{thm:PG}. The same argument
with discs in $\C$ replaces the incomplete Eisenstein series
of \cite[\S3.7]{P}.

It is the freedom to average over the positions of primitive vectors in the two normalized lattices, independently of their norms, that enables us to treat real and imaginary quadratic fields on the same footing. This freedom is particularly important in the real case, where a bound on the norm of a vector gives no bound on its length.

For the exceptional set the shortest vectors may point in \emph{any}
direction. Sort them by their squared lengths $Y,Z$, up to factors
of two. After interchanging the lattices if necessary and treating
vanishing coordinates separately, \eqref{eq:position} bounds either
$Yw^2/(Zv^2)$ or $|r|\sqrt Y/(Z|v|)$ away from zero. Thus the cubic
in $y/Y$ giving the rescaled discriminant has a quadratic or cubic
coefficient bounded away from zero. This gives a uniform estimate
for the zero frequency across both axes.

For the other frequencies we square a sum in two variables and
apply Poisson summation in both together. An explicit linear map
takes a shortest vector of the resulting four-dimensional lattice
to a nonzero solution of two cubic congruences. We bound the mean
inverse square of the first minimum of the lattices defined by these
congruences. Cauchy--Schwarz then retains a factor $YZ$ for every
ratio $Y/Z$, even when $v,w$ have a large common divisor. Summing
gives $O(\rho^2X)+o(X)$ nonidentity orbits for which either shortest
length is at most $\rho |d|^{1/4}$.

Finally, at fixed norms the map $(x,t)\mapsto(x^2\bar t,xt^2)$
is given up to translation by
\[
                         \mat{2}{-1}{1}{2}
\]
in the logarithms of the positive first coordinates or in the two
complex arguments. Its determinant is five. It is one-to-one on
the two real logarithms and five-to-one on the two circles.
This accounts for the factor of five in Theorem~\ref{thm:count}.

The same matrix occurs at primes of the conductor in
Section~\ref{sec:sieve}. There we count pairs of sublattices satisfying
$L^2\subset M$ and $M^2\subset\bar L$ above a fixed maximal order.
This includes square discriminants and avoids estimating the index
of the units of a real quadratic order in those of its maximal order.

\subsection{The analytic estimates}

This work was inspired by Pagano's paper~\cite{P}. Our proofs
of Theorems~\ref{thm:real} and~\ref{thm:imag} do not assume
any result of that paper. We are particularly indebted to
Pagano for the congruences, the pair of cubic polynomials
which control the Fourier coefficients, and the interpretation
of the quintic sum as a correlation on two homogeneous spaces.

A single estimate for the two cubics serves both counts. Following
Pagano, we remove a prime divisor of the modulus. We then count by
volume unless the resulting lattice has a very short vector. The
exceptional lattices contribute at most a small multiple of the
moment we wish to estimate, which we can absorb.

For the asymptotic we need the correlation of a lattice count with
a theta sum. On the first space we prove equidistribution by counting
integral $2$ by $2$ matrices and using ergodicity. On the second we
prove tightness and bound the second moment of the theta sum. It then
suffices to show that its mean tends to zero. To do this we sum first
at primes where the quintic permutes the residue field.

Why do the two averages suffice? We prove a two-prime version of Pagano's joining theorem, for which he uses 511 auxiliary primes. The main observation is that one can isolate the contribution to the entropy of the first coordinate at a single prime. Indeed, the conditional probabilities on certain unipotent orbits at one prime are determined by functions invariant under powers of the action at the other, and are therefore independent of the first coordinate. By comparing conditional entropies with and without knowledge of the first coordinate, we show that its contribution exceeds the entire possible contribution at the second prime. This yields a unipotent symmetry projecting nontrivially onto the first factor at the first prime. Reversing the action gives the opposite symmetry at the same prime. In this way we avoid having to determine the possible groups of unipotent symmetries of the second marginal and to find primes at which these groups agree. 

The two-prime version of Pagano's joining theorem that we prove (Theorem~\ref{joining}), in which only the first marginal is required to be Haar, may be of independent interest. 

\subsection{Organization of the paper}

Section~\ref{sec:arith} gives the composition law in odd degree
and proves \eqref{eq:orbitintro}. In Section~\ref{sec:second} we
construct both lattices from a quintic and introduce the five
coordinates. Section~\ref{sec:cong} gives the congruences on these
coordinates, assuming local fundamentality at the primes dividing
both cubic values.

In Section~\ref{sec:weight} we choose the weights and state the two
estimates for removing the marks. Section~\ref{sec:cusp} reduces
the estimate for the cusps to a count in boxes. Section~\ref{sec:boxes}
bounds this count uniformly for norms of either sign.
Section~\ref{sec:sieve} treats nonmaximal orders, including those
in the split algebra.

Section~\ref{sec:bulk} derives the quintic exponential sums and applies
equidistribution. In Section~\ref{sec:density} we compute the local
densities. In Section~\ref{sec:finish} we remove the marks and prove
the main theorems and two corollaries.

Appendix~\ref{cubics} proves the inverse moment for the paired
cubics. Appendix~\ref{app:bounds} deduces the Fourier estimates for
unequal lengths used in Sections~\ref{sec:boxes} and~\ref{sec:bulk}.
Appendix~\ref{app:join} proves the two-prime joining theorem, which
Appendix~\ref{app:equid} applies to prove Theorem~\ref{thm:PG}.

\section{A composition law for binary forms of odd degree}\label{sec:arith}

For an odd integer $n\ge3$ and a binary form $f$ of degree $n$, write
\[
 \Hess_n(f)=\frac{f_{XY}^2-f_{XX}f_{YY}}{n^2(n-1)^2}.
\]
Let $d$ be a nonsquare quadratic discriminant. Denote by $\V_n(d)$
the set of integral binary forms of degree $n$ satisfying
\begin{equation}\label{eq:H}
          \Hess_n(f)=q^{n-2}
\end{equation}
for a primitive integral quadratic form $q$ of discriminant $d$.
The group $\SL_2(\Z)$ acts on this set by substitution.

\begin{thm}\label{thm:arithmetic}
There is a natural bijection between $\SL_2(\Z)$-orbits on $\V_n(d)$
and equivalence classes of pairs
\begin{equation}\label{eq:pairs}
  (I,\delta),\qquad I^n=\delta\OO_d,\qquad
             (I,\delta)\sim(cI,c^n\delta),
\end{equation}
where $I$ is an invertible fractional $\OO_d$-ideal and
$\delta,c\in\Q(\sqrt d)^\times$. In particular, the orbits form an
abelian group $\tr_n(d)$ sitting in the exact sequence
\[
  1\longrightarrow \OO_d^\times/\OO_d^{\times n}
  \longrightarrow \tr_n(d)
  \longrightarrow \Pic(\OO_d)[n]\longrightarrow 1 .
\]
If $n$ is prime and $d$ is fundamental, the identity is the only
orbit of forms reducible over $\Q$.
\end{thm}

For $n=3$ the normalized Hessian of $t_0X^3+3t_1X^2Y+3t_2XY^2+t_3Y^3$
has coefficients
\[
     t_1^2-t_0t_2,\qquad t_1t_2-t_0t_3,\qquad t_2^2-t_1t_3.
\]
Thus we recover the projective binary cubic correspondence of
\cite[Theorem~13 and Corollary~14]{B1}, up to conjugating the ideal.
For ordinary integral forms, the divisibilities required to define
the symmetric tensor will follow from the Hessian condition.

\subsection{The Hessian condition}

On $K=\Q(\sqrt d)$ and $K\otimes_\Q\R$ put
\[
 \pi(z)=\frac{z-\bar z}{\sqrt d},\qquad
 [u,v]=\pi(u\bar v),\qquad \Nm z=z\bar z ,
\]
where the bar denotes conjugation. We take $\Im\sqrt d>0$ for $d<0$
and $\sqrt d=(\sqrt d,-\sqrt d)$ in the two embeddings for $d>0$.
The norm of an element is signed, whereas the norm of a fractional
ideal is positive.

\begin{lemma}\label{lem:rank}
Suppose $q=aX^2+BXY+CY^2$ has discriminant $d$ and put
$\omega=(B+\sqrt d)/2$. A binary form $f=\sum_{i=0}^n
\binom ni t_i X^{n-i}Y^i$ over $\Q$ satisfies \eqref{eq:H}
if and only if
\begin{equation}\label{eq:power}
 f=\pi\big(g(X+\bar\omega Y/a)^n\big),\qquad
             \Nm g=a^n
\end{equation}
for some $g\in K$. Equivalently,
\begin{equation}\label{eq:rec}
 a t_{i+2}=B t_{i+1}-C t_i\quad(0\le i\le n-2),\qquad
                    t_1^2-t_0t_2=a^{n-2}.
\end{equation}
In either description, $g=\omega t_0-a t_1$.
\end{lemma}
\begin{proof}
Take the two factors of $q$ as coordinates over $K$. The Hessian
is then a nonzero multiple of $(XY)^{n-2}$, since a substitution
introduces the square of its determinant. Write the transformed form
as $\sum c_iX^{n-i}Y^i$ and let $k$ be least with $c_k\ne0$.
If $0<k<n$, the first term of the unnormalized Hessian at $X=1$
is $(n-1)k(n-k)c_k^2Y^{2k-2}$, of even order, whereas $n-2$ is odd.
Since $k=n$ would give zero Hessian, $c_0\ne0$.

For $2\le j<n$ the coefficient of $Y^{j-2}$ vanishes. It equals
$-n(n-1)j(j-1)c_0c_j$ plus terms in the preceding coefficients.
Thus $c_0,\ldots,c_{n-1}$ agree successively with the coefficients
of $c_0(X+\lambda Y)^n$, where $\lambda=c_1/(nc_0)$. The form is
therefore $c_0(X+\lambda Y)^n+bY^n$ with $b\ne0$. Its Hessian
forces $\lambda=0$.

Returning to the conjugate factors $X+\bar\omega Y/a$ and
$X+\omega Y/a$ of $q/a$ gives \eqref{eq:power} by rationality,
since the Hessian is $(\Nm g/a^n)q^{n-2}$. Expansion gives
$g=\omega t_0-a t_1$ and the recurrence in \eqref{eq:rec}.
Using the recurrence at $i=0$ gives
$\Nm g=a^2(t_1^2-t_0t_2)$. Conversely, the two initial values
and the recurrence determine the form.
\end{proof}

For $n=5$ the discriminant of $AX^5+BY^5$ is $5^5(AB)^4$.
In \eqref{eq:power} we have $AB=-a^5/d$ and the substitution
has determinant $\sqrt d/a$, giving
$\disc(f)=5^5(a^5/d)^4(\sqrt d/a)^{20}=5^5d^6$.
For nonzero square $d$ the same argument applies in the split
algebra after choosing $a\ne0$. For $d=0$ take $q$ proportional
to $Y^2$. If $c_0\ne0$ the preceding comparison through $j=5$
forces zero Hessian. Otherwise $2k-2=6$, so $Y^4\mid f$ in these
coordinates and $\disc(f)=0$.

\begin{lemma}\label{lem:integral}
If $q$ is primitive and integral, and $f$ in Lemma~\ref{lem:rank}
takes integral values at $(1,0),(0,1),(1,1)$, then every $t_i$
is an integer. Moreover, with $I_0=(a,\omega)$,
\[
            t_0,\ldots,t_n\in\Z\quad\Longleftrightarrow\quad
                                g\in I_0^n .
\]
\end{lemma}
\begin{proof}
At each prime $\ell$ one of the three vectors gives a unit value
of $q$, by primitivity. Taking it first in a unimodular basis makes
$a$ a unit and $t_0$ integral at $\ell$. By \eqref{eq:rec},
\[
                 a t_1^2-Bt_0t_1+C t_0^2=a^{n-1}.
\]
Hence $t_1$ is integral, and the recurrence gives the rest.
As entries of a symmetric multilinear form, the $t_i$ remain
integral on changing back, even at the primes dividing $n!$.

Multiplying generators and using $(a,B,C)=1$ gives
$I_0\bar I_0=a\OO_d$. The $t_i$ are the values of $\pi$ on
additive generators of $g\bar I_0^n/a^n=gI_0^{-n}$.
For $z=A+B'\omega$ we have $\pi(z)=B'$ and
$\pi(\omega z)=A+BB'$. Thus $\pi$ is integral on this fractional
ideal exactly when the ideal lies in $\OO_d$, as required.
\end{proof}

\subsection{The bijection and the group law}

Given \eqref{eq:pairs}, scale by $\sqrt d$ if $\Nm\delta<0$.
Since $n$ is odd we now have $\Nm\delta=A^n$ with $A=\Nm I$.
Choose a basis $e_1,e_2$ of $I$ with $[e_1,e_2]=A$ and set
\begin{equation}\label{eq:frompair}
        q=\frac{\Nm(e_1X+e_2Y)}{A},\qquad
        f=\pi\big((e_1X+e_2Y)^n/\delta\big).
\end{equation}
Local principality gives primitivity of $q$, and its discriminant
is $d$. The tensor entries of $f$ are integral since $I^n=(\delta)$.
Any scaling preserving positivity of $\Nm\delta$ has positive norm,
so preserves orientation. Thus \eqref{eq:frompair} defines an orbit.

Choose the basis with $a=\Nm(e_1)/A>0$ and write $q=(a,B,C)$.
Scaling by $a/e_1$ gives the basis $a,\bar\omega$, since the second
vector then has trace $B$ and difference from its conjugate $-\sqrt d$.
In these coordinates \eqref{eq:frompair} becomes \eqref{eq:power}
with $g=\bar\delta$ for the scaled generator $\delta$.

Conversely, given $f\in\V_n(d)$, first arrange $a>0$ by a proper
substitution. Indeed $q$ is indefinite for $d>0$ and positive definite
for $d<0$, the latter by $\Nm g=a^n$. By Lemma~\ref{lem:integral}
and equality of ideal norms, $I_0^n=(g)$. Thus
\[
                  (I,\delta)=\big((a,\bar\omega),\bar g\big)
\]
gives $f$. The preceding normalization takes any pair giving these
coefficients to this very pair, proving uniqueness up to scaling.

Multiplying pairs componentwise gives the group law. Projection
onto $\Pic(\OO_d)[n]$ is surjective by definition. Over the identity
we may take $I=\OO_d$, leaving a unit modulo $n$th powers of units.
This proves the exact sequence.

One can also compose directly on the coefficients. Make the two Hessian
roots concordant by proper substitutions, writing them as
\[
               (a,B,a'C),\quad (a',B,aC),\qquad
                     a,a'>0,\quad (a,a')=1 .
\]
Fix $a$. For the second quadratic form choose a vector giving a
unit at each prime of $a$, move it into the positive cone by adding
multiples of the common modulus, and divide out its content.
Complete it to a proper basis. The middle coefficients have the
same parity and $(a,a')=1$, so shears make them equal.
If the two forms have binomial coordinates $s_i,t_i$, their
product under composition has Hessian root $(aa',B,C)$ and coordinates
\begin{align*}
 u_0&=B s_0t_0-a s_1t_0-a's_0t_1,\\
 u_1&=C s_0t_0-s_1t_1,\\
 aa'u_{i+2}&=B u_{i+1}-C u_i \qquad(0\le i\le n-2).
\end{align*}
Indeed $(a,\omega)(a',\omega)=(aa',\omega)$ and
\[
       (\omega s_0-a s_1)(\omega t_0-a't_1)
                          =\omega u_0-aa'u_1 .
\]
In particular every division in this rule is exact.

\subsection{Reducibility}

Take $n=p$ an odd prime. By \eqref{eq:power}, reducibility of $f$
implies reducibility of $X^p-\bar g/g$ over $K$. The product of
the roots of a proper monic factor of degree $j$ has $p$th power
$(\bar g/g)^j$. As $(j,p)=1$, both $g\bar g=a^p$ and $\bar g/g$
are $p$th powers in $K$. So is their quotient $g^2$, hence also
$g$ and $\delta=\bar g$ since $p$ is odd. Conversely, if $\delta$
is a $p$th power, a nonzero rational multiple of a $p$th root
belongs to $I$ and gives a rational zero of $f$.

For fundamental $d$, unique factorization of ideals now implies that
the only reducible orbit is the identity. This completes the proof of
Theorem~\ref{thm:arithmetic}. At $p=5$, the kernel in the exact sequence
has order five for real fields and one for imaginary fields, including
the two exceptional unit groups. This proves \eqref{eq:orbitintro}.

\begin{remark}
For $n=5$ the stabilizer of $f$ in $\SL_2(\Z)$ is trivial.
Indeed it preserves $q$, so acts by multiplication by a norm-one
element of $K$. To see this, divide the isometry by its value at
$1$. It then fixes $1$ and, by orientation, its orthogonal line
pointwise. By independence of the two powers in \eqref{eq:power},
the multiplier is a fifth root of unity in $K$, necessarily $1$.
Thus no stabilizer weight occurs in counting primitive vectors.
\end{remark}

\section{The two binary lattices of a binary quintic}\label{sec:second}

We now take $n=5$ and construct both lattices from the quintic.

\subsection{The second lattice}

Let $f\in\V_5(d)$, $q=yX^2+BXY+CY^2$ and $L=\Z^2$ with
basis $x,x'$. Write $f=\sum_{i=0}^5\binom5i t_iX^{5-i}Y^i$.
Let $T$ be the integral symmetric $5$-linear form taking the
value $t_i$ on $5-i$ copies of $x$ and $i$ copies of $x'$.
Consider the contraction
\[
       \Sym^2L\longrightarrow(\Sym^3L)^\vee,\quad
       v\longmapsto T(v,\,\cdot\,).
\]
Its columns are $(t_i,t_{i+1},t_{i+2},t_{i+3})^t$, $0\le i\le2$.
By \eqref{eq:rec} the first $2$ by $2$ minor is $-y^3$ and the
primitive vector $(C,-B,y)$ generates the kernel. This gives a
binary lattice
\begin{equation}\label{eq:quot}
               M=\Z^3/\Z(C,-B,y).
\end{equation}
Write $e,h,j$ for the images of the three basis vectors. Orient $M$
so that its determinant pairing has
\begin{equation}\label{eq:brackets}
                 [e,h]=y,\quad [e,j]=B,\quad [h,j]=C.
\end{equation}
The symmetric bilinear forms
\[
                   H=T(x,\,\cdot\,,\,\cdot\,),\qquad
                   J=T(x',\,\cdot\,,\,\cdot\,)
\]
on $\Sym^2L$ descend to $M$, by definition of the kernel. Their
matrices on the pair $e,h$ are
\[
       \mat{t_0}{t_1}{t_1}{t_2},\qquad
       \mat{t_1}{t_2}{t_2}{t_3}.
\]
Let $A$ be the rational endomorphism of $M\otimes\Q$ taking $e$ to $h$
and $h$ to $j=(Bh-Ce)/y$. The recurrence says that $A$ is self-adjoint
for $H$ and $J=HA$. In a basis of bracket one, the columns
$e,h$ have determinant $y$, so $\det H=-y^3/y^2=-y$.
Since $\Tr A=B/y$ and $\det A=C/y$, we obtain
\begin{equation}\label{eq:determinants}
     -\det(XH+YJ)=q(X,Y),\qquad
     -\det(Ht,Jt)=y[t,At]=q'(t),
\end{equation}
where $q'$ is an integral quadratic form on $M$. In the last expression
the two covectors are written as columns in the dual basis.
In any basis of bracket one, the discriminant of $y[t,At]$
is $y^2((\Tr A)^2-4\det A)=d$. This calculation will also
apply to the enlarged lattices below.

\begin{prop}\label{prop:second}
Let $f$ correspond to $(I,\delta)$ with $\Nm\delta>0$.
Choosing a fifth root of $\delta$ in $K\otimes_\Q\R$ identifies
the lattices, determinant pairings and quadratic forms with
\[
        L=\delta^{-1/5}I,\qquad M=L^2,\qquad
        [a,b]=\pi(a\bar b),\qquad q(a)=\Nm a,\quad q'(b)=\Nm b .
\]
We have
\[
       L^5=L\bar L=M\bar M=\OO_d,\qquad M^2=\bar L.
\]
In particular, $q'$ is primitive of discriminant $d$. The two integral
trilinear forms on $L,L,M$ and $M,M,L$, respectively, are
\[
          (a,b,t)\longmapsto[ab,t],\qquad
          (t,t',a)\longmapsto\pi(att').
\]
\end{prop}
\begin{proof}
Multiplication by $\delta^{-1/5}$ gives a basis $x,x'$ of bracket
one in \eqref{eq:frompair}, with $f=\pi((xX+x'Y)^5)$. Since
$I\bar I=(\Nm I)\OO_d$, we have $L\bar L=L^5=\OO_d$. The generators
$x^2,xx',(x')^2$ of $L^2$ have precisely the relation \eqref{eq:quot}
and brackets \eqref{eq:brackets}. They identify $M$ with $L^2$ and
$A$ with multiplication by $x'/x=(B-\sqrt d)/(2y)$. Thus
$y[t,At]=\Nm t$, the norm form on $I^2$ divided by $(\Nm I)^2$,
which is primitive. The two trilinear forms follow from the bracket
on $M$ and contraction with $T$.
\end{proof}

Real fifth roots are unique in $\R\times\R$. In $\C$ a different
choice replaces $(L,M)$ by $(\xi L,\xi^2M)$ with $\xi^5=1$.
Conversely, if $aI=bI'$ for two such normalizations, a common
nonzero vector gives $a/b\in K^\times$. Thus $L$, up to these
rotations, determines the class of the pair in \eqref{eq:pairs}.

\subsection{Marked forms and the enlargement for the sieve}

Mark primitive vectors $x\in L$ and $t\in M$, retaining their signs.
Complete them to oriented bases $(x,x')$ and $(t,t')$. Denote the
two quadratics in these bases by $(y,B,C)$ and $(z,B',C')$.
Provided $yz\ne0$, the requirements
\begin{equation}\label{eq:strip}
               -|y|<B\le |y|,\qquad -|z|<B'\le |z|
\end{equation}
make the completions unique, since shears change $B,B'$ by
multiples of $2y,2z$, respectively.

For the sieve we allow any nonzero quadratic discriminant $d$.
For square $d$ use $\Q\times\Q$ with conjugation interchanging
the factors and square root $(\sqrt d,-\sqrt d)$. Take any
integral $q=(y,B,C)$ of discriminant $d$ with $y\ne0$, possibly
imprimitive, and integral $t_i$ satisfying \eqref{eq:rec}. Mark the first basis vector $x$
of $L$. In the rational plane with basis $e,h$ and $[e,h]=y$
define $j,A,H,J$ as above. Include in the data a lattice $M$ of
bracket one containing $e,h,j$ on which $H,J$ are integral, and a
primitive $t\in M$ with $z=q'(t)\ne0$. With \eqref{eq:strip} imposed,
call this an \emph{enlarged marked form}. Locally we take shear
classes in place of strips.

By \eqref{eq:brackets}, $e,h,j$ span a sublattice of index
$\gcd(y,B,C)$ in $M$. Thus for primitive $q$ we recover the
original construction. In general, put $g=\omega t_0-yt_1$
with $\omega=(B+\sqrt d)/2$ and set
\[
              x=g^{1/5},\quad x'=x\bar\omega/y,\quad L=\Z x+\Z x'.
\]
For $d<0$, $y>0$ by the norm equation. In either signature
$\Nm x=y$, $[x,x']=1$ and $f=\pi((xX+x'Y)^5)$ by the recurrence.
We again realize $M$ in the same real algebra by sending $e,h$ to
$x^2,xx'$. Consequently the trilinear forms in
Proposition~\ref{prop:second} are still integral and
\begin{equation}\label{eq:inclusions}
                         L^2\subset M,\qquad M^2\subset\bar L.
\end{equation}
Indeed $[tt',\bar x]=\pi(xtt')$ and $\bar L$ is self-dual
for the bracket. Conversely, the actual lattices and their marks
recover the bases by \eqref{eq:strip} and the quintic by the
formula above, hence determine the enlarged marked form.

\subsection{Five coordinates}

Write
\begin{align}
       \alpha=x^2\bar t&=(u+v\sqrt d)/2,&
       \beta=xt^2&=(u'+w\sqrt d)/2,\label{eq:alpha}\\
       s&=\pi(x^3t),& r&=\pi(x\bar t^3).\nonumber
\end{align}
To compute these quantities integrally put
\[
 v=[e,t],\quad k=-[h,t],\quad m=-[j,t],\qquad
 w=H(t,t),\quad l'=-J(t,t).
\]
Then
\begin{equation}\label{eq:coordinates}
  s=H(e,t),\qquad r=vl'-kw,\qquad u=Bv+2yk,\qquad u'=Bw+2yl'.
\end{equation}
These identities follow by substituting $x'/x=\bar\omega/y$.
We have also
\[
  yt=ke+vh,\quad vj=Bt-me,\quad ym=Bk+Cv,\quad z=k^2+vm .
\]
Taking norms and using $\alpha\beta=zx^3t$ and
$\alpha\bar\beta=yx\bar t^3$ gives
\begin{align}
 u^2-dv^2&=4y^2z,&(u')^2-dw^2&=4yz^2,\label{eq:norm}\\
 uw&=zs-yr,&u'v&=zs+yr.\label{eq:pluecker}
\end{align}
Squaring and subtracting gives $zv^2-yw^2=sr$. Taking the
determinant of $H$ on $e,t$ and expanding
$\pi((\alpha+\bar\alpha)x^3t)$, respectively, gives
\begin{equation}\label{eq:missing}
          t_0w=s^2-yv^2,\qquad y^2w=us-zt_0 .
\end{equation}

When $vw\ne0$, the five integers $v,w,y,s,r$ therefore determine
\begin{equation}\label{eq:five}
 z=\frac{yw^2+sr}{v^2},\quad u=\frac{zs-yr}{w},\quad
 u'=\frac{zs+yr}{v},\quad
 d=\frac{u^2-4y^2z}{v^2}=\frac{(u')^2-4yz^2}{w^2}.
\end{equation}
Conversely, given real coordinates with $vwyzd\ne0$, form
$\alpha,\beta$ by \eqref{eq:alpha} and put
\begin{equation}\label{eq:recover}
                x^5=\alpha^2\beta/z^2,\qquad
                         t=\bar\alpha/\bar x^2 .
\end{equation}
By \eqref{eq:norm}, $\Nm(\alpha^2\beta/z^2)=y^5$, so $\Nm x=y$
and $\Nm t=z$. Also $xt^2=x^5\bar\alpha^2/y^4=\beta$, and
\eqref{eq:pluecker} recovers $s,r$. Hence the marks at infinity
are determined up to $(x,t)\mapsto(\xi x,\xi^2t)$ with $\xi^5=1$.

\section{The congruences for marked quintics}\label{sec:cong}

We give an inverse to the five coordinates. The congruences are
those of \cite[(3.23)--(3.24)]{P}.

\subsection{An explicit basis for the second lattice}\label{sec:inverse}

\begin{prop}\label{prop:lift}
Suppose $v,w,y,s,r\in\Z$, $vwy\ne0$, $(v,w)=1$, and $z,d$ as
given by \eqref{eq:five} are nonzero. There exists an enlarged
marked form with these five coordinates if and only if
\begin{equation}\label{eq:lift}
           yv^2\equiv s^2\pmod w,\qquad
           yw^2\equiv v^2w^{-2}r^2-sr\pmod {v^3}.
\end{equation}
In that event it is unique in the strips \eqref{eq:strip}. The
corresponding local assertion, up to shears, holds at every prime
at which at least one of $v,w$ is a unit.
\end{prop}

\begin{proof}
The first congruence follows from \eqref{eq:missing}. For the second,
use $z\equiv k^2\bmod v$ and $r\equiv-kw\bmod v$ in $zv^2=yw^2+sr$.

Conversely, the second congruence makes $z$ integral with
$z\equiv w^{-2}r^2\bmod v$. Thus
\[
 w^2(zs+yr)\equiv r(sr+yw^2)\equiv0\pmod v,\qquad
 v^2(zs-yr)\equiv r(s^2-yv^2)\equiv0\pmod w .
\]
Hence $u,u'$ are integral. The two expressions for $d$ agree and
have coprime denominators, so $d$ is integral.

Choose $av+bw=1$. Since $u'v-uw=2yr$, the simultaneous conditions
$Bv\equiv u,\ Bw\equiv u'\bmod 2y$ amount to
$B\equiv au+bu'\bmod 2y$. They give integral $k,l'$ by
\eqref{eq:coordinates}. As $u=Bv+2yk$, \eqref{eq:norm} gives
$4y\mid(B^2-d)v^2$ and similarly $4y\mid(B^2-d)w^2$. Thus
$C=(B^2-d)/(4y)$ is integral.
Also $r=vl'-kw$, so $m=(z-k^2)/v$ is integral. Substitution in
\eqref{eq:norm} gives $ym=Bk+Cv$.

In the rational plane with $[e,t]=v$ we must have
\[
 h=(yt-ke)/v,\qquad j=(Bt-me)/v,\qquad Ae=h,\quad Ah=j.
\]
Then $yA^2=BA-C$. Define $H$ on $e,t$ by the matrix
\[
           \mat{(s^2-yv^2)/w}{s}{s}{w}.
\]
Its determinant in a basis of bracket one is $-y$. We have
\[
 At=\frac{(ky+Bv)t-ze}{yv},\qquad
 H(Ae,t)-H(e,At)=\frac{y^2w-us+zH(e,e)}{yv}=0
\]
since multiplying the last numerator by $w$ gives
$y(yw^2+sr-zv^2)$. Thus $J=H(A\,\cdot\,,\,\cdot\,)$ is symmetric,
$J(t,t)=-l'$ and $y[t,At]=z$.

To recover $M$, choose $c$ by $cw\equiv s\bmod v$ and set
\[
                   \eta=(ct-e)/v,\qquad M=\Z t+\Z\eta .
\]
Indeed any such completion has $e=ct-v\eta$. Pairing with $t$
under $H$ forces the congruence, and adding a multiple of $v$ to
$c$ just shears the basis. Write
\[
 H=\mat{w}{b_0}{b_0}{c_0},\qquad J=\mat{-l'}{b_1}{b_1}{c_1}.
\]
By \eqref{eq:determinants},
\[
 vb_0=cw-s,\quad wc_0=b_0^2-y,\quad wb_1=-z-b_0l',
 \quad wc_1=-B+c_0l'+2b_0b_1.
\]
At every prime of $v$, $b_0$ is integral by the choice of $c$
and the other entries are integral since $w$ is a unit.
The second coordinates of $h,j$ are $k,m$. Their first coordinates
are integral in turn by $H(h,t)=J(e,t)$ and $H(j,t)=J(h,t)$.
Away from $v$ we have the basis $e,t$. Here $h,j$ are integral,
as is $H$ by \eqref{eq:lift}, and the entries of $J$ are
$H(h,e),H(h,t),-l'$.

By self-adjointness the six numbers $t_i=H(e,A^ie)$ are
\[
   H(e,e),\ H(e,h),\ H(h,h),\ H(h,j),\ H(j,j),\ J(j,j).
\]
They are integral and satisfy \eqref{eq:rec} by $yA^2=BA-C$
and $\det(H|_{e,h})=-y^3$. This gives the required quintic.
The two shear classes are unique, also locally at $2$ and $5$.
\end{proof}

\subsection{Primes dividing both cubic coordinates}\label{sec:common}

An integer $d$ is fundamental at an odd prime $\ell$ if
$\ell^2\nmid d$, and at $2$ if $d\equiv1\bmod4$ or
$d\equiv8,12\bmod16$. Write
\[
 g=\gcd(v,w)>0,\quad g_1=\prod_{\ell\mid(g,yz)}\ell^{v_\ell(g)},
 \quad g_2=g/g_1,\quad v_1=v/g,\quad w_1=w/g.
\]

\begin{lemma}\label{lem:common}
Let an enlarged marked form with $vwyz\ne0$ be given, and suppose
$d$ is fundamental at every prime dividing $g$. Then $g_1$ is
squarefree, $(g_1,g_2v_1w_1)=1$, $g_1\mid\gcd(y,z)$ and
$g_1^2g_2\mid\gcd(s,r)$. The five coordinates determine the
form uniquely in the strips.
\end{lemma}
\begin{proof}
Suppose $d$ is fundamental at $\ell$, whether or not $\ell\mid g$.
Let $O$ be the maximal order of the local quadratic algebra.
Both norm forms are primitive over $\Z_\ell$ by their discriminant.
At two, for instance, even coefficients would give $d/4\equiv0,1\bmod4$.

As in Lemma~\ref{lem:integral}, temporarily choose a basis of
bracket one for $L$ in which $y$ is a unit. Write $y,B,C,t_i$
for the coefficients in this basis. With $\omega=(B+\sqrt d)/2$, put
\[
 \gamma=\omega t_0-yt_1,\qquad a=\gamma/y^2,\qquad
 a'=a\bar\omega/y,\qquad \epsilon=\gamma/a^5 .
\]
By \eqref{eq:rec}, $\Nm\gamma=y^5$. Thus $\Nm a=y$ and $\epsilon$
is a unit of norm one. Since $[a,a']=1$, the elements $a,a'$ form
a basis of $O$, and the quintic is $\pi(\epsilon(aX+a'Y)^5)$.
Return to the marked basis by the inverse substitution, still
writing $a,a'$ for the resulting basis of $O$. Their three products
span $O$, so the second lattice is also $O$. Contraction with
the first mark gives $H(b,c)=\pi(\epsilon abc)$ on this lattice.

Thus for the original marks $a,t$ we have
\begin{equation}\label{eq:localparam}
 y=\Nm a,\quad z=\Nm t,\quad
 \alpha=a^2\bar t,\quad \beta=\epsilon at^2 .
\end{equation}
Conversely, any primitive $a,t\in O$ of nonzero norms and any
norm-one unit $\epsilon$ give a marked form in this way. Completing
the marks to bases of bracket one amounts to choosing the two shears.

For fixed $y,z,\alpha,\beta$ the ambiguity is precisely
\begin{equation}\label{eq:redundancy}
 (a,t,\epsilon)\longmapsto(\lambda a,\lambda^2t,\lambda^{-5}\epsilon),
 \qquad\lambda\in O^\times,\quad\Nm\lambda=1 .
\end{equation}
Indeed $t=\bar\alpha/\bar a^2$ and $\epsilon=\beta/(at^2)$, so
replacing $a$ by $\lambda a$ forces these changes. Since $\lambda^5$
is a unit, so is $\lambda$, even in the split algebra. Multiplying
the complementary vectors by $\lambda,\lambda^2$ preserves the marked
form. Thus \eqref{eq:five} gives uniqueness at all primes of $g$.
Elsewhere use Proposition~\ref{prop:lift}. The strips give global
uniqueness.

Now let $\ell\mid g_1$. Both $\alpha,\beta$ reduce to scalars
of zero norm, hence vanish in $O/\ell O$. In a field this
contradicts primitivity, and in the split algebra a nonzero
component of $a$ forces both components of $t$ to vanish.
Thus $\ell$ ramifies. At the ramified prime the valuations of
$a,t$ are at most one, and both must equal one for the cubic
products to vanish modulo $\ell O$. Hence $\ell$ divides $y,z$
exactly once. Each cubic product divided by $\ell$ reduces to a
nonzero nilpotent, so $\ell$ divides $v,w$ exactly once as well.
Since $s=\pi(\epsilon a^3t)$ and $r=\pi(\bar\epsilon a\bar t^3)$,
both are divisible by $\ell^2$, also at two. In any completion $t,\eta$,
write $e=ct-v\eta$. Then $s=cw-vH(t,\eta)$ and $r=vl'-kw$,
so $g\mid\gcd(s,r)$.
\end{proof}

Under the hypotheses of Lemma~\ref{lem:common} write
\[
 y=g_1 y_1,\quad z=g_1 z_1,\quad s=g_1^2g_2s_1,\quad r=g_1^2g_2r_1.
\]
For the upper bounds we need the congruences of
\cite[Proposition~C.19]{P}. We have
\begin{align}
 z_1v_1^2-y_1w_1^2&=g_1s_1r_1,\label{eq:base}\\
 y_1&\equiv g_1v_1^{-2}s_1^2\pmod {w_1},\nonumber\\
 y_1&\equiv g_1(v_1^2w_1^{-4}r_1^2-w_1^{-2}s_1r_1)\pmod {v_1^3}.
 \label{eq:two-basic}
\end{align}
Indeed $zv^2-yw^2=sr$ gives \eqref{eq:base}. In the preceding
completion put $k'=-H(t,\eta)$. Then $y=(k')^2-wH(\eta,\eta)$
and $s/g=cw_1+v_1k'$ give the first congruence.
Similarly $z=k^2+vm$ and $r/g=v_1l'-w_1k$ give
$z_1\equiv g_1w_1^{-2}r_1^2\bmod v_1$, whence the second
by \eqref{eq:base}. In both steps $(g_1,v_1w_1)=1$.

Set $b_0=g_2/(2,g_2)$. There are units $a_0,\xi$ modulo $b_0^2$
for which
\begin{align}
 y&\equiv a_0^2,& z&\equiv a_0^2\xi^2,\nonumber\\
 s/g&\equiv a_0(\xi^{-1}w_1+v_1),&
 r/g&\equiv a_0\xi(\xi v_1-w_1)
                   \pmod {b_0^2}.\label{eq:units}
\end{align}
Take $a_0=u'/(2z)$, $a_0\xi=u/(2y)$ locally at primes of $b_0$.
Equation~\eqref{eq:norm} gives the two squares and
\eqref{eq:pluecker} gives the other assertions. When $2\mid g_2$
both traces are even, and dividing their squares by four accounts
for the smaller modulus. The traces themselves need not be divisible
by $g_2$. For $L=M=\Z[i]$ and $x=t=2+3i$ we have $g_2=3$ and
$\alpha=26+39i$, $\beta=-46+9i$.

\subsection{Finitely many local conditions}\label{sec:shape}

Let $v,w,y,s,r\in\Z_\ell$ with $\ell\mid(v,w)$, and compute
$z,d$ by \eqref{eq:five}. Suppose $vwyzd\ne0$ and $d$ is
fundamental at $\ell$. A local lift exists if and only if
\[
 (v_\ell(y),v_\ell(z))=(0,0)
 \quad\text{or}\quad
 (v_\ell(y),v_\ell(z))=(1,1)\ \text{and}\ \ell\mid d .
\]
Necessity follows from the proof of Lemma~\ref{lem:common}.
Conversely, $u,u'$ are integral by \eqref{eq:norm}, so $\alpha,\beta$
lie in $O$ by their traces and norms. Put
\begin{equation}\label{eq:localinverse}
 a=\beta/z,\qquad t=\bar\alpha/\bar a^2,\qquad
 \epsilon=\beta/(at^2)=\bar t/t .
\end{equation}
Their norms are $y,z,1$. In the first case all three are units.
In the second, normalize the ramified valuation by
$\operatorname{ord}(\ell)=2$. Then $\alpha,\beta$ have valuation
three, so $a,t,\epsilon$ have valuations $1,1,0$, respectively,
even at two. Thus $a,t$ are primitive and \eqref{eq:localparam}
gives the lift. Indeed $\alpha\beta=z\epsilon a^3t$ and
$\alpha\bar\beta=y\bar\epsilon a\bar t^3$ recover $s,r$.

For fixed valuations of $v,w$ these tests involve only finitely
many residue classes. Where $v$ or $w$ is a unit, \eqref{eq:five}
and Proposition~\ref{prop:lift} suffice regardless of the valuation of $y$.

Fix $5<G<P$ and $R_0>1$. Require $g_1,g_2\le G$, fundamentality
at primes through $P$ and $P$-smooth parts $a,b\le R_0$ of
$v_1,w_1$, respectively. Write $v=gaU$, $w=gbV$, with $U,V$
coprime and prime to all primes through $P$. For fixed
$g_1,g_2,a,b$ the tests at these primes, including $\ell\mid yz$
for $\ell\mid g_1$ and $\ell\nmid yz$ for $\ell\mid g_2$, give a
finite disjoint union of classes of $(U,V,y_1,s_1,r_1)$ modulo a fixed $P$-smooth integer
$M_0$. At the other primes \eqref{eq:lift} becomes
\begin{align}
 y_1&\equiv g_1(aU)^{-2}s_1^2\bmod V,\label{eq:two}\\
 y_1&\equiv g_1\big((aU)^2(bV)^{-4}r_1^2-
                        (bV)^{-2}s_1r_1\big)\bmod U^3.\nonumber
\end{align}
Conversely, combine the local classes of $B$ modulo $2y$ by the
Chinese remainder theorem. Replacing $B$ by $B+2ny$ sends
$h,j,J$ to $h+ne,j+2nh+n^2e,J+nH$, preserving the tests.
In each local completion $e=ct-v\eta$. Combining the classes of
$c$ modulo $v$ gives a global basis $t,\eta$, where $\eta=(ct-e)/v$.
Since $[e,t]=v\ne0$, the vectors $e,t$ form a rational basis.
In this basis the formulas in the proof of Proposition~\ref{prop:lift}
determine $h,j,A,H,J$ from $B$ and the five coordinates.
Thus all the local constructions give the same rational data.
The entries of $h,j,H,J$ in the basis $t,\eta$, as well as $C$
and the six $t_i$, are integral at every prime, hence over $\Z$.
This proves the periodicity of \cite[Lemma~4.13]{P} directly.
We keep the smooth parts and $M_0$ fixed in the asymptotic in $X$.

\section{Counting by means of two primitive vectors}\label{sec:weight}

For a quadratic field discriminant $d$ put $D=|d|$. In each signature let $\kappa\sqrt D$ be the covolume
of a lattice of bracket one, $\nu$ the number of orbits above each
class in $\Cl(K)[5]$, and $\nu_\infty$ the number of fifth roots
of unity in $K\otimes\R$. Thus
\[
   \begin{array}{c|c|ccc}
    &K\otimes\R&\kappa&\nu&\nu_\infty\\ \hline
     +&\R\times\R&1&5&1\\
     -&\C&1/2&1&5
   \end{array}
\]
We use ordinary Euclidean area, and for length the maximum norm
on $\R\times\R$ and the usual absolute value on $\C$.
Write $\lambda(L)$ for the least length of a nonzero vector of $L$.

\subsection{Choice of a region at infinity}

Choose nonnegative smooth functions $\phi,\psi$, each of integral
$\kappa\zeta(2)$, supported in sufficiently small discs with the
following centers.
\begin{equation}\label{eq:centres}
 \begin{array}{c|cc}
                      &\phi&\psi\\ \hline
     + &(13/10,4/5)&(1,1)\\
     - &\exp(\pi i/5)&1
 \end{array}
\end{equation}
For $R\ge1$ put
\begin{equation}\label{eq:weight}
  W_R(x,t;d)=\frac1{\nu_\infty R^4}
  \sum_{\xi^5=1}
     \phi\left(\frac{\xi x}{R D^{1/4}}\right)
     \psi\left(\frac{\xi^2 t}{R D^{1/4}}\right),
      \qquad \nu_\infty=\frac5\nu.
\end{equation}
Averaging over the roots in $K\otimes\R$ removes the ambiguity in
Proposition~\ref{prop:second}. We retain the signs of both marks.

We choose the discs so small that on the support of the weight
\begin{equation}\label{eq:sector}
     y,z,v,w,s,r,u,u'>0,\qquad
                          w/\sqrt z<v/\sqrt y .
\end{equation}
Indeed, at the split centers, in units of $R^2\sqrt D$,
$R^3D^{1/4}$ and $R^4\sqrt D$, the values of $(y,z)$, $(v,w)$
and $(s,r)$ are $(1.04,1)$, $(1.05,0.5)$ and $(1.685,0.5)$,
respectively. At the complex centers the arguments of
$\alpha,\beta,x^3t,x\bar t^3$ are $2\pi/5,\pi/5,3\pi/5,\pi/5$.
The rotations in \eqref{eq:weight} preserve all four products.

For $\Phi\in C_c^\infty((1/2,1))$ and $Q=X^{1/4}$, the product
$\Phi(D/X)W_R(x,t;d)$ for either sign of $d$ is a fixed smooth
compactly supported function of
\[
                    v/Q,\quad w/Q,\quad y/Q^2,\quad s/Q^2,\quad r/Q^2 .
\]
Indeed $z,u,u',d$ in \eqref{eq:five} have weights $2,3,3,4$,
respectively. All rescaled denominators are bounded away from zero
on the support. Locally we can choose the fifth root in
\eqref{eq:recover} smoothly, and the averages agree on overlaps.

\subsection{Two estimates}

For a given $d$ let $\LL(d)$ denote the set of normalized lattices
associated with the orbits in Theorem~\ref{thm:arithmetic}, modulo the
rotations in Proposition~\ref{prop:second}, and write $\LL^*(d)$
for the set with the identity removed. Denote the primitive vectors
of a lattice $L$ by $L_{\pr}$. We shall prove the following results.

\begin{prop}\label{prop:cusp}
For either sign, we have
\begin{align}
 \sum_{d\in\DD^\pm(X)}\#\LL(d)&\ll X,\label{eq:linear}\\
 \limsup_{X\to\infty}\frac1X
 \sum_{d\in\DD^\pm(X)}\#\{L\in\LL^*(d):
    \min(\lambda(L),\lambda(L^2))\le\rho D^{1/4}\}
                    &\ll \rho^2
                    \qquad(0<\rho<1).\label{eq:cusp}
\end{align}
\end{prop}

\begin{prop}\label{prop:weighted}
Let $R$ be fixed and sufficiently large. For either sign, put
\[
 S_R^\pm(X;\Phi)=
 \sum_{d\in\DD^\pm(X)}\Phi(D/X)
  \sum_{L\in\LL(d)}
  \sum_{\substack{x\in L_{\pr}\\t\in(L^2)_{\pr}}} W_R(x,t;d).
\]
Then
\begin{equation}\label{eq:weighted}
 S_R^\pm(X;\Phi)=\frac{3\nu}{\pi^2} X\int_0^\infty\Phi(a)\,da
                                      +o_{R,\Phi,\phi,\psi}(X).
\end{equation}
\end{prop}

The density of primitive vectors in either lattice is
$1/(\kappa\sqrt D\,\zeta(2))$. Thus each quintic receives total
weight tending to one as $R\to\infty$, uniformly on compact sets of
rescaled lattice pairs. Estimate \eqref{eq:cusp} controls the
remaining nonidentity orbits. For fixed $R$ and large $D$ the
identity has weight zero, as we verify in Section~\ref{sec:finish}.

We prove Proposition~\ref{prop:cusp} in Sections~\ref{sec:cusp}
and~\ref{sec:boxes}. Its first assertion allows us to sieve for
fundamental discriminants in Section~\ref{sec:sieve}. We then prove
Proposition~\ref{prop:weighted} in Sections~\ref{sec:bulk}
and~\ref{sec:density}, keeping $R$ fixed throughout.

\section{Short vectors in the two lattices}\label{sec:cusp}

We estimate the number of nonidentity orbits on a discriminant
interval
\begin{equation}\label{eq:interval}
                X/12<D\le X/3,\qquad X=3\cdot4^j .
\end{equation}
Thus $\sqrt{X/3}=2^j$ is a power of two, as required below.
Choose shortest nonzero vectors $x\in L$ and $t\in M=L^2$.
These are primitive, and their lengths $A_0,B_0$ satisfy
\begin{equation}\label{eq:short}
                    1\le A_0,B_0\le D^{1/4}.
\end{equation}
The lower bound follows from integrality of the two nonzero norms.
The upper bound is Minkowski's theorem applied to squares in the
split case and discs in the complex case. The permutation
\begin{equation}\label{eq:swap}
                   (L,M,x,t)\longmapsto(M,\bar L,t,\bar x)
\end{equation}
has order dividing four on these data and preserves the nonidentity
condition. It sends $(v,w,s,r)$ to $(w,-v,-r,s)$.

\subsection{The vanishing coordinates}

\begin{lemma}\label{lem:vanish}
The number of nonidentity orbits on \eqref{eq:interval} admitting
primitive marks of lengths $O(X^{1/4})$ for which $vwsr=0$ is
$O_\eps(X^{3/4+\eps})$, with the implied constant allowed to depend
on the length bound.
\end{lemma}
\begin{proof}
Here $A_0,B_0$ denote the lengths of the given marks,
which need not be shortest.
By \eqref{eq:swap} it suffices to consider $v=0$ and $s=0$.
Put $I_x=x\bar L$ and $I_t=t\bar M$. These integral ideals are
primitive, so neither is divisible by an inert prime, by both primes
over a split prime, or by the square of a ramified prime. Write
$I_x=\mathfrak r\mathfrak a$, where $\mathfrak r$ is supported on
ramified primes and $\mathfrak a$ on split primes, and put
$m=\Nm\mathfrak r$, $n=\Nm\mathfrak a$. Thus $\mathfrak r^2=(m)$.

If $v=0$, then $(\alpha)=I_x^2\bar I_t$ is a rational ideal.
Its exponents above a split prime are equal and those at ramified
primes even. Hence $I_t=\mathfrak a^2$. If $s=0$, apply the same
argument to $(x^3t)=I_x^3I_t$ to get
$I_t=\mathfrak r\bar{\mathfrak a}^{\,3}$. Taking norms in the
rational quotients $x^2/t=\alpha/z$ and
$\bar x^3/t=\overline{x^3t}/z$, respectively, gives
$t=\pm x^2/m$ in the first case and $t=\pm\bar x^3/m$ in the second.

In either case $(x^5/m^2)=\mathfrak r\mathfrak a^5$. In particular
$x^5/m^2$ is integral and its trace is divisible by the squarefree
integer $m\mid d$, since it lies in every ramified prime above $m$.
It is nonrational by the reducibility criterion of
Section~\ref{sec:arith}. We obtain
\begin{equation}\label{eq:deg}
   x^5=\frac{m^2}{2}(mU+W\sqrt d),\qquad
     mU^2-(d/m)W^2=\pm4n^5,\qquad W\ne0 .
\end{equation}
We have $(mn,W)=1$. Indeed the reduction of $x^5/m^2$ modulo
any rational prime dividing $mn$ has zero norm and is nonzero by the displayed
ideal factorization. It cannot be scalar. This also holds at two,
where $\pi$ is still the second coordinate in an integral basis.

Put $A=A_0^2$. The difference of the two conjugates in
\eqref{eq:deg} gives $A\gg X^{1/5}m^{4/5}$. If $s=0$ we would
then have $B_0^2=A^3/m^2\gg X^{3/5}m^{2/5}$, an impossibility
for large $X$. If $v=0$, then $A/m=B_0\ll X^{1/4}$.
Here $W=\pi(x^5/m^2)=w$ since $t=\pm x^2/m$. Thus
$|W|\sqrt D\le2A_0 B_0^2$ and $mn\le A\ll\sqrt X$, giving
\[
                 n\le A/m\ll X^{1/4},\qquad
                 m\ll\sqrt X/n,\qquad |W|\ll X^{1/4}.
\]
For fixed $m,n,W$ and sign, \eqref{eq:deg} confines $U^2$ to
an interval of length $O(XW^2/m^2)$ and $U$ to
$O_\eps(X^{\eps/2})$ classes modulo $W^2$, since $(mn,W)=1$.
The factor $4$ costs only a bounded number of extra roots at two.
Each class gives $O(1+\sqrt X/(m|W|))$ choices of $U$.
These data determine $d,x^5$, hence $I_x$ by $I_x^5=(x^5)$ and
$L=xI_x^{-1}$ up to rotation. Summing first over $W$ gives the bound
\[
 O_\eps\left(X^{\eps/2}\sum_{n\ll X^{1/4}}\sum_{m\ll\sqrt X/n}
     \left(X^{1/4}+\frac{\sqrt X\log(2X)}m\right)\right)
 \ll_\eps X^{3/4+\eps}.
\]
\end{proof}

\subsection{Bounds in terms of lengths}

Return to shortest vectors and suppose $vwsr\ne0$. Round
$A_0^2,B_0^2$ up to powers of two $Y,Z$, respectively. By
\eqref{eq:swap} we may arrange $|w|\sqrt Y\le |v|\sqrt Z$ at a
cost of at most four. Now choose the signs of $t,x$ so that
$v,w>0$. Put
$V\le v<2V$ and $W\le w<2W$ with $V,W$ powers of two.
By \eqref{eq:short} and \eqref{eq:alpha},
\begin{align}
 |y|&\le Y,\quad |z|\le Z,\quad Y,Z\le\sqrt{X/3},
                    \quad W^2Y\le 8V^2Z,\nonumber\\
 V&\le 8Y\sqrt{Z/X},\qquad W\le8Z\sqrt{Y/X}.\label{eq:dyadic}
\end{align}
We claim in addition that
\begin{equation}\label{eq:quarticbounds}
      |s|\le4\sqrt2\sqrt Y V=:S,\qquad
      |r|\le8ZV/\sqrt Y=:H_0 .
\end{equation}

To see this, write $x=(a,b)$ and $t=(c,e)$ in the two embeddings.
In the imaginary case take $b=\bar a,e=\bar c$. In either case
direct expansion gives
\begin{align}
    cs&=a^2w+be v,& es&=b^2w+ac v,\nonumber\\
    ar&=e^2v-bc w,& br&=c^2v-ae w.\label{eq:position}
\end{align}
Using the larger component in each pair gives
\[
     |s|\le A_0v+A_0^2 w/B_0,\qquad
     |r|\le B_0w+B_0^2 v/A_0 .
\]
This proves \eqref{eq:quarticbounds}. A further consequence, useful
in estimating the zero frequency, is
\begin{equation}\label{eq:extra}
        \frac{Y w^2}{Z v^2}\ge\frac1{16}
                  \quad\hbox{or}\quad \frac{|r|}{H_0}\ge\frac1{64}.
\end{equation}
In fact $vB_0^2\le |r|A_0+wA_0B_0$ by the second line of
\eqref{eq:position}. If the first inequality in \eqref{eq:extra}
fails, then $wA_0B_0<vZ/4$, whereas $vB_0^2>vZ/2$.
These estimates use no lower bound for either $|y|/Y$ or $|z|/Z$.

\section{A uniform estimate for the signed boxes}\label{sec:boxes}

We bound the number of marked forms in the boxes of
Section~\ref{sec:cusp} uniformly in the signs and sizes of the norms.
Compare \cite[Theorem~C.30]{P} for the positive regions.

\subsection{The box estimate}

Put
\[
 \sigma_1=\frac{8Y\sqrt Z}{\sqrt X V},\quad
 \sigma_2=\frac{8Z\sqrt Y}{\sqrt X W},\quad
 \theta=\sqrt{YZ/X},\qquad
 \mathfrak a(g_1,g_2)=g_1^{-3}g_2^{-7/4}.
\]
By \eqref{eq:dyadic}, $\sigma_1,\sigma_2\ge1$ and
$\sigma_1\le 2\sqrt2\,\sigma_2$. We have
\begin{equation}\label{eq:gcost}
        \sum_{\max(g_1,g_2)>G}\mathfrak a(g_1,g_2)\ll G^{-3/4}
                                    \qquad(G\ge1).
\end{equation}

\begin{prop}\label{prop:box}
Consider a box satisfying \eqref{eq:dyadic} and
\eqref{eq:quarticbounds}, with $vwsr\ne0$,
$V\le v<2V$ and $W\le w<2W$. Impose
\eqref{eq:extra}, $0<|d|\le X$, and fundamentality at the primes
dividing $g$. For fixed $g_1,g_2$ the number of enlarged marked
forms in this region is
\begin{equation}\label{eq:box}
         \ll YZ\,\mathfrak a(g_1,g_2)\sigma_2^{-1/3000}.
\end{equation}
On the support of \eqref{eq:weight} with $X/2<D<X$ retain
fundamentality at the primes of $g$. Then \eqref{eq:box} holds
with constants depending on $R$ and the tests, taking
$Y,Z\asymp_R\sqrt X$ and $V,W\asymp_R X^{1/4}$. For fixed $G,P$
and $g_1,g_2\le G$, the count here with the $P$-smooth part of
either $v/g$ or $w/g$ exceeding $R_0$ is
\begin{equation}\label{eq:smoothcost}
                \ll_{G,P,R} X R_0^{-1/10}.
\end{equation}
\end{prop}

Indeed in this fixed region take $Y=Z$ to be the least power of
two above $CR^2\sqrt X$. Since $v,w\asymp R^3 X^{1/4}$ and
$|s|,|r|\ll R^4\sqrt X$, a large $C$ gives \eqref{eq:dyadic} and
\eqref{eq:quarticbounds} with the sole relaxation $Y,Z\ll_R\sqrt X$.
At the centers in \eqref{eq:centres}, $w/v$ is $10/21$ or
$\sin(\pi/5)/\sin(2\pi/5)$. Both lie in $(1/4,1)$, giving
\eqref{eq:extra} on sufficiently small balls.

\subsection{A majorant and its integral}

Write $U=y/Y$, $P_1=s/S$, $P_2=r/H_0$ and put
\[
 \gamma=\frac{v^2}{16V^2},\quad a=\frac{Yw^2}{Zv^2},\quad
 b=32\sqrt2\,\frac{V^2}{v^2},\qquad Z_0=aU+bP_1P_2 .
\]
By \eqref{eq:five}, $Z_0=z/Z$ and
$Z_0P_1/\sqrt2+UP_2=u'v/(8Z\sqrt Y V)$. Hence
\begin{equation}\label{eq:G}
 G(U,P_1,P_2)=\gamma Z_0^2 U-(Z_0P_1/\sqrt2+UP_2)^2
              =\frac{-d\,v^2w^2}{64Z^2YV^2}.
\end{equation}
Compare \cite[p.~124]{P}, with $\gamma$ multiplying only the first term.

Let $\eta=1/1000$. Take the product of smooth nonnegative cutoffs
supported in $(-2,2)$ and at least one on $[-1,1]$ in the variables
\[
                U,\quad P_1,\quad P_2,\quad Z_0,\quad
                                   \sigma_2^\eta G/16 .
\]
Multiply by a smooth function of $a,P_2$ between zero and one,
equal to one for $a\ge1/16$ or $|P_2|\ge1/64$, and zero for
$a<1/32$ and $|P_2|<1/128$. The result $\mathcal W$ majorizes
the box by \eqref{eq:extra} and $|G|\le16\sigma_2^{-2}$.

\begin{lemma}\label{lem:cubic}
For all multi-indices $\alpha$ one has
$\|\partial^\alpha\mathcal W\|_\infty\ll_\alpha
 \sigma_2^{\eta|\alpha|}$, and
\begin{equation}\label{eq:sublevel}
             \sup_{P_1,P_2}\int_\R\mathcal W(U,P_1,P_2)\,dU
                             \ll \sigma_2^{-\eta/3}.
\end{equation}
\end{lemma}
\begin{proof}
The derivative bound follows from $1/16\le\gamma\le1/4$,
$0\le a\le32$ and $0<b\le32\sqrt2$. The cubic and quadratic
coefficients of $G$ in $U$ are
\[
 \gamma a^2,\qquad 2\gamma abP_1P_2-(aP_1/\sqrt2+P_2)^2 .
\]
They vanish simultaneously only for $a=P_2=0$. By compactness
their maximum in absolute value is bounded below on the support.
If $|G|\le h$ on a subset of $[-2,2]$ of measure $\delta>0$,
choose four points in it at mutual distances at least $\delta/8$,
successively deleting intervals of length $\delta/4$.
Interpolation bounds each coefficient by $O(h/\delta^3)$.
Taking $h=32\sigma_2^{-\eta}$ proves \eqref{eq:sublevel}.
\end{proof}

\subsection{The progression in the first norm}

For the rest of this section and in Appendix~\ref{app:bounds} write $q,t$ for
$v_1,w_1$ in \eqref{eq:base}. Thus $v=gq$, $w=gt$ and $(q,t)=1$.
Put $m=g_1$ and $n=b_0=g_2/(2,g_2)$. By Lemma~\ref{lem:common},
$(m,nqt)=1$. We adapt the progressions of
\cite[Proposition~C.27]{P} by retaining both units of
\eqref{eq:units} modulo the full $n^2$. Put
\[
 q_s=(q,n^2),\quad t_s=(t,n^2),\quad F=q_st_s=(qt,n^2),\qquad
 A=q/q_s,\quad B=t/t_s,\quad J=q^2A,\quad D=BJ .
\]
These meanings of $A,B,D$ are local to the box estimates.
We have $(B,J)=1$, though $A,B$ need not be prime to $n$.
Call the pair $(q_s,t_s)$ the type. Since $\gcd(q_s,t_s)=1$, there are at most
$4e+1$ choices at each $\ell^e\parallel n$.
For each type $A,B$ lie in dyadic intervals with left endpoints
$W_1=V/(gq_s)$ and $W_2=W/(gt_s)$, both above $1/2$ if the type occurs.

Write $\alpha,x$ for the units in \eqref{eq:units}. Choose an
integer $T\equiv t^{-2}\bmod q^2$ and set
\[
 R_1=(1-Tt^2)\alpha^2+T(q^2\alpha^2 x^2-m^2s_1r_1).
\]
Then $my_1\equiv R_1\bmod n^2q^2$. Indeed by \eqref{eq:base}
the difference is
\[
 (1-Tt^2)(my_1-\alpha^2)+Tq^2(mz_1-\alpha^2 x^2),
\]
and both terms vanish modulo $n^2q^2$. Also $my_1\equiv R_2\bmod q^3t$
by \eqref{eq:two-basic}, where $R_2$ is an integral homogeneous
quadratic in $s_1,r_1$ specified coefficientwise by
\[
 R_2\equiv m^2q^{-2}s_1^2\pmod t,\qquad
 R_2\equiv m^2(q^2t^{-4}r_1^2-t^{-2}s_1r_1)\pmod{q^3}.
\]
Dividing the two moduli by their gcd $q^2F$ gives the
coprime integers $n^2/F$ and $AB$. Choose $E\equiv1\bmod n^2/F$ and
$E\equiv0\bmod AB$. We obtain the single necessary condition
\begin{equation}\label{eq:four}
 y_1\equiv y_0=m^{-1}\big(E R_1+(1-E)R_2\big)\pmod{M_y},
 \qquad M_y=n^2D=\frac{n^2 q^3t}{F}.
\end{equation}
Indeed $M_y$ divides both $E n^2q^2$ and $(1-E)q^3t$.
The coefficients of the two unit monomials in $E R_1$ are
multiples of $D=q^2AB$, so $y_0$ depends only on the given
unit classes. For the upper bound we require only \eqref{eq:four}
and the last two congruences of \eqref{eq:units}. In particular
we may count incompatible residue data.

\subsection{The two unit parameters}\label{sec:units}

We linearize the two remaining conditions as in \cite[Lemma~C.20]{P}.
For units $\alpha,x$ modulo $n^2$ put
\[
 f(\alpha,x)=\big(\alpha(q+t/x),\,\alpha x(qx-t)\big).
\]
Thus $m(s_1,r_1)\equiv f(\alpha,x)\pmod{n^2}$.
For each unit pair $u$ modulo $n$ take a lift, also called $u$,
and choose $s_0,r_0$ with $m(s_0,r_0)\equiv f(u)\pmod n$.
Writing
\[
 (\alpha,x)=u+n\mathbf z,\qquad (s_1,r_1)=(s_0,r_0)+n(l_1,l_2),
\]
we obtain the single linear system
\begin{equation}\label{eq:unitsystem}
 Df(u)\mathbf z\equiv m(l_1,l_2)+c_u\pmod n,\qquad
              c_u=\frac{m(s_0,r_0)-f(u)}n\bmod n.
\end{equation}
Here $Df$ denotes the Jacobian matrix and the quotient in $c_u$
is taken using the values modulo $n^2$.

\begin{lemma}\label{lem:unitcost}
Writing $K_u$ for the kernel of $Df(u)$ modulo $n$, one has
\[
 \sum_{u}|K_u|\ll n^2\tau(n^2).
\]
In particular, in a rectangle of side lengths $S',T'$ the
number of choices of $s_1,r_1,\alpha,x$ is
$O(\tau(n^2)(S'+n)(T'+n))$. If the lifts $\mathbf z$ in
\eqref{eq:unitsystem} are weighted by an additive character
of $\mathbf z$ modulo $n$, their sum, as a function of $l_1,l_2$,
is a sum of at most $|K_u|$ linear characters with coefficients
of absolute value one.
\end{lemma}

\begin{proof}
At each prime of $n$ the Jacobian has a unit entry. Use the
derivative of the first component in $x$ if the prime does
not divide $t$, and its derivative in $\alpha$ otherwise.
Its determinant is $2\alpha x^{-1}(q^2x^2+qtx-t^2)$.
Consequently $|K_u|\le 2(n,q^2x^2+qtx-t^2)$ by elimination.
The quadratic has at most two unit roots modulo each prime
power. There are none at primes dividing $qt$, and at every
other prime one can use $w_0^2+w_0-1$, where $w_0=qx/t$.
There is no root at two. The other roots are simple except at five,
where $(2w_0+1)^2\equiv5\bmod25$ precludes lifting the double root. Expanding the greatest common divisor as a sum of
$\varphi(d)$ over divisors now gives
\[
 \sum_u |K_u|\le 2n^2\sum_{d\mid n}2^{\omega(d)}
                  =2n^2\tau(n^2),
\]
where $\omega(d)$ counts the distinct prime divisors of $d$.
For each $u$ there are $O((1+S'/n)(1+T'/n))$ possible pairs
in its coset and at most $|K_u|$ lifts per pair.

Finally expand the indicator of \eqref{eq:unitsystem} by
orthogonality on $(\Z/n\Z)^2$. Summing over $\mathbf z$ cancels the
normalizing factor $n^{-2}$ and leaves a coset of the kernel of
$Df(u)^t$, or the empty set. The two kernel sizes agree by
duality. The assertions include $n=1$ with the trivial character.
\end{proof}

\subsection{The first summation}

Put $Y_1=Y/m$, $S_1=S/(m^2g_2)$ and $T_1=H_0/(m^2g_2)$.
Define $\eM_a(b)=\exp(2\pi i b/a)$ and $\eM(b)=\eM_1(b)$.
Poisson summation over $y_1\equiv y_0\bmod M_y$ gives a majorant
for the count at $q,t$ equal to $\sum_{k\in\Z}\mathcal M(k)$, where
\begin{equation}\label{eq:M}
 \mathcal M(k)=\frac{Y_1}{M_y}
   \sum_{\alpha,x}\ \sum_{s_1,r_1}^{*}
       \eM_{M_y}(k y_0)
       \widehat{\mathcal W}_1
       \left(\frac{kY_1}{M_y},\frac{s_1}{S_1},\frac{r_1}{T_1}\right).
\end{equation}
Here the star imposes the two congruences modulo $n^2$ and the
Fourier transform is in the first variable with negative sign.
Lemma~\ref{lem:common} justifies using this sum without any further
multiplicity for a point in the strips.

For $k=0$, \eqref{eq:sublevel} bounds the transform pointwise. We have
\begin{equation}\label{eq:mesh}
 \frac{\min(S_1,T_1)}{n}\gg
 \frac{\min(\sqrt Y,\sqrt Z)}{g}
 \gg\sqrt{\frac Qg}\gg1,\qquad Q=X^{1/4}.
\end{equation}
Indeed $V,W>g/2$, $V\sqrt{Z/Y}\gg W$ and $mn\le g$ give
the first bound. The two upper bounds in \eqref{eq:dyadic}
give $\min(Y,Z)\gg gQ$ and $g\ll Q$. In the fixed sector the
constants may depend on $R$. Thus by Lemma~\ref{lem:unitcost},
\[
 \mathcal M(0)\ll \tau(n^2)\sigma_2^{-\eta/3}
                                  \frac{Y_1S_1T_1}{M_y}.
\]
At fixed type there are $O(W_1W_2)$ pairs $A,B$. Since
$SH_0\asymp ZV^2$,
\[
 \frac{Y_1S_1T_1}{M_y}W_1W_2
 \asymp\frac{YZV^2}{m^5g_2^2}\frac{F}{n^2q^3t}\frac{VW}{g^2F}
 \asymp\frac{YZ}{m^3n^2}.
\]
The contribution per type is therefore
\begin{equation}\label{eq:zero}
 \ll\frac{YZ\,\tau(n^2)\sigma_2^{-\eta/3}}{m^3n^2}.
\end{equation}
Summing over types gives $\ll YZ\,\mathfrak a(g_1,g_2)\sigma_2^{-\eta/3}$.
Indeed $g_2\le2n$ and, for any fixed $C\ge1$, the divisor bound gives
\begin{equation}\label{eq:costtypes}
 \prod_{\ell^e\parallel n}C(2e+1)(4e+1)
 \le \tau(n)^{O_C(1)}\ll_C n^{1/4}.
\end{equation}

\subsection{The nonzero frequencies}

Appendix~\ref{app:bounds} gives the following estimate.

\begin{lemma}\label{lem:nonzero}
In the notation of \eqref{eq:M}, and with the hypotheses of
Proposition~\ref{prop:box}, we have
\[
       \sum_{q,t}\sum_{k\ne0}|\mathcal M(k)|
       \ll YZ\,\mathfrak a(g_1,g_2)
                 \sigma_1^{-2}\sigma_2^{-2/5},
\]
where the sum includes all types. In the fixed sector, if $g_1,g_2\le G$ and the
$P$-smooth part of either $q$ or $t$ exceeds $R_0$, the right-hand
side can be replaced by $O_{G,P,R}(XR_0^{-1/10})$.
The same restriction saves a factor $O_{G,P,R}(R_0^{-1/10})$
in the sum of \eqref{eq:zero}.
\end{lemma}

We take absolute values after summing over $s_1,r_1$ and the
units. Differencing in $s_1,r_1$ gives a lattice to which we apply
\eqref{invbound}. Cancellation between distinct $q,t,k$ is needed
only in Section~\ref{sec:bulk}.

Combining this lemma with \eqref{eq:zero} proves
Proposition~\ref{prop:box}, since $\eta/3=1/3000$ and both $\sigma_i$
are at least one. In the fixed region both are $\asymp_R1$.

\subsection{Completion of the upper bound}

Fix $Y,Z$. For each $\sigma_2$ there are $O(1+\log\sigma_2)$
choices of $\sigma_1$, since $1\le\sigma_1\le2\sqrt2\,\sigma_2$.
Thus $\sigma_2^{-1/3000}$ sums to $O(1)$ over dyadic $V,W$.
By \eqref{eq:gcost}, the total in \eqref{eq:box} is $O(YZ)$.
Summing over dyadic $Y,Z\le\sqrt X$ gives $O(X)$. If either
shortest length is at most $\rho |d|^{1/4}$, then
$\min(Y,Z)\le2\rho^2\sqrt X$, so the sum is $O(\rho^2 X)$.
Lemma~\ref{lem:vanish} adds $o(X)$. This proves both estimates of
Proposition~\ref{prop:cusp} for nonidentity orbits on \eqref{eq:interval}.
Sum over the geometric sequence of intervals and add the identity
at each discriminant to \eqref{eq:linear} to obtain
Proposition~\ref{prop:cusp}.

\section{The sieve for fundamental discriminants}\label{sec:sieve}

Sieving at finitely many primes admits imprimitive norm forms,
nonmaximal orders and square discriminants. We count them together,
temporarily suppressing the marks.

Write the discriminant of an enlarged marked form as $\Delta=f^2d$,
where $f$ is the conductor and $d$ is fundamental, allowing $d=1$. Put $\OO=\OO_d$, with $\OO_1=\Z\times\Z$, and denote
the order of conductor $a$ by $\OO^{(a)}=\Z+a\OO$. Set
\[
 H(d)=\begin{cases}5h_5(d)&d\ne1,\\1&d=1.\end{cases}
\]
There are at most $H(d)$ actual lattices $J$ in the real algebra
with $J\OO=J$ and $J^5=\OO$. Indeed, choose an invertible $j\in J$.
Then $j^4J\subset\OO$, so $j^{-1}J$ is a fractional ideal with
fifth power $j^{-5}\OO$. Apply Theorem~\ref{thm:arithmetic},
allowing the five possible rotations in the imaginary case.
For $d=1$ the idempotents give $J=r\Z\times s\Z$ and fifth powers
give $|r|=|s|=1$.

\subsection{Lattices above a fixed conductor}

\begin{prop}\label{prop:lines}
Suppose all primes dividing $f$ are greater than five. The number
of pairs of actual lattices $L,M$ arising from enlarged marked forms
of discriminant $\Delta=f^2d$, with all rotations included, is at most
\[
 H(d)\mathcal C(f),\qquad
 \mathcal C(f)=\prod_{\ell^e\parallel f}30(e+1)^4\ell^{\lfloor 2e/3\rfloor}.
\]
\end{prop}

\begin{proof}
Use $\pi_\Delta(z)=(z-\bar z)/(f\sqrt d)$ in the bracket.
Let $t,u$ be the contents of the norm forms on $L,M$.
Then $t,u\mid f$, and with $a=f/t,\ b=f/u$ we have
\begin{align}
 L\bar L=t\OO^{(a)},\qquad &M\bar M=u\OO^{(b)},\nonumber\\
 L\OO^{(a)}=L,\qquad &M\OO^{(b)}=M.\label{eq:l1}
\end{align}
Indeed, if $(A,B,C)$ is the norm form in a basis $x,x'$ of
bracket one on $L$, then $(f/t)^2d$ is a quadratic discriminant,
so $t\mid f$. The products with the conjugate basis span
$\langle t,(B+f\sqrt d)/2\rangle=t\OO^{(a)}$.
The identities $x^2\bar x'=Bx-Ax'$ and $(x')^2\bar x=Bx'-Cx$
give stability upon division by $t$. The same proof applies to $M$.

\lead{Maximal extensions.}
Put $U=L\OO$ and $V=M\OO$. Then $U\bar U=t\OO$ and $V\bar V=u\OO$.
Multiplying the inclusions \eqref{eq:inclusions} by their conjugates
gives $u\mid t^2$ and $t\mid u^2$. Also $L^5\subset L\bar L$,
so $U^5\subset t\OO$. Hence
\[
             I=U^5/t,\qquad F=\bar U^2V/u
\]
are integral $\OO$-ideals of norms $t^3,t^2/u$, respectively.
Indeed $\bar U^2\subset\bar V$ gives $F\subset\OO$.
The norms follow by multiplying by the conjugates.

There are at most $\prod_{\ell^r\parallel n}(r+1)$ ideals of norm
$n$, also for $\OO=\Z\times\Z$. For fixed $I$, if $U'$ is one
possibility, then $U\bar U'/t$ has fifth power $\OO$ and carries
$U'$ to $U$ by multiplication. Moreover $U^2F=(t^2/u)V$ recovers
$V$. Thus for fixed $t,u$ there are at most
\[
              H(d)\prod_{\ell^e\parallel f}(3e+1)(2e+1)
\]
choices of $U,V$.

\lead{Sublattices.}
Fix $t,u,U,V$. Away from $f$ the lattices equal their extensions.
At $\ell^e\parallel f$ put
\[
 i=v_\ell(t),\quad j=v_\ell(u),\quad A=e-i,\quad B=e-j,\qquad
 O=\OO\otimes\Z_\ell,\quad O_h=\Z_\ell+\ell^hO .
\]
We have $j\le2i$ and $i\le2j$. For one such pair $L',M'$ choose $x\in L'$,
$y\in M'$ with norm valuations $i,j$, respectively. Such vectors
exist by the definition of content. Then
$L'_\ell=xO_A$, $M'_\ell=yO_B$. Indeed \eqref{eq:l1} gives stability
and $z/x=z\bar x/\Nm x\in O_A$ for $z\in L'$, and similarly for $M'$.
Here division by $x,y$ identifies the respective rational spans
with the quadratic algebra before completion.

Since the extensions are $xO,yO$, the same argument for any
other pair with these extensions gives
$L_\ell=x\alpha O_A$, $M_\ell=y\beta O_B$ for $\alpha,\beta\in O^\times$.
The choices are parametrized by $[\alpha]\in C_A$, $[\beta]\in C_B$,
where $C_h=O^\times/O_h^\times$. We have $C_0=1$ and, for $h\ge1$,
\[
 |C_h|=\ell^{h-1}(\ell-\chi),\qquad
 \chi=1,-1,0\quad\text{in the split, inert, ramified cases, respectively},
\]
by counting units modulo $\ell^h$. In each case $C_1$ is cyclic
(additive in the ramified case), so $|C_h[5]|\le5$ since $\ell>5$.

Both inclusions in \eqref{eq:inclusions} restrict these classes.
If $\ell^c$ is the largest power dividing $x^2/y$ in $O$, then
$2c\le2i-j$ by norms. Since $x^2/y$ and $(x^2/y)\alpha^2/\beta$
lie in $O_B$, division by $\ell^c$ gives two scalar units modulo
$\ell^{B-c}O$ when $c<B$. Hence $\alpha^2/\beta$ is trivial in
$C_s$, where $s=(B-\lfloor(2i-j)/2\rfloor)_+=(A-\lfloor j/2\rfloor)_+$
and $a_+=\max(a,0)$. Applying the same argument to $y^2/\bar x$
and using $[\bar\alpha]^{-1}=[\alpha]$ shows that $\alpha\beta^2$
is trivial in $C_r$, where $r=(B-\lfloor i/2\rfloor)_+$.
Since $j\le2i$ and $i\le2j$, both levels are at most $\min(A,B)$.
It thus suffices to bound the kernel of
\[
 C_A\times C_B\longrightarrow C_s\times C_r,\qquad
 ([\alpha],[\beta])\longmapsto([\alpha^2/\beta],[\alpha\beta^2]).
\]

The image is the projection of the image of the same map on $C_e^2$.
Its exponent matrix has Smith normal form $\diag(1,5)$, so the
image has index at most $|C_e[5]|\le5$. If $s,r>0$ the kernel
therefore has size at most $5|C_A||C_B|/(|C_s||C_r|)=5\ell^{A+B-s-r}$.
If either level is zero the map is surjective and the same bound
follows from $|C_h|\le2\ell^h$ and the formula for $|C_h|$ above.
Finally
\[
 A+B-r-s\le\min\{2e-i-j,(i+j)/2\}\le 2e/3 .
\]
A lattice is determined by its completions. Multiplying the bounds
and allowing for the contents and extensions proves the proposition,
since $5(e+1)^2(3e+1)(2e+1)\le30(e+1)^4$.
\end{proof}

\begin{remark}
For fixed extensions the exponent is sharp when $e=3k$. Take
$\OO=\Z[i]$, $f=\ell^{3k}$ and, for integral representatives of
$[\alpha],[\beta]\in C_k$, put
$L=\ell^k(\Z\alpha+\ell^k\OO)$, $M=\ell^k(\Z\beta+\ell^k\OO)$.
Both have index $f$ and extension $\ell^k\OO$. Both contain
$\ell^{2k}\OO$, hence the square of either lattice. Thus
\eqref{eq:inclusions} holds, and $LM^2,L^5\subset f\OO$ gives
integral contractions and quintic coefficients for $\pi_\Delta$.
Taking primitive marks and the completions in \eqref{eq:strip}
gives $|C_k|^2\asymp\ell^{2k}$ distinct pairs.
\end{remark}

\subsection{The sieve estimate}

\begin{lemma}\label{lem:sieve}
For a fixed weight as in Section~\ref{sec:weight}, the total absolute
contribution of enlarged marked forms for which $\Delta$ is fundamental
at all primes through $P>5$, but is not a quadratic field discriminant,
is $O_R(X/P)$ for both signs, for $X$ sufficiently large. The constant
can depend on the test functions.
\end{lemma}
\begin{proof}
The lattices have covolume $\kappa\sqrt{|\Delta|}$. After scaling
to covolume one, each mark has length $O_R(1)$. In a unimodular
planar lattice the number of primitive vectors in a disc of radius
$T\ge1$ is uniformly $O(T^2)$. Indeed, if the shortest Euclidean
length $\lambda$ is less than $1/T$, the determinant puts all these
vectors on one line, leaving at most two. Otherwise, counting rows
parallel to a shortest vector gives $O((1+\lambda T)(1+T/\lambda))
=O(T^2)$ since $\lambda\ll1$. By \eqref{eq:strip} each pair of
lattices therefore contributes $O_R(1)$.

For large $X$ the support excludes $\Delta=1$. All remaining
exceptions have $f>1$ with every prime divisor greater than $P$.
By Proposition~\ref{prop:cusp}, $\sum_{|d|\le U}H(d)\ll U$
over fundamental discriminants including $1$. By
Proposition~\ref{prop:lines}, the total absolute contribution $E$
therefore satisfies
\begin{align*}
 E&\ll_R \sum_{\substack{1<f\le\sqrt X\\
                      \ell\mid f\ \Rightarrow\ \ell>P}}
        \mathcal C(f)\sum_{|d|\le X/f^2} H(d)\\
 &\ll_R X\left\{\prod_{\ell>P}\left(1+
             \sum_{e\ge1}\frac{30(e+1)^4}{\ell^{\lceil4e/3\rceil}}\right)-1\right\}
       \ll_R X/P .
\end{align*}
Each local factor is $1+O(\ell^{-2})$. This argument requires
no estimate for the index of the units of a real quadratic order
in those of its maximal order.
\end{proof}

\section{Equidistribution in the main region}\label{sec:bulk}

We return to the fixed region of Section~\ref{sec:weight} and
show that the nonzero frequencies contribute $o(X)$ in either
signature. As before, $Q=X^{1/4}$.

\subsection{The equidistribution theorem}

For $\xi,h,\lambda$ in a ring in which $10$ is a unit, put
\[
           \mathcal Q_\xi(h,\lambda)
          =h^2\xi^5-\tfrac12h\lambda\xi^3+\tfrac1{20}\lambda^2\xi .
\]
In Appendix~\ref{app:equid} we prove the following form of Pagano's
equidistribution theorem \cite[Theorem~5.7]{P}. Rapid decay in the two
dual variables allows us to apply it directly after Poisson summation.

\begin{thm}\label{thm:PG}
Let $N$ be a fixed positive integer divisible by $20$. Let
$c_x,c_h,c_\lambda$ be fixed nonzero rational numbers with numerators
and denominators dividing $N$. Fix residue classes modulo $N$ for
$r,t,k,h,\lambda$, with the class of $k$ a unit. Let $\Psi$
be a Schwartz function on $\R^5$ whose support projects in
coordinates $1,2,5$ into a compact subset of $(0,\infty)^3$.
Then, as $H\to\infty$,
\begin{equation}\label{eq:key}
 \sum_{\substack{H\le k<2H\\r,t>0,\ (r,t)=(rt,k)=1\\h,\lambda\in\Z}}^{*}
 \frac1{\sqrt H}\Psi\left(\frac r{\sqrt k},\frac t{\sqrt k},
      \frac h{\sqrt k},\frac\lambda{\sqrt k},\frac kH\right)\,
       {} \eM_k\big(-\mathcal Q_{c_x t/r}
                              (c_hh,c_\lambda\lambda)\big)=o(H^2).
\end{equation}
The star restricts the five variables to the specified classes, and
the divisions in the phase are in $\Z/k\Z$.
\end{thm}

The signature and the region at infinity enter only through $\Psi$.

\subsection{Truncating the local conditions}

Take $G,P,R_0$ as in Section~\ref{sec:shape}. In $S_R^\pm$ impose
$g_1,g_2\le G$, bound the $P$-smooth parts $a,b$ of $v/g,w/g$ by
$R_0$, and require fundamentality only through $P$. Count enlarged
marked forms. By Proposition~\ref{prop:box},
\eqref{eq:gcost} and Lemma~\ref{lem:sieve}, the change in the sum
divided by $X$ is bounded in absolute value by
\begin{equation}\label{eq:trunc}
   O_R(G^{-3/4}+P^{-1})+O_{R,G,P}(R_0^{-1/10})
                          +o_{R,G,P,R_0}(1).
\end{equation}
Indeed we discard field points before adding extra orders.
Since $G<P$, each retained discriminant is fundamental at every prime of $g$.
The support meets only $O_R(1)$ dyadic boxes.

Fix $g_1,g_2,a,b$ and a class as in \eqref{eq:two}.
Enlarge the $P$-smooth modulus $M=M_0$ to be divisible by $20$,
all fixed factors and all primes through $P$. Write $v=gaU,w=gbV$
with $U,V>0$, $(U,V)=(UV,M)=1$. The two congruences \eqref{eq:two}
and $y_1\equiv y_*\bmod M$ specify a single class
$y_0(s_1,r_1)$ modulo $L_0=MU^3V$.
The weight is a fixed function
\[
 \mathcal F(U/Q,V/Q\,;\,y_1/Q^2,s_1/Q^2,r_1/Q^2),
\]
smooth and compactly supported, with $U,V\asymp Q$.

Applying Poisson summation in $y_1$, the term of frequency $j$ for
fixed $U,V$ is
\begin{equation}\label{eq:bulkpoisson}
  \frac{Q^2}{L_0}\sum_{s_1,r_1}^{*}
      \eM_{L_0}(j y_0(s_1,r_1))
      \widehat{\mathcal F}_{3}\left(\frac UQ,\frac VQ\,;\,
                  \frac{jQ^2}{L_0},\frac{s_1}{Q^2},\frac{r_1}{Q^2}\right),
\end{equation}
where the Fourier transform is in the third variable and the star
imposes the fixed congruences of $s_1,r_1$ modulo $M$. We evaluate
the term $j=0$ in Section~\ref{sec:density}.

\begin{prop}\label{prop:osc}
The sum of \eqref{eq:bulkpoisson} over $U,V$ in the prescribed
classes, and $j\ne0$, is $o(X)$.
\end{prop}

\subsection{Restricting the moduli}

We begin the proof of Proposition~\ref{prop:osc}. Let $D_0$
be the part of $|j|$ supported on primes dividing $10MUV$.
Let $U_2,V_2$ be the full parts of $U,V$ supported on primes
of $D_0$ and put $T_0=U_2V_2$. For a power of two $R_1\ge2$,
we may restrict to
\begin{equation}\label{eq:dualcost}
       D_0T_0\le R_1,\qquad Q^2/R_1\le |j|<R_1Q^2
\end{equation}
at a total cost $O(XR_1^{-1/10})$, with the earlier parameters
fixed. We prove both restrictions together.

Partition $s_1,r_1$ into classes modulo $a^2M,b^2M$ and write
$s_1=s_0+a^2M S$, $r_1=r_0+b^2M T$. By the Chinese remainder
theorem, the multipliers at $V,U^3$ are $(MU^3)^{-1},(MV)^{-1}$,
respectively. The quadratic part of the phase in
\eqref{eq:bulkpoisson} is consequently
\begin{equation}\label{eq:phase}
     \eM_V(\gamma U^{-5} S^2)
     \eM_{U^3}\big(\gamma(U^2V^{-5}T^2-V^{-3}S T)\big),
                \qquad \gamma=g_1a^2 M j .
\end{equation}
This is \eqref{eq:quad-direct} of Appendix~\ref{app:bounds} with
$q=A=U$, $t=B=V$, $q_s=t_s=1$ and $c=\gamma$.
On a dyadic interval $\rho Q^2\le |j|<2\rho Q^2$ the proof of
\eqref{eq:directbound} applies with $Y=Z=Q^2$, $m=n=1$.
Indeed the affine terms disappear on differencing, up to a
constant phase. The lengths $Q^2/(a^2M),Q^2/(b^2M)$ are
$\asymp Q^2$, so the square root of their product times the
prefactor $Q^2/L_0$ is $\asymp1$. Thus $P_0,\Delta\asymp1$,
$K_{\rm nat}\asymp Q^2$, $|\gamma|\ll\rho Q^2$ and $B_*\ll Q$.
The decay in $\rho$ follows by integration by parts in $y_1$
as in \eqref{eq:directbound}.

Fix $D_0,U_2,V_2$. For $h=|j|/D_0$ we have $h\mid\gamma$ and
$(h,10UV)=1$. Apply Lemma~\ref{lem:csblock} to the primitive pair
$(U/U_2,V/V_2)$, with $W_0\asymp Q^2/T_0$, $H=2\rho Q^2/D_0$.
For the multiplier $\gamma$ the argument in \eqref{eq:map}
uses only $h\mid\gamma$ and $|\gamma|\ll\rho Q^2$. Blocks with
$H<1$ are empty. Each length range meets $O(1)$ dyadic intervals.
By \eqref{eq:directbound} with $N=12$ the contribution is
\begin{align*}
 &\ll \max(1,\rho)^{-11}
       \big(W_0H+QW_0\sqrt H+Q\sqrt{W_0}H\big)\\
 &\ll X\min(\rho^{1/2},\rho^{-10})
 \left(\frac1{T_0\sqrt{D_0}}+\frac1{\sqrt{T_0}D_0}\right).
\end{align*}

We record the summation used here and in Appendix~\ref{app:bounds}.
For a finite set $\mathcal S$ of primes, sum over all positive
$D_0,U_2,V_2$, $T_0=U_2V_2$, subject only to the following condition
outside $\mathcal S$. A prime divides $D_0$ if and only if it
divides $T_0$, and then divides just one of $U_2,V_2$. For an
absolute $C$ we have
\begin{equation}\label{eq:powersum}
 \sum_{D_0,U_2,V_2}(D_0T_0)^{1/10}
 \left(\frac1{T_0\sqrt{D_0}}+\frac1{\sqrt{T_0}D_0}\right)
 \ll C^{|\mathcal S|}.
\end{equation}
Indeed the two geometric series at $\ell\notin\mathcal S$
give a local factor $1+O(\ell^{-13/10})$ in either sum.
At $\ell\in\mathcal S$ each of the three series is uniformly bounded.
Take $\mathcal S$ to be the primes of $10M$. The weight saves
$R_1^{-1/10}$ for $D_0T_0>R_1$, and both tails in dyadic $\rho$
are geometric. This proves \eqref{eq:dualcost}. Recombine the
classes of $s_1,r_1$.

For each remaining $D_0,U_2,V_2$ replace
\[
    (a,b,M,U,V)\quad\hbox{by}\quad
    (aU_2,bV_2,MU_2^3V_2,U/U_2,V/V_2).
\]
This leaves $L_0$ unchanged. Split $U/U_2,V/V_2,s_1,r_1$
into classes modulo the new modulus. The old class modulo $M$
and the two congruences modulo $U_2^3,V_2$ give one new class
for $y_1$. Impose also $(UV/(U_2V_2),D_0)=1$, since we removed
the full prime powers. In particular every prime of $D_0$ now
divides $M$. We retain the same letters, including $\mathcal F$ for
the weight with its first two arguments multiplied by $U_2,V_2$,
respectively. Write
\[
     j=\varepsilon D_0 k,\qquad \varepsilon\in\{1,-1\},\qquad
     C_0=4M g_1 D_0 .
\]
Then $U,V,C_0,k$ are pairwise coprime, $U,V$ are prime to $10ab$,
and $k$ is prime to $10abM g_1 D_0$. We may partition $k$ into
finitely many intervals $H\le k<2H$ with $H=cQ^2$ for fixed
$c>0$, by the dyadic choice in \eqref{eq:dualcost}.

\subsection{The quintic phase}

We now compute the phase, following \cite[\S6.5]{P}. A bar on an
integer denotes its inverse for the indicated modulus.

Write $s_1\equiv s_*,\ r_1\equiv r_*\bmod M$. Apply Poisson
summation in $s_1$ modulo $L_0$ with dual integer $-l$, giving
$\eM_{L_0}(-ls_1)$ in the finite sum and argument $-lQ^2/L_0$
in the Fourier transform. The factor at $M$ is
$\eM_M((jy_*-ls_*)\overline{U^3V})$. Apart from the phase in $r_1^2$,
the sum at $U^3$ gives $U^3$ on the coset
\begin{equation}\label{eq:coset}
 (bV)^2l+g_1j r_1\equiv0\pmod {U^3},\qquad r_1\equiv r_*\pmod M,
\end{equation}
and vanishes off it among the allowed $r_1$. At $V$ the Gauss sum has
absolute value $\sqrt V$ and phase
$\eM_V(-\varepsilon a^2\overline{C_0kU}\,l^2)$, apart from the
normalized Gauss factor. To see this, its quadratic coefficient is
$g_1j\,\overline{MU^3}\,\overline{(aU)^2}$ and its linear coefficient
is $-l\,\overline{MU^3}$. Completing the square gives the assertion.

Using \eqref{eq:coset} in the phase of $r_1^2$ at $U^3$ gives the
factor $\eM_U(4\varepsilon a^2\overline{C_0 k V}\,l^2)$.
By partial fraction reciprocity for $C_0,k,U,V$, the combined
quadratic factor is
\begin{equation}\label{eq:recip}
  \eM_U(5\varepsilon a^2\overline{C_0kV}\,l^2)\,
  \eM_k(\varepsilon a^2\overline{C_0UV}\,l^2)\,
  \eM_{C_0}(\varepsilon a^2\overline{kUV}\,l^2)\,
  {}\eM\left(-\frac{\varepsilon a^2 l^2}{C_0kUV}\right).
\end{equation}
The coefficient five comes from the sum $4+1$ at $U$.

The finite factors in \eqref{eq:recip} and the character at $M$
on \eqref{eq:coset} have a common period lattice generated by
\[
          (C_0kU,-4\varepsilon M(bV)^2 U),\quad (0,MU^3).
\]
This follows directly from $4Mg_1j=\varepsilon C_0k$. Its determinant
is $C_0MkU^4$. The dual lattice consists of
\begin{equation}\label{eq:dualcoset}
 \left(\frac{4(bV)^2h+U^2\lambda}{C_0 k U^3},
                  \frac{\varepsilon h}{MU^3}\right),
                                      \qquad (h,\lambda)\in\Z^2 .
\end{equation}
Apply Poisson summation in $(l,r_1)$ along the period lattice.
By \eqref{eq:coset} each $l\bmod C_0kU$ determines
$r_1\bmod MU^3$. The finite pairing with \eqref{eq:dualcoset} is
\[
 \eM_{C_0kU^3}\big(4h((bV)^2l+g_1jr_1)+U^2\lambda l\big).
\]
The inner parentheses vanish modulo $U^3$. Since
$4g_1j/(C_0k)=\varepsilon/M$, the Chinese remainder theorem
gives the pairing in the form
\[
 \eM_U(\lambda l\overline{C_0k})\,
 \eM_{C_0k}\big((4(bV)^2h\overline U^3+\lambda\overline U)l\big)\,
 \eM_M(\varepsilon h r_*\overline{U^3}).
\]
Thus the sum in $l$ factors into sums at $U,k,C_0$, the last
including the character at $M$.

Up to normalized Gauss factors, the phase at $U$ is
\[
          \eM_U(-\varepsilon\,\overline{A_0k}\, V\lambda^2),
                            \qquad A_0=20a^2 C_0 ,
\]
and the quadratic and linear coefficients at $k$ are respectively
\[
      B_k=\varepsilon a^2\overline{C_0UV},\qquad
      L_k=\overline{C_0}\big(4(bV)^2\overline{U}^3h+
                                            \overline{U}\lambda\big).
\]
In particular the phase at $k$ is $\eM_k(-L_k^2/(4B_k))$. These
two Gauss sums have absolute values $\sqrt U,\sqrt k$.
For odd $d_0>0$ and $(a,d_0)=1$ the quadratic Gauss formula gives
$d_0^{-1/2}\sum_{x\bmod d_0}\eM_{d_0}(ax^2)
=\epsilon_{d_0}(\frac{a}{d_0})$, where $\epsilon_{d_0}=1,i$
for $d_0\equiv1,3\bmod4$, respectively.
The three normalized factors therefore have product
\[
 \epsilon_V\epsilon_U\epsilon_k
 \left(\frac{\varepsilon C_0}V\right)
 \left(\frac{5\varepsilon C_0}U\right)
 \left(\frac{\varepsilon C_0}k\right)
 \left(\frac{kU}V\right)
 \left(\frac{kV}U\right)
 \left(\frac{UV}k\right).
\]
The last three symbols together depend only on $k,U,V\bmod4$
by quadratic reciprocity. The other three have fixed numerators.

Move the phase at $U$ to $k$ and $A_0$ by reciprocity. At $k$ this
adds $\varepsilon V\lambda^2/(A_0 U)$, and at infinity it adds
$-\varepsilon V\lambda^2/(A_0 kU)$ to the argument of $\eM$.
Writing $\xi=V/U$ modulo $k$, we obtain at $k$
\begin{align}
  -\frac{L_k^2}{4 B_k}+\frac{\varepsilon V\lambda^2}{A_0U}
   &=-\frac{\varepsilon}{a^2 C_0}
           \left(4b^4 h^2\xi^5+2b^2h\lambda\xi^3+
                                   \tfrac15\lambda^2\xi\right)\nonumber\\
   &=-\mathcal Q_{c_x\xi}(c_hh,c_\lambda\lambda),\label{eq:dickson}
\end{align}
where
\[
        c_x=\frac{\varepsilon}{C_0},\qquad
        c_h=\frac{2b^2 C_0^2}a,\qquad c_\lambda=-\frac2a.
\]
In particular $N=20a^2b^2 C_0^2$ is an admissible fixed modulus
in Theorem~\ref{thm:PG}. All remaining arithmetic factors,
including the sum at $C_0$, are constant on classes modulo $N$.

\subsection{The weight after the Fourier transformations}

After summation in $s_1$ the scalar outside the smooth integrals
is $Q^4U^3\sqrt V/L_0^2$, apart from phases.
In the last integral put $u_r=r_1/Q^2$ and $v_s=lQ^2/(MU^3V)$.
Leaving aside the phases and the factor at $C_0$, the Poisson
determinant, the two moving Gauss sums and the Jacobian give
\begin{equation}\label{eq:amplitude}
 \frac{Q^4}{M^2 U^3 V^{3/2}}\cdot
 \frac{\sqrt{Uk}}{C_0 M kU^4}\cdot M U^3 V
      =\frac{X}{M^2 C_0 U^{7/2}V^{1/2}k^{1/2}} .
\end{equation}
In the five variables
\[
           U/\sqrt k,\quad V/\sqrt k,\quad h/\sqrt k,\quad
                        \lambda/\sqrt k,\quad k/H
\]
this is $X H^{-2} H^{-1/2}$ times a fixed smooth function on the
support. The ratio $Q^2/H$ is fixed on each interval, so all other
archimedean factors, including those from the two reciprocity steps,
are fixed functions in the same variables. The first, second and
last variables range over a compact subset of the positive octant.
Indeed, before the last Fourier transform the weight is
\[
 \widehat{\mathcal F}_{3,4}\left(\frac UQ,\frac VQ\,;\,
       \frac{jQ^2}{L_0},-v_s,u_r\right)
 \eM\left(-\frac{\varepsilon a^2M^2 U^5V}{C_0kQ^4}v_s^2\right).
\]
It has compact support in $u_r$ and decreases rapidly with
all derivatives in $v_s$.
By \eqref{eq:dualcoset}, the two frequencies of $(v_s,u_r)$ are
\[
 \frac{MV}{C_0 k Q^2}\big(4(bV)^2h+U^2\lambda\big),
       \qquad \frac{\varepsilon Q^2 h}{MU^3}.
\]
As linear forms in $h/\sqrt k,\lambda/\sqrt k$ they have bounded
coefficients and determinant $-\varepsilon V/(C_0U)$, bounded
away from zero on this compact set. Repeated integration by parts
therefore gives rapid decay in these two variables, also after
differentiation. Multiplication by the remaining quadratic
archimedean phase preserves this property.

Multiplying by a smooth function of $k/H$ of compact support in
$(0,\infty)$ and equal to one on $[1,2]$, we obtain precisely
the test function allowed in Theorem~\ref{thm:PG}. Thus each
of the finitely many sums is $X/H^2$ times a sum
\eqref{eq:key}, hence is $o(X)$. Letting $X\to\infty$ and then
$R_1\to\infty$ in \eqref{eq:dualcost} proves
Proposition~\ref{prop:osc}.

\section{The local densities}\label{sec:density}

We compute the term $j=0$ of \eqref{eq:bulkpoisson} and prove
Proposition~\ref{prop:weighted}. The calculation of the finite
factors treats all primes uniformly and agrees with
\cite[Theorem~4.8 and Appendix~B]{P}.

\subsection{The measure in the five coordinates}

For fixed $d$ and $yz\ne0$ put
\[
          \Omega_d=\frac{dy\,dz\,dv\,dw}{uu'},\qquad
          \vartheta(a)=\frac{da}{a\sqrt d}
               \quad\text{on a fibre of nonzero norm}.
\]
We write products of differentials for exterior products, up to sign.
At fixed $y,z$, differentiation of \eqref{eq:norm} gives
\[
 \vartheta(\alpha)=\frac{dv}{u}=\frac{du}{d\cdot v},\qquad
 \vartheta(\beta)=\frac{dw}{u'}=\frac{du'}{d\cdot w}.
\]
Thus $\Omega_d$ extends across either zero trace, since $u,v$
cannot vanish together, nor can $u',w$.

By \eqref{eq:five}, the Jacobian of $(s,r)\mapsto(z,u)$ at fixed
$v,w,y$ is $-u'/(vw)$, and the derivative of $d$ with respect to
$u$ at fixed $v,w,y,z$ is $2u/v^2$. Thus
\begin{equation}\label{eq:gauge}
           |\Omega_d\,dd|_\ell
              =\left|\frac{2\,dv\,dw\,dy\,ds\,dr}{v^3w}\right|_\ell
\end{equation}
at every finite place and likewise at infinity. We give $\Z_\ell$
additive volume one.

Fix $G,P,R_0$ and write $v=v_0U$, $w=w_0V$ as in
Section~\ref{sec:bulk}, with $v_0,w_0$ the $P$-smooth parts.
Express the fixed conditions in $v,w,y,s,r$ modulo a common
$P$-smooth multiple $N$ of $M\operatorname{lcm}(v_0,w_0,g_1^2g_2)$.
In \eqref{eq:bulkpoisson} the spacing in $y=g_1y_1$ is $g_1MU^3V$.
Refining the class of $y$ splits this progression into $N/(g_1M)$
progressions of spacing $NU^3V$, leaving the total zero term
unchanged. Each class gives density $1/(NU^3V)$ in $y$ and
$1/N$ in each of the other four variables, subject to $(U,V)=1$.
The coefficient of the real integral with denominator $v^3w$ is
therefore, per class,
\[
                 \frac{v_0^3w_0}{N^5}\prod_{\ell>P}(1-\ell^{-2}).
\]

Indeed, on expanding $(U,V)=1$ by M\"obius inversion, the divisors
$b>A$ occur in $O(\sum_{b>A}(Q/b)^2)=O(Q^2/A)$ pairs with multiplicity.
Each pair gives $O(Q^4)$ choices of $s,r$ and a $y$-integral of size
$O(Q^{-2})$ including its density. The tail is $O(X/A)$, so we take
$X\to\infty$ and then $A\to\infty$.

In \eqref{eq:gauge} the real factor $2$ cancels $|2|_2$.
The factors $|v^3w|_\ell^{-1}$ for $\ell\le P$ multiply to
$v_0^3w_0$. At $\ell>P$, given $v,w$ relatively prime locally,
the two congruences in \eqref{eq:lift} have $y$-measure
$|v^3w|_\ell$, leaving the probability $1-\ell^{-2}$.
Thus the main term at frequency zero is the real integral times
the integral of the joint cutoff indicator against the product
of the finite measures. Each bound on $g_1,g_2,a,b$ can involve
several primes.

\subsection{A calculation at an arbitrary prime}

Fix a locally fundamental $d\in\Z_\ell$. Let $O$ be the maximal
order of the corresponding quadratic $\Q_\ell$-algebra and put
$U_1=\{\lambda\in O^\times:\Nm\lambda=1\}$.
Give $O$ additive volume one. Its primitive vectors are the
elements of $O\setminus\ell O$.

\begin{prop}\label{prop:mass}
The $|\Omega_d|_\ell$-measure of the local marked forms at $d$,
modulo the two shears, is $(1-\ell^{-2})^2$. The corresponding
probability measure is obtained by taking independent uniform
primitive vectors $a,t\in O$ and an independent Haar-uniform
$\epsilon\in U_1$, and setting $\alpha=a^2\bar t$ and
$\beta=\epsilon at^2$ as in \eqref{eq:localparam}.
\end{prop}

\begin{proof}
By Section~\ref{sec:common}, for $yz\ne0$ each fibre of
\eqref{eq:localparam} is one free $U_1$-orbit under \eqref{eq:redundancy}.

Choose an integral basis $1,\omega_0$ with
$\omega_0-\bar\omega_0=\sqrt d$. Writing $a=a_0+a_1\omega_0$ gives
\[
 d(\Nm a)\wedge\vartheta(a)
      =\frac{d\bar a\wedge da}{\sqrt d}=da_0\wedge da_1,
\]
and similarly for $t$. At fixed $y,z$ the rows of
$\vartheta(\alpha),\vartheta(\beta),\vartheta(a)$ in the
differentials of $a,t,\epsilon$ along their norm fibres are
\[
                   \begin{pmatrix}2&-1&0\\1&2&1\\1&0&0\end{pmatrix}.
\]
The determinant is $-1$. Thus the product of additive measure
on the two copies of $O$ and $|\vartheta(\epsilon)|_\ell$ is
$|\Omega_d|_\ell$ times $|\vartheta(a)|_\ell$ along the fibre.
There $\vartheta(a)=\vartheta(\lambda)$ by \eqref{eq:redundancy}.
Integrating along each fibre therefore cancels the volume of $U_1$
against the same factor in the $\epsilon$ variable. This proves
the asserted law and leaves the two primitive volumes $1-\ell^{-2}$,
also at $2,5$ and at ramified primes.

The locus $yz=0$ is null even in the split algebra. For invertible
$a$ and fixed $\epsilon$ the trace and second coordinate of
$a^2\bar t$ are nonzero linear forms in $t$, and those of
$\epsilon at^2$ are nonzero quadratic forms, as one sees by
polarizing over $\Q_\ell$ and taking one factor equal to $1$.
Thus $vwuu'=0$ is null as well.
\end{proof}

Let $R_0\to\infty$ at fixed $G,P$. The local masses are finite
and $vw=0$ is null. To control common factors, fix $d,\epsilon$
at a prime $\ell>5$. The reductions of $a,t$ give independent
uniform lines in $\PP^1(\F_\ell)$. If both are units and
$\ell\mid(v,w)$, the two products in \eqref{eq:localparam} are
scalar modulo $\ell$. Thus in the cyclic group $C_1$ of the
proof of Proposition~\ref{prop:lines},
\[
                   [t]=[a]^2,\qquad [a]^5=[\epsilon]^{-1}.
\]
There are at most five such pairs of lines. If either vector is
a nonunit, Lemma~\ref{lem:common} requires both to lie on the
unique ramified line. The probability of $\ell\mid(v,w)$ is
therefore at most $6/(\ell+1)^2$.

At fixed $G$ the product excluding this event at $G<\ell\le P$
therefore converges as $P\to\infty$. The probability of any common
prime above $T>5$ is $O(1/T)$, and at the remaining finitely many
primes the common valuations are almost surely finite. Hence we
may now let $G\to\infty$.

The measure of locally fundamental discriminants is $1-\ell^{-2}$
at odd primes and $3/8$ at two, where the allowed residues modulo
$16$ are $1,5,8,9,12,13$.
Including the discriminant variable, the finite product is therefore
\begin{equation}\label{eq:finiteproduct}
           \frac{27}{128}\prod_{\ell>2}(1-\ell^{-2})^3
                    =\frac3{\pi^2}\zeta(2)^{-2}.
\end{equation}

\subsection{The calculation at infinity}

In the split case the positive traces and norms in \eqref{eq:sector}
make both components of $\alpha,\beta$ positive, hence also those of
$t,x$ by \eqref{eq:alpha}. At fixed $y,z,d$ the logarithms of the
first components of $\alpha,\beta$, or their arguments
in the complex case, are obtained from the corresponding
parameters of $x,t$ by the matrix
$\left(\begin{smallmatrix}2&-1\\1&2\end{smallmatrix}\right)$
up to translation. In the split case $d\log\alpha_+=\sqrt D\,dv/u$,
and in the complex case $d\arg\alpha=\sqrt D\,dv/u$. The same
identities hold for $\beta$. Also $|dy\,d\log x_+|=d^2x$ in the
split case and $|dy\,d\arg x|=2\,d^2x$ in the complex case,
with $d^2x$ ordinary Euclidean area. Thus the pullback of
$|\Omega_d|$ is $5\,d^2x\,d^2t/(\kappa^2D)$.

The map is one-to-one on the two real logarithms and five-to-one
on the two circles. Its degree is therefore $\nu_\infty$.
By \eqref{eq:weight} and the normalizations of the test functions,
\begin{equation}\label{eq:infinite}
        \int W_R\,|\Omega_d|
       =\frac5{\nu_\infty\kappa^2 D}
              \int W_R(x,t;d)\,d^2x\,d^2t
       =\nu\zeta(2)^2 .
\end{equation}
Integrating in $d$ for the chosen sign supplies $X\int\Phi$.
Combining \eqref{eq:finiteproduct} and \eqref{eq:infinite} with
Proposition~\ref{prop:osc} gives \eqref{eq:weighted} on taking the
limits in \eqref{eq:trunc} in the order $X,R_0,P,G$. This proves
Proposition~\ref{prop:weighted}.

\section{Proofs of the main theorems}\label{sec:finish}

\subsection{Removing the two marks}

For a planar lattice $\Lambda$ of covolume $\kappa$ and a smooth
function $\varphi$ of compact support put
\[
       E_{\varphi,R}(\Lambda)
         =R^{-2}\sum_{a\in\Lambda_{\pr}}\varphi(a/R).
\]
The row estimate in the proof of Lemma~\ref{lem:sieve} bounds this
quantity uniformly for $R\ge1$. When $\lambda(\Lambda)\ge\rho>0$,
we have
\begin{equation}\label{eq:primitive}
 E_{\varphi,R}(\Lambda)=
      \frac1{\kappa\zeta(2)}\int_{\R^2}\varphi
                   +O_{\rho,\varphi}\big(R^{-1}\log(2R)\big).
\end{equation}
Indeed take a reduced basis, bounded in terms of $\rho$.
M\"obius inversion on the nonzero vectors uses divisors
$m\ll_\varphi R/\rho$. The error in the ordinary lattice sum at
scale $R/m$, before division by $R^2$, is $O_{\rho,\varphi}(1+R/m)$
by comparison with the integral over translates of a fundamental
parallelogram. Writing $\mu_{\rm Mob}$ for the M\"obius function, we
obtain a further error $O_{\rho,\varphi}(R^{-1})$ from the tail
of $\sum_m\mu_{\rm Mob}(m)/m^2$.

For $L\in\LL^*(d)$ with both minima at least $\rho D^{1/4}$, apply
\eqref{eq:primitive} to $D^{-1/4}L$ and $D^{-1/4}L^2$, including
each of the rotations in \eqref{eq:weight}. The total weight of its
marks is
\[
                         1+O_\rho(R^{-1}\log(2R)).
\]
It is uniformly bounded for all $L$. In the identity lattice
$\OO_d$ each nonrational point has length $\gg\sqrt D$, and the
only primitive rational points are $\pm1$. Thus for fixed $R$
and large $D$ the identity has weight zero, also after rotation.
Propositions~\ref{prop:cusp} and~\ref{prop:weighted} now yield
\begin{align*}
 &\limsup_{X\to\infty}
 \left|\frac1X\sum_{d\in\DD^\pm(X)}
     \Phi(D/X)\#\LL^*(d)-\frac{3\nu}{\pi^2}\int_0^\infty\Phi(a)\,da\right|\\
 &\hspace{36mm}\le C_\Phi\rho^2+C_{\rho,\Phi}R^{-1}\log(2R).
\end{align*}
Let $R\to\infty$ and then $\rho\to0$. The resulting smooth
asymptotic holds for arbitrary smooth tests of compact support in
$(0,\infty)$ by a partition of unity and dilation. Positivity and
smooth approximation on $[\delta,1]$ give the sharp count there.
By \eqref{eq:linear}, the part below $\delta X$ contributes
$O(\delta X)$. Letting $\delta$ tend to zero proves
\[
                  N^\pm(X)=\frac{3\nu}{\pi^2}X+o(X).
\]
This proves Theorem~\ref{thm:count}. Since
$\#\DD^\pm(X)=3X/\pi^2+o(X)$ by the elementary squarefree sieve,
\eqref{eq:orbitintro} now proves \eqref{eq:mainsums} and
Theorems~\ref{thm:real} and~\ref{thm:imag}.

\subsection{Congruence conditions and the content of a quintic}

\begin{cor}\label{cor:local}
Fix a positive integer $m$ and any set of residue classes modulo $m$.
Among real, respectively imaginary, quadratic fields whose discriminants
belong to the specified classes, the average size of $\Cl(K)[5]$ is
$6/5$, respectively $2$, provided the family has positive density.
\end{cor}
\begin{proof}
It suffices to count one residue class at a time. Take $P$ larger
than all primes of $m$. The cutoffs bound the valuations of $v,w$
there, so \eqref{eq:five} determines $d\bmod m$ on refining the
classes of Section~\ref{sec:shape}. All upper bounds still hold.
After removal of the cutoffs, the fibre mass is independent of the
locally fundamental discriminant by Proposition~\ref{prop:mass}.
Thus the orbit count and the count of field discriminants acquire
the same factor, which cancels in the average.
\end{proof}

The \emph{content} of an integral binary form is the positive
greatest common divisor of its ordinary coefficients.

\begin{cor}\label{cor:content}
Every quintic counted in Theorem~\ref{thm:count} has content $1$ or
$5$. In each of the two families the limiting proportion of orbits of
content $5$ is $1/30$.
\end{cor}

\begin{proof}
If $\ell$ divides the content, choose a first basis vector with
$y=q(1,0)$ a unit at $\ell$, as in Lemma~\ref{lem:integral}.
Then $\ell\mid t_0$, so $t_1$ is a unit by $t_1^2-t_0t_2=y^3$.
The second ordinary coefficient $5t_1$ gives the first assertion.

We may therefore work at $5$. By Section~\ref{sec:common},
the quintic over $\Z_5$ has the form
\[
              \pi\big(\epsilon(aX+a'Y)^5\big),
        \qquad \epsilon\in U_1,
\]
where $a,a'$ now form a basis of $O$. The content is divisible by
$5$ if and only if $\epsilon b^5$ is scalar modulo $5O$ for every
$b\in O$. Indeed the mixed coefficients vanish modulo $5$, and the
kernel of $\pi$ modulo $5$ is the scalar line. When $5\nmid d$,
Frobenius permutes $O/5O$, so the condition is impossible. When
$5\mid d$, we have $O/5O\simeq\F_5[\tau]/(\tau^2)$, with
$\tau$ the image of $\sqrt d$. Thus the condition is precisely that
$\epsilon$ be scalar modulo $5O$. The image of $U_1$ in
$(O/5O)^\times/\F_5^\times$ has order five, since
$(1+s\sqrt d)/(1-s\sqrt d)$ maps to the class of $1+2s\tau$.
Thus the condition is invariant under \eqref{eq:redundancy} and
has conditional probability $1/5$ by Proposition~\ref{prop:mass}.

Suppose now that $5\parallel d$. Given any realization
$(a,t,\epsilon)$ in \eqref{eq:localparam}, put $\lambda=\epsilon t/\bar t$.
Since $t,\bar t$ have the same valuation, $\lambda$ is a unit of
norm one. Thus even if $5\nmid(v,w)$, \eqref{eq:localinverse} gives
\[
 a_*=\lambda a,\qquad t_*=\lambda^2t,\qquad
 \frac{\bar t_*}{t_*}=\lambda^{-5}\epsilon.
\]
For this choice of $t_*$, the quotient $\bar t_*/t_*$ is scalar
modulo $5O$ if and only if $\epsilon$ is, since $\lambda^5$ is
scalar modulo $5O$. By primitivity $v_5(y),v_5(z)\le1$.
With the cutoffs on $v,w$, all denominators in \eqref{eq:five}
and \eqref{eq:localinverse} therefore have bounded valuation, so
this test merely refines the fixed classes.
Content is invariant under change of basis, so we remove the
marks as before. The resulting proportion is
\[
              \frac{5^{-1}-5^{-2}}{1-5^{-2}}\cdot\frac15
                     =\frac16\cdot\frac15=\frac1{30}.
\]
\end{proof}

\appendix

\section{An inverse moment for the paired cubics}\label{cubics}

One estimate for the paired cubics will suffice both for unequal
lengths in Appendix~\ref{app:bounds} and for tightness and the
second moment in Appendix~\ref{app:equid}. Following Pagano
\cite[Theorem~C.18]{P}, we use the resultant and remove one prime
from the modulus. We count by volume on the reduced lattice unless
it has a very short vector. In that case we bound the contribution
by a small multiple of the very moment we wish to estimate.

For $v=(G_1,G_2,A,B)\in\Z^4$ put
\[
 P_v(X)=AX^3-2BX^2-5G_1,\qquad
 Q_v(X)=-5G_2X^3+2AX+B.
\]
In this appendix a primitive vector has relatively prime
coordinates in $\Z^4$.
For $(h,10)=1$ and $\xi\in(\Z/h\Z)^\times$ define
\[
 \Gamma_{h,\xi}=\{v\in\Z^4:P_v(\xi)\equiv Q_v(\xi)\equiv0\bmod h\},
 \qquad \lambda(h,\xi)=\min_{0\ne v\in\Gamma_{h,\xi}}\|v\|_\infty/\sqrt h .
\]
The index is $h^2$ by solving for $G_1,G_2$. In this section a
sum over $(h,\xi)$ at scale $H$ has these restrictions and
$H/2<h\le H$.

\begin{thm}\label{box}
Uniformly for $H\ge1$ we have
\begin{equation}\label{invbound}
 \sum_{(h,\xi)}\lambda(h,\xi)^{-2}\ll H^2.
\end{equation}
\end{thm}

Let $R(v)$ be the resultant of the two cubics homogenized to
degree three. It is homogeneous of degree six and nonzero,
as is seen by taking $G_1=G_2=1$, $A=B=0$. Membership in
$\Gamma_{h,\xi}$ implies $h\mid R(v)$ by the resultant identity.
Write $\rho_h(v)$ for the number of unit roots common to both
polynomials modulo $h$. For primitive $v$,
\begin{equation}\label{roots}
 \rho_h(v)\le3^{\omega(h)},
\end{equation}
where $\omega(h)$ counts distinct prime factors. Indeed modulo
$\ell\mid h$ at least one polynomial is nonzero. At a common
unit root $x$, the derivatives $P_v'(x)/x$ and $xQ_v'(x)$ are
$3Ax-4B$ and $-4Ax-3B$. The determinant is $-25$, so they
cannot both vanish by primitivity. Thus at most three unit
roots are possible and each lifts in at most one way to any
prime power. This is the simple-root argument of
\cite[Lemma~C.11]{P}.

\subsection{Divisors and prime factors}

We use the elementary estimates
\begin{equation}\label{primeprod}
 \sum_{\ell\le x}\frac{\log\ell}{\ell}\ll\log x,\qquad
 \prod_{\ell\le x}(1-\ell^{-1})^{-1}\asymp\log x\qquad(x\ge2),
\end{equation}
where $\ell$ runs over primes. The first follows by partial
summation from Chebyshev's bound. For the second, the product
dominates the harmonic sum up to $x$. Replacing $\ell^{-1}$
by $\ell^{-1-1/\log x}$ changes its logarithm by $O(1)$ by
the first estimate, and the new product is at most
$\zeta(1+1/\log x)\ll\log x$.

For a primitive $v$ with $R(v)\ne0$, let $M(v)$ be the number
of pairs $(h,\xi)$ with $v\in\Gamma_{h,\xi}$, now over all
$h$ prime to $10$. For $1\le d\le U$ prime to $10$,
\begin{equation}\label{eq:admissible}
 \#\{v\in\Z^4:\|v\|_\infty\le U,\ \rho_d(v)>0\}\ll U^4/d.
\end{equation}
Indeed there are at most $d$ choices of a root, each giving
$d^2$ classes modulo $d$, with $O((U/d)^4)$ points per class.

\begin{lemma}\label{crude}
For $U\ge1$ and some absolute $B_0$,
\[
 \sum_{\substack{v\ {\rm primitive},\ \|v\|_\infty\le U\\R(v)\ne0}}
       M(v)^2\ll U^4(\log(2U))^{B_0}.
\]
\end{lemma}
\begin{proof}
The admissible moduli are closed under divisors and least common
multiples, by taking the root at the larger power of each prime.
Thus they are precisely the divisors of some $D\mid R(v)$.
By \eqref{roots},
\[
 M(v)\le\prod_{\ell^a\Vert D}(1+3a)\le\tau(D)^2.
\]
For $U$ large, $D\le U^7$. Discard at most seven prime factors
exceeding $U$, with multiplicity. Group the others into blocks,
starting a new one whenever the next factor would make the
product exceed $U$. Adjacent block products multiply to more
than $U$, so there are at most fourteen blocks. Thus
$\tau(D)^4\ll\max_{d\mid D,\ d\le U}\tau(d)^{56}$, by
submultiplicativity. Summing over all such $d$ and using
\eqref{eq:admissible} gives the bound
\[
 \ll U^4\sum_{d\le U}\frac{\tau(d)^{56}}{d}
 \le U^4\prod_{\ell\le U}\left(1+\sum_{a\ge1}
                         (a+1)^{56}\ell^{-a}\right).
\]
Each factor is $1+O(1/\ell)$, so \eqref{primeprod} suffices.
\end{proof}

\begin{lemma}\label{avoid}
For any multiplicative function $0\le a(n)\le1$ and $X\ge2$,
\begin{equation}\label{eq:multbound}
 \sum_{n\le X}a(n)\ll\frac{X}{\log X}\sum_{m\le X}\frac{a(m)}m .
\end{equation}
In particular, for $2\le Y\le Z\le X$,
\[
 \#\{1\le n\le X:\ell\nmid n\ \text{for every prime }
                 \ell\in[Y,Z)\}\ll X\frac{\log Y}{\log Z}.
\]
\end{lemma}
\begin{proof}
Expand $\log n$ over exact prime powers. By multiplicativity and
Chebyshev's estimate,
\[
 \sum_{n\le X}a(n)\log n
 \le\sum_{m\le X}a(m)\sum_{\ell^j\le X/m}j\log\ell
 \ll X\sum_{m\le X}\frac{a(m)}m .
\]
Adding the same bound for $\log(X/n)\le X/n$ gives
\eqref{eq:multbound}. For the indicated restriction take its
indicator as $a$ and use
\[
 \sum_{m\le X}\frac{a(m)}m
 \le\prod_{\substack{\ell\le X\\\ell\notin[Y,Z)}}
       (1-\ell^{-1})^{-1}
 \ll (\log X)\frac{\log Y}{\log Z}
\]
by \eqref{primeprod}.
\end{proof}

\begin{lemma}\label{smooth}
Write $h_Y=\prod_{\ell\le Y}\ell^{v_\ell(h)}$. Uniformly for
$2\le Y\le\exp((\log H)^{1/3})$ and every fixed $N>0$,
\[
 \#\{1\le h\le H:h_Y>H^{1/5}\}\ll_N H(\log H)^{-N}.
\]
\end{lemma}
\begin{proof}
Take $\sigma=(\log H)^{-1/3}\le1/2$ for large $H$.
Each such $h$ is divisible by a $Y$-smooth integer exceeding
$H^{1/5}$. Summing over these divisors bounds the count by
\[
 H^{1-\sigma/5}\prod_{\ell\le Y}(1-\ell^{\sigma-1})^{-1}
       \ll H\exp(-(\log H)^{2/3}/5)\log Y.
\]
Indeed $\ell^\sigma-1\ll\sigma\log\ell$ for $\ell\le Y$,
so replacing $\sigma$ by zero changes the logarithm of the
product by $O(\sigma\log Y)=O(1)$. Now use \eqref{primeprod}.
\end{proof}

\subsection{The zero resultant}

We distinguish linear and quadratic common factors as in
\cite[Lemmas~C.12 and C.16(i)]{P}. In the linear case we count
all vectors having a given rational root together.

\begin{lemma}\label{lem:q2-zero}
For $1\le U\le\sqrt H/10$, the number of pairs $(h,\xi)$ at
scale $H$ for which $\Gamma_{h,\xi}$ contains a primitive vector
$v$ with $\|v\|_\infty\le U$ and $R(v)=0$ is $O(HU^{2/3})$.
\end{lemma}
\begin{proof}
Fix such a vector. The common roots are finite and nonzero.
Indeed a common root at infinity gives $A=G_2=0$, and one at
zero gives $B=G_1=0$. In either case the congruences and $h>U$
force $v=0$. The derivative calculation for \eqref{roots} shows
that the common divisor is squarefree over $\Q$.

\lead{Two distinct roots.}
If $z,w$ are distinct common roots, put $s=z+w$, $t=zw$.
Subtracting the values at $z,w$ of $P_v(X)$ and $Q_v(X)/X^3$ gives
\[
 (s^2-t)A-2sB=0,\qquad 2tsA+(s^2-t)B=0.
\]
The determinant $(s^2+t)^2$ vanishes, whence $t=-s^2$ and
$s=B/A\ne0$. This determines the pair. Write $s=a/b$ in lowest
terms and put $D=b^2X^2-abX-a^2$. Reducing modulo $D$ gives
$5G_1=-As^3$ and $5G_2=A/s^2$. Thus by primitivity, up to sign,
\[
 v=(-a^5,b^5,5a^2b^3,5a^3b^2),\qquad
 P_v=5a^2(bX-a)D,\quad Q_v=-5b^2(bX+a)D .
\]
Since $\xi$ is a unit, the factorizations force $(h,ab)=1$.
At each prime of $h$ at least one of $b\xi\pm a$ is then a unit,
so $h\mid D(\xi)$. Completing the square gives $(2b\xi-a)^2\equiv5a^2\bmod h$.
Hence the number of roots is at most $\sum_{e\mid h}\chi_5(e)$
by quadratic reciprocity and lifting, where $\chi_5$ is the
quadratic character modulo five. This nonnegative divisor sum
has sum $O(H)$ over $h\le H$, by summing
$\sum_{e\le H/j}\chi_5(e)=O(1)$ over $j$. The $O(U^{2/5})$
choices of $a,b$ therefore contribute $O(HU^{2/5})$.

\lead{One root.}
The root is rational, say $x=a/b$ in lowest terms, $b>0$.
Solving for $A,B$ gives
\[
 A=G_1/x^3+2G_2x^2,\qquad B=G_2x^3-2G_1/x^2 .
\]
Clearing denominators gives $a^3\mid G_1$ and $b^3\mid G_2$.
Writing $G_1=a^3r$, $G_2=b^3s$, we obtain
\[
 A=b^3r+2a^2bs,\qquad B=a^3s-2ab^2r .
\]
Hence $(r,s)=1$ by primitivity and $|a|,b\le Y=U^{1/3}$.
Indeed if $r=0$ use $B=a^3s\ne0$, and if $s=0$ use $A=b^3r\ne0$.
A prime dividing both $h$ and $ab$ would divide all four
coordinates by the congruences.

Put $t=b\xi/a\bmod h$ and write $h=dn$, putting in $n$ the full
powers of the primes of $h$ dividing $t-1$. By joint simplicity,
$t\equiv1\bmod n$. Put $P=b^2r$, $S=a^2s$. Substituting $\xi=at/b$
and cancelling $t-1$ modulo $d$ gives
\[
 \begin{pmatrix}t^2+5t+5&2t^2\\2&-(5t^2+5t+1)\end{pmatrix}
 \binom{P}{S}\equiv0\pmod d .
\]
At each prime of $d$ the off-diagonal entries are units, so if
either $P$ or $S$ vanished modulo that prime, both would vanish,
contrary to $(r,s)=1$. Thus $P,S$ are units modulo $d$, as is
$5t^2+5t+1$ by the second row. The determinant
$-5(t^2+3t+1)^2$ vanishes modulo $d$, so $d\mid(t^2+3t+1)^2$.
Substituting for $2P$ from the second row gives
\[
 4(P^2-11PS-S^2)\equiv
 25S^2(t^2+3t+1)(t^2-t-1)\pmod d .
\]
Thus $d\mid(P^2-11PS-S^2)^2$. This square is nonzero since
$(P,S)\ne(0,0)$ and $125$ is not a square. As $|P|,|S|\le Y^5$,
we have $d\ll Y^{20}$.

For fixed $d$ and $t\bmod d$ we claim that there are
$O(2^{\omega(d)}Y^2/d^\delta)$ choices of $a,b$, where
$\delta=1/140$, so $d^{7\delta}\ll Y$.
Pairs with $\min(|a|,b)<Y/d^\delta$ already satisfy the bound.
Otherwise $|r|,|s|\le d^{3\delta}$. For fixed $r,s,b$ the second
row determines $a^2\bmod d$, hence at most $2^{\omega(d)}$ classes
of $a$, since $d$ is odd. This gives
\[
 \ll 2^{\omega(d)}d^{6\delta}Y(1+Y/d)
 \ll 2^{\omega(d)}Y^2/d^\delta
\]
choices, as claimed.

For $\ell^j\parallel d$ there are at most
$2\ell^{\lfloor j/2\rfloor}$ choices of $t\bmod\ell^j$,
by lifting the simple roots of $t^2+3t+1$ to level $\lceil j/2\rceil$.
For each $n\le H/d$ prime to $d$, these choices and $t\equiv1\bmod n$
determine $t\bmod h$. For given $a,b$ this fixes $\xi$ independently
of $r,s$. Thus the count is at most a constant times
\[
 HY^2\prod_{\ell\nmid 10}
 \left(1+4\sum_{j\ge1}\ell^{\lfloor j/2\rfloor-j(1+\delta)}\right)
 \ll HY^2 ,
\]
since each factor is $1+O(\ell^{-1-\delta})$.
\end{proof}

\begin{remark}
The order is sharp for large $U$. Take $r=s=1$ and
$1\le a,b\le Y/2$ with $(a,b)=1$. The resulting primitive vectors
have norm at most $U$. For $(h,10ab)=1$ the roots $a/b\bmod h$
are distinct for fixed $h$, since $h>Y^2$. A positive proportion
of triples $a,b,h$ satisfy the coprimalities. Indeed the local
densities have positive product, and primes above $T$ exclude
$O(HY^2\sum_{\ell>T}\ell^{-2})$ triples by counting multiples in
two coordinates.
\end{remark}

\subsection{Removing a prime}

Fix $X\ge 1$, and let
\[
 \Lambda=1+\sup_{1\le H\le X} H^{-2}
               \sum_{(h,\xi)\text{ at scale } H}\lambda(h,\xi)^{-2}.
\]
This is finite. All implied constants below are independent of
$X,\Lambda$. For $1\le H\le X$, $0<\eps\le1/10$ and $U=\eps\sqrt H$,
let $N^*(H,\eps)$ count pairs admitting a primitive witness
$v\in\Gamma_{h,\xi}$ with $\|v\|_\infty\le U$ and $R(v)\ne0$.

\begin{lemma}\label{primtail}
We have
\[
 N^*(H,\eps)\ll H^2\big(\eps^3+\Lambda\eps^{12}\big).
\]
\end{lemma}
\begin{proof}
There are no witnesses for $U<1$. By Lemma~\ref{crude},
summing $M(v)\le M(v)^2$ over the witnesses suffices when
$\eps\le(\log H)^{-B_1}$,
where $B_1=B_0+2$. We may thus assume $\eps>(\log H)^{-B_1}$
and $H$ sufficiently large, increasing the constant for bounded
$H$ since $U\ge1$. Fix one such witness for every counted pair.

Choose a fixed integer $m>10(B_1+1)$. Let $P$ be the smallest
power of two at least $\eps^{-48}$ and $Z$ the largest power
of two at most $H^{1/(20m)}$. In particular $P<Z$ for large $H$.
We call a prime $\ell$ admissible for $v$ if $\rho_\ell(v)>0$.
For each dyadic $Q$ with $P\le Q<Z$, mark $[Q,2Q)$ for $v$
if it contains at least $m$ admissible primes.

\paragraph{Large marked intervals.}
The product $d$ of any $m$ admissible primes in $[Q,2Q)$
is at most $Z^m\le H^{1/20}<U$ and $\rho_d(v)>0$. Thus
\eqref{eq:admissible} bounds the number of witnesses with
this interval marked by
\[
 \ll U^4\sum_d\frac1d\ll_m U^4(\log Q)^{-m}.
\]
Here and below the sum is over products of $m$ distinct primes
of $[Q,2Q)$, and the last bound follows from Chebyshev's estimate.
Summing over $\log Q\ge(\log H)^{1/4}$ gives
$O_m(U^4(\log H)^{(1-m)/4})$ witnesses. By Cauchy--Schwarz
and Lemma~\ref{crude}, the number of corresponding pairs is
$O_m(U^4(\log H)^{(1-m)/8+B_0/2})\ll U^4$. Remove these pairs.

\paragraph{Choice of the prime.}
If any marked interval remains for a witness, let $Q=2^r$ be the
left endpoint of its largest one and let $d$ be the product of
$m$ admissible primes there, chosen once. Put $Y=P(2Q)^{8m}$.
If there is no marked interval, use $r=1$, $d=1$, $Y=P$.
In both cases
\[
 d\le (Y/P)^{1/8},\qquad
 \log Y\ll_m \log P+r,\qquad
 Y\le\exp((\log H)^{1/3})<Z .
\]
Every dyadic interval from $Y$ up to $Z$ contains fewer than
$m$ admissible primes for the witness. Put
\[
 W=\min(Z,Y^{r^2\eps^{-3}}).
\]
We seek the least prime $\ell\mid h$ in $[Y,W)$. The two cases
where this search fails will be treated below.

\paragraph{Exceptional reduced lattices.}
If the search succeeds write $b=h/\ell$, $\eta=\xi\bmod b$.
Discard all pairs for which $\lambda(b,\eta)<\ell^{-1/8}$.
Over all choices of $\ell\ge P$, counted just once independently
of $r,d$, this costs at most
\[
 \sum_{P\le\ell\le H}
  \ell\cdot\ell^{-1/4}\Lambda(H/\ell)^2
 \ll \Lambda H^2 P^{-1/4}\le\Lambda H^2\eps^{12}.
\]
Here there are at most $\ell$ lifts of a residue and the
factor $\ell^{-1/4}$ comes from the inverse square moment.

\paragraph{Counting on the reduced lattice.}
Fix $r,d$ and a dyadic range $T\le\ell<2T$, $Y\le T<W$.
Put $g=(b,d)$ and $d'=d/g$, so $(d',b)=1$ as $d$ is squarefree.
Fix also $g\mid d$. The lattice $\Gamma_{b,\eta}$ has a fundamental
domain of diameter $O(\sqrt b\,T^{3/8})$ for every reduced pair
that occurs. Indeed the normalized lattice has determinant one,
and its fourth successive minimum is $O(T^{3/8})$ by Minkowski's
second theorem and the retained lower bound
$\lambda(b,\eta)\ge(2T)^{-1/8}$. Four independent short vectors
bound the covering radius, so one can take a Voronoi cell.

Reduction modulo $d'$ maps this lattice onto $(\Z/d'\Z)^4$
by the Chinese remainder theorem, with kernel $d'\Gamma_{b,\eta}$.
A fundamental domain for the kernel has diameter
\[
 \ll d'\sqrt b\,T^{3/8}
 \ll P^{-1/8}\sqrt H\le\eps^6\sqrt H\le U.
\]
The last inequality uses $d'\le (T/P)^{1/8}$ and $b\le H/T$.
Thus each residue class contains $O(U^4/(b^2(d')^4))$ vectors
in the box, by disjoint translates of this domain. Admissibility
at every prime of $d'$ restricts us to at most $(d')^4/d'$
classes. We have at most $O(U^4/(b^2d'))$ choices of $v$.

This count may include extra vectors. For each retained
primitive witness with these $b,\eta,r,d$, however, there are
at most $m$ choices of $\ell$. Indeed $[T,2T)$ is unmarked,
even for the last range truncated at $W$, since $2T\le Z$.
For each such prime there are at most three choices of $\xi$
by the prime-power argument for \eqref{roots}. If $\ell\mid b$,
the root modulo the smaller
power is already fixed by $\eta$, so there is at most one lift.
Also $H/(4T)<b\le H/T$,
and $b/g$ has no prime divisor in $[Y,T)$ by minimality of $\ell$.
By Lemma~\ref{avoid}, the number of possible $b$ is
\[
 \ll \frac H{Tg}\frac{\log Y}{\log T},
\]
since $ZTg\le Z^2d\le H^{1/(10m)+1/20}\le H$. There are at most $b$ choices for
$\eta$. Consequently the contribution for these fixed data is
\[
 \ll_m \frac{U^4}{d}\frac{\log Y}{\log T}.
\]
Summing over dyadic $T$ and over $g\mid d$ gives
\begin{equation}\label{d-cost}
 \ll_m \frac{U^4}{d}\log Y\big(1+\log r+\log(1/\eps)\big),
\end{equation}
since $\log W/\log Y\le r^2\eps^{-3}$ and $d$ has at most $2^m$
divisors.

\paragraph{The cases with no such prime.}
If $W<Z$, Lemma~\ref{avoid} bounds the number of pairs for each
$r$, without fixing $d$, by $O(H^2\eps^3/r^2)$.
If $W=Z$, first remove all $h$ with
$h_{\exp((\log H)^{1/3})}>H^{1/5}$, once for all $r$.
By Lemma~\ref{smooth} with $N>3B_1$ they cost $O(H^2\eps^3)$
pairs. Write $h=ab$ with $a$ supported on primes $<Y$ and
$b$ on primes $\ge Z$. Now $a\le H^{1/5}$. For fixed $v$ there
are $O_m(1)$ choices for $b$ and for the unit root modulo $b$.
Indeed $b\mid R(v)$ and $0<|R(v)|\ll H^3$. Since
$\log Z\ge(\log H)/(40m)$, only $O(m)$ prime factors with
multiplicity can occur in the part of $R(v)$ supported on
primes at least $Z$. Now use \eqref{roots}.

Fix $r,d,g=(d,a)$ and put $d'=d/g$. For fixed $a$, count the
witnesses with a specified unit root modulo $a$ and admissible
at all primes dividing $d'$. Since $(a,d')=1$ and
$ad'\le H^{1/5+1/20}<U$, tiling modulo $ad'$ bounds
their number by $O(U^4/(a^2d'))$. Allowing the $a$ possible
residues and summing over the $a$ divisible by $g$ costs
\[
 \ll_m \frac{U^4}{d'}\sum_{\substack{g\mid a\\
                      \ell\mid a\Rightarrow \ell<Y}}\frac1a
 \ll_m \frac{U^4}{d}\log Y
\]
by \eqref{primeprod}. This also fits \eqref{d-cost}.

\paragraph{Summation.}
For each $r$ the sum of $1/d$ is $O_m(r^{-m})$, including
the convention at $r=1$. Thus \eqref{d-cost} totals
$O_m(U^4(1+\log(1/\eps))^2)\ll H^2\eps^3$.
Together with the exceptional sets this proves the lemma.
\end{proof}

\subsection{Absorbing the error}

\begin{proof}[Proof of Theorem~\ref{box}]
Let $N(H,\eps)$ count pairs with \emph{any} nonzero vector
of norm at most $U=\eps\sqrt H$. If the vector has content $c$,
put $e=(c,h)$. Its primitive part is a witness of norm at most
$U/e$ for the modulus $h/e$ and the reduced root. There are at
most $e$ lifts. Apply Lemmas~\ref{lem:q2-zero} and~\ref{primtail}
at scale $H/e$ and relative radius $\eps/\sqrt e$, and sum over
$e\le U$. The zero resultant contributes
$O(H\sum_{e\le U}(U/e)^{2/3})=O(HU)$, and the other two terms
give convergent sums with exponents $-5/2$ and $-7$. Thus
\begin{equation}\label{eq:mincount}
 N(H,\eps)\ll HU+H^2(\eps^3+\Lambda\eps^{12}).
\end{equation}
Fix $0<\eps_0\le1/10$. Sum this bound with weight $\eps^{-2}$
over $\eps=2^{-j}\eps_0$, $j\ge0$, omitting $U<1$.
Each minimum in $(\eps/2,\eps]$ contributes at most $4\eps^{-2}$
and is counted in $N(H,\eps)$, since $h\le H$.
After weighting and division by $H^2$ the first term is $1/U$,
summable over dyadic $U\ge1$. Bounding larger minima
trivially gives
\[
 H^{-2}\sum_{(h,\xi)}\lambda(h,\xi)^{-2}
 \ll \eps_0^{-2}+1+\Lambda\eps_0^{10}.
\]
Take the supremum over $H\le X$, then choose the fixed $\eps_0$
so the coefficient of $\Lambda$ on the right is below $1/2$.
Thus $\Lambda\ll1$ independently of $X$.
\end{proof}

\begin{remark}
For $2\le U\le\sqrt H/10$ the order $HU$ for the zero resultant
is sharp when arbitrary content is allowed. The cubics of
$v_0=(1,0,1,-2)$ vanish at $1$.
For $e\le U/2$, $h=em$ at scale $H$ and $(em,10)=1$, take
$\xi=1+mj\bmod h$ with $(j,e)=(1+mj,e)=1$. Then
$ev_0\in\Gamma_{h,\xi}$ and $e=h/\gcd(h,\xi-1)$ prevents repetition.
There are $\gg H/e$ choices of $m$ and at least
$e\prod_{\ell\mid e}(1-2/\ell)$ choices of $j\bmod e$.
Over these $e$ the product has mean bounded away from zero by
Jensen's inequality.
Indeed, counting multiples shows that the mean of its negative
logarithm is $O(\sum_{\ell>2}\ell^{-2})$.
This gives $\gg HU$ pairs.
\end{remark}

\section{The Fourier estimate for unequal lengths}\label{app:bounds}

We prove Lemma~\ref{lem:nonzero}. As in \cite[Appendix~C]{P},
the progression in the first norm leads to a quadratic sum in
two variables. We square this sum and map the resulting lattice
into the lattice of paired cubics. The inverse moment
\eqref{invbound} will suffice for all relative lengths.

\subsection{The quadratic part}

Fix a type and $k\ne0$ in \eqref{eq:M}. Retain the notation
of Section~\ref{sec:boxes}, in particular
$A=q/q_s$, $B=t/t_s$, $J=q^2A$, $D=BJ$. Put $c=mk$,
$L_1=S_1/n$ and $L_2=T_1/n$. Thus
\begin{equation}\label{eq:scaledwidths}
 L_1\asymp\frac{q\sqrt Y}{mn},\qquad
 L_2\asymp\frac{q Z}{mn\sqrt Y},\qquad
 D=\frac{q^3t}{F},\qquad t^2Y\ll q^2 Z .
\end{equation}

In \eqref{eq:four} the two unit terms contribute a factor
$\eM_{n^2}(C_1\alpha^2+C_2\alpha^2 x^2)$ to $\eM_{M_y}(k y_0)$.
On lifts $u+n\mathbf z$ this is a constant times a character
of $\mathbf z\bmod n$. By Lemma~\ref{lem:unitcost}, on writing
$(s_1,r_1)=(s_0,r_0)+n l$, the inner sum of \eqref{eq:M}
is a linear combination of $O(n^2\tau(n^2))$ sums over $l\in\Z^2$
with coefficients of modulus one and a common quadratic part.

Indeed, after removing the factor $n^2$, the homogeneous quadratic
part of $E R_1+(1-E)R_2$ in $l$ is
\[
 R_2(l)+E\big(-Tm^2l_1l_2-R_2(l)\big)\equiv R_2(l)\pmod D .
\]
The parentheses vanish coefficientwise modulo $q^2$ and $AB\mid E$,
so their product with $E$ is divisible by $q^2AB=D$.
Reducing $km^{-1}R_2(l)$ modulo $B\mid t$ and $J\mid q^3$ gives
the common quadratic factor
\begin{equation}\label{eq:quad-direct}
 \eM_B\big(c(q^2J)^{-1} l_1^2\big)\,
 \eM_J\big(cB^{-1}(-t^{-2}l_1l_2+q^2t^{-4}l_2^2)\big).
\end{equation}
This uses $(B,J)=1$ and requires no inverse of $n$ modulo $D$.

\subsection{Squaring the sum}

We give the estimate in a form that will also be used in
Appendix~\ref{app:equid}. Let $\mathcal P$ be a real polynomial
of degree at most two on $\R^2$, with symmetric matrix $C$ of
second derivatives. For $L_1,L_2>0$ consider the lattice
\begin{equation}\label{eq:weyllattice}
 \mathcal L=\{(a/L_1,b/L_2,L_1x,L_2y):
       a,b\in\Z,\ (x,y)^t\in C(a,b)^t+\Z^2\}.
\end{equation}
It has determinant one. Let $\mu$ be its first minimum in the
maximum norm. For $R\ge1$ one has
\begin{equation}\label{eq:weylpack}
              \#(\mathcal L\cap[-R,R]^4)\ll R^4(1+\mu^{-2}).
\end{equation}
Indeed the standard symplectic pairing is integral on
$\mathcal L$, since $C$ is symmetric and the two scalings are
reciprocal. Divide the box into $O(R^4)$ cubes of side $1/10$.
Differences within a cube pair to an integer of absolute value
less than one. Thus their span is isotropic and has dimension at
most two.
Packing in this space gives \eqref{eq:weylpack}.

For a smooth function $\Psi$ on $\R^2$ put
\[
 \|\Psi\|_*=\max_{|\alpha|\le6}
      \sup_{x\in\R^2}(1+\|x\|)^{10}|\partial^\alpha \Psi(x)|.
\]
If $\|\Psi\|_*<\infty$, then uniformly in $\theta_1,\theta_2\in\R$ we have
\begin{equation}\label{eq:quadraticbound}
 \left|\sum_{l\in\Z^2}
 \Psi\left(\frac{l_1+\theta_1}{L_1},\frac{l_2+\theta_2}{L_2}\right)
 \eM(\mathcal P(l))\right|^2
 \ll L_1 L_2\|\Psi\|_*^2(1+\mu^{-2}).
\end{equation}
Indeed, open the square using difference $(a,b)$. The phase
in $l$ is linear with coefficient $C(a,b)^t$, apart from a
constant. Write $h=(a/L_1,b/L_2)$. The product
$\Psi(x+h)\overline{\Psi(x)}$ and its derivatives through order six
have $L^1$ norms $\ll\|\Psi\|_*^2(1+\|h\|)^{-6}$, since at least
one argument has length $\ge\|h\|/2$ and the remaining fourth
power of decay is integrable. Poisson summation in $l$ and
six integrations by parts in a largest frequency coordinate
therefore bound the square by
\[
 \ll L_1 L_2\|\Psi\|_*^2
           \sum_{z\in\mathcal L}(1+\|z\|_\infty)^{-6}.
\]
The translations contribute only factors of absolute value one.
Dyadic summation using \eqref{eq:weylpack} proves the claim.

For \eqref{eq:quad-direct} let $\mu$ be the minimum just defined.
Put $\Delta=\max(1,\sigma_2^\eta)$ and on a dyadic interval
$K_0<|k|\le2K_0$ take
\begin{align}
 K_{\rm nat}&=\frac{n^2 V^3 W}{Y m^3g_2^4 F}\asymp\frac{M_y}{Y_1},
 & P_0&=\frac{Y\sqrt Z\,m n^2 F}{V^2 W},\label{eq:KP}\\
 \rho&=\frac{K_0}{\Delta K_{\rm nat}},& U_y&=\max(1,\rho).\nonumber
\end{align}
The weight in the last two variables of \eqref{eq:M} has
$\|\cdot\|_*\ll_N\Delta^6 U_y^{-N}$. Indeed for $\rho\ge1$,
integrating by parts $N$ times costs $\Delta^{N+6}$ by
Lemma~\ref{lem:cubic} and saves $(\rho\Delta)^N$.
For $\rho<1$ use the derivative bound directly.
Use \eqref{eq:quadraticbound} with translations $s_0/n,r_0/n$.
Since $n\le g_2\le2n$, we have
\[
 \frac{Y_1}{M_y}n^2\sqrt{L_1L_2}
      \asymp\frac{Y\sqrt Z F}{m^2nq^2 t}\asymp P_0 .
\]
It follows that
\begin{equation}\label{eq:directbound}
 |\mathcal M(k)|\ll_N \tau(n^2)P_0\Delta^6 U_y^{-N}(1+\mu^{-1}).
\end{equation}

\subsection{The map to the paired cubics}

For a vector in \eqref{eq:weyllattice} put $u=Dx$ and $v'=Jy$.
By \eqref{eq:quad-direct} these are integers satisfying
\begin{align}
 u&\equiv 2ca/q^2\bmod B,&
 u&\equiv -cb/t^2\bmod J,\nonumber\\
 Bv'&\equiv -ca/t^2+2cq^2b/t^4\bmod J .\label{eq:hesscong}
\end{align}
Put $w'=(-ca-t^2Bv')/q^2$. The last congruence, with
$J=q^2A$, gives integrality and $w'\equiv-2cb/t^2\equiv2u\bmod A$.
The first gives $2w'\equiv-u\bmod B$. Hence the vector
\begin{equation}\label{eq:map}
 (G_1,G_2,H_3,H_4)=
 \left(q_s v',\ t_s\frac{t^2u+cb}{J},\
       t_s\frac{2u-w'}A,\ q_s\frac{2w'+u}B\right)
\end{equation}
is integral. The last two entries determine $u,w'$ by a
system of determinant five after rescaling. The first gives $v'$,
and we recover $a,b$ from $w'$ and the second entry since $c\ne0$.
Thus the map is injective.
Using $q=q_sA$, $t=t_sB$ and $F=q_st_s$, we have the identities
\begin{align}
 q^3H_3-2q^2tH_4-5t^3G_1&=-5F(q^2w'+t^2Bv')=5cFa,\nonumber\\
 -5q^3G_2+2qt^2 H_3+t^3H_4&=-5F(t^2u+cb)+5Ft^2u=-5cFb .
 \label{eq:pairedimage}
\end{align}
In particular, if $h\mid c$ and $(h,10qt)=1$, the image is
in $\Gamma_{h,q/t}$ of Appendix~\ref{cubics}.

On a vector of norm at most $R$ we have $|a|\le R L_1$,
$|b|\le R L_2$, $|u|\le RD/L_1$ and $|v'|\le RJ/L_2$.
Since $|c|\ll\Delta U_y m^2 n^2D/Y$ by \eqref{eq:KP},
$t^2 L_1\ll q^2 L_2$
and $m^2n^2L_1^2\asymp q^2Y$, we obtain
\[
 |w'|\ll R\Delta U_y D/L_1 .
\]
Thus the entries of \eqref{eq:map} are bounded respectively by
$O(R\Delta U_y mn)$ times
\[
 \frac{q^2\sqrt Y}{Z},\qquad \frac{qtZ}{Y^{3/2}},\qquad
 \frac{qt}{\sqrt Y},\qquad \frac{q^2}{\sqrt Y}.
\]
For the second entry use $t_sD/J=t$ and
$t^3/(q\sqrt Y)\ll qt Z/Y^{3/2}$ by \eqref{eq:scaledwidths}.
Let $B_*$ be the maximum of the four entries of
\begin{equation}\label{eq:fourwidth}
 \frac{n}{m g_2^2}
 \left(\frac{V^2\sqrt Y}{Z},\frac{VW Z}{Y^{3/2}},
                  \frac{VW}{\sqrt Y},\frac{V^2}{\sqrt Y}\right).
\end{equation}
Applying the injection to a shortest vector gives
\begin{equation}\label{eq:shortmap}
 \mu^{-1}\ll\frac{\Delta U_y B_*}{\sqrt h\,\lambda(h,q/t)}.
\end{equation}

\subsection{Summing over the two lengths}

We record the following consequence for use also in
Section~\ref{sec:bulk}.

\begin{lemma}\label{lem:csblock}
To each triple $(q,t,k)$ attach an integer $h\asymp H$,
$H\ge1$, with $(h,10qt)=(q,t)=1$. Suppose \eqref{eq:shortmap}
holds with fixed $\Delta,U_y,B_*$ and that there are $O(1)$
values of $k$ per $(q,t,h)$. Write $q=\alpha u,t=\beta v$
with $\alpha,\beta$ fixed positive integers and $u,v$ positive
integers in dyadic intervals with left endpoints $U_1,U_2$.
Then for $W_0=U_1U_2$,
\begin{equation}\label{eq:csblock}
 \sum_{q,t,k}\mu^{-1}
 \ll \Delta U_y B_* \big(W_0\sqrt H+\sqrt{W_0}\,H\big).
\end{equation}
\end{lemma}
\begin{proof}
There are $O(W_0 H)$ triples. For fixed $h,\xi$ there are
$O(1+W_0/H)$ with $q/t\equiv\xi\bmod h$. Indeed the primitive
pairs $u,v$ have a prescribed quotient modulo $h$, since
$\alpha,\beta$ are units there. Their distinct slopes lie in
an interval of length at most $2U_1/U_2$ and differ by at least
$h/(4U_2^2)$. By Cauchy--Schwarz and \eqref{invbound},
\[
 \sum_{q,t,k}\mu^{-1}
 \ll \frac{\Delta U_y B_*}{\sqrt H}
 \left(W_0 H(1+W_0/H)
       \sum_{h\asymp H,\,\xi}\lambda(h,\xi)^{-2}\right)^{1/2}.
\]
Here $h$ is prime to $10$ and $\xi$ runs over units modulo $h$.
The last sum is $O(H^2)$, giving \eqref{eq:csblock}.
\end{proof}

Fix a finite set $\mathcal S$ containing the primes of $10g_2$.
Write $|k|=D_* h$, with $D_*$ the part supported on primes of
$10qt$. Let $A_2,B_2$ be the parts of $A,B$ supported on
the union of $\mathcal S$ and the primes of $D_*$. Put $T_*=A_2B_2$.
Outside $\mathcal S$, a prime divides $D_*$ precisely when it
divides $T_*$, and then divides just one of $A_2,B_2$.
Indeed $(A,B)=1$ and $q_st_s$ is supported on $\mathcal S$.

Fix $A_2,B_2,D_*$. Since $h\mid c$, $(h,10qt)=1$ and
$k=\pm D_* h$, apply Lemma~\ref{lem:csblock} with
\[
 u=A/A_2,\quad v=B/B_2,\qquad
 W_0=W_1W_2/T_*,\qquad H=2K_0/D_* .
\]
Nonempty ranges have $H\ge1$. By \eqref{eq:directbound} with $N=12$
the contribution is
\begin{equation}\label{eq:diagblock}
 \ll \tau(n^2)\Delta^6 U_y^{-12} P_0 W_0 H
 \left(1+\Delta U_y B_*\left(\frac1{\sqrt H}+
                                  \frac1{\sqrt{W_0}}\right)\right).
\end{equation}

To check the powers, put $i=\sigma_1^{-1}$, $j=\sigma_2^{-1}$,
$Q=X^{1/4}$, $u_0=Y/Q^2$, $v_0=Z/Q^2$. Thus
$\theta=\sqrt{u_0v_0}$, $V=8Q u_0\sqrt{v_0}\,i$ and
$W=8Q v_0\sqrt{u_0}\,j$. Substitution gives
\begin{align}
 P_0&=\frac{m n^2 F}{512\theta^3i^2j},&
 W_0&\asymp\frac{Q^2\theta^3ij}{m^2n^2 F T_*},
 \nonumber\\
 H&\asymp\frac{\rho\Delta Q^2\theta^5 i^3j}{m^3n^2 F D_*},&
 B_*&\ll\frac{Q i^2}{m n}.\label{eq:scales}
\end{align}
For the last bound the entries of \eqref{eq:fourwidth} are
$64Qn/(mg_2^2)$ times
\[
 u_0^{5/2}i^2,\quad v_0^{5/2}ij,\quad
 u_0v_0^{3/2}ij,\quad u_0^{3/2}v_0i^2,
\]
and $u_0,v_0\ll1$, $j\le2\sqrt2\,i$. In the fixed region the
constants may depend on $R$. In particular
\[
 P_0 W_0 H\asymp
 \frac{X\theta^5 i^2 j\,\rho\Delta}{m^4 n^2 F T_* D_*}.
\]
For the two remaining terms in \eqref{eq:diagblock},
\eqref{eq:scales} gives
\begin{align*}
 P_0W_0H\,\frac{B_*}{\sqrt H}
 &\ll \frac{X\theta^{5/2}i^{5/2}j^{1/2}(\rho\Delta)^{1/2}}
 {m^{7/2}n^2\sqrt F\,T_*\sqrt{D_*}},\\
 P_0W_0H\,\frac{B_*}{\sqrt{W_0}}
 &\ll \frac{X\theta^{7/2}i^{7/2}j^{1/2}\rho\Delta}
 {m^4n^2\sqrt F\,\sqrt{T_*}D_*}.
\end{align*}
Thus both bounds retain the factor $X\theta^2=YZ$ for all
relative sizes of $Y,Z$. Since
$\Delta^8 j^{1/2}=j^{1/2-8\eta}\le j^{2/5}$, \eqref{eq:diagblock} gives
\begin{equation}\label{eq:summable}
 \ll \frac{YZ i^2 j^{2/5}\tau(n^2)}{m^3n^2\sqrt F}\,
 \min(\rho^{1/2},\rho^{-10})
 \left(\frac1{T_*\sqrt{D_*}}+\frac1{\sqrt{T_*} D_*}\right).
\end{equation}

Sum first over dyadic $K_0$, a geometric sum in both directions.
By \eqref{eq:powersum}, summing over $D_*,A_2,B_2$ costs
$O(C^{|\mathcal S|})$, even with the weight $(T_*D_*)^{1/10}$.
Taking $\mathcal S$ to consist of the primes of $10g_2$ and
summing over types by \eqref{eq:costtypes} proves the first
assertion of Lemma~\ref{lem:nonzero}.

For the second assertion add the primes through $P$ to $\mathcal S$.
If either smooth part exceeds $R_0$, then $FT_*>R_0$. Since
$F\le n^2\le G^2$, the weight saves a factor $O_G(R_0^{-1/10})$.
For \eqref{eq:zero} take $D_*=1$. Fixing $A_2,B_2$ leaves
$O(W_1W_2/T_*)$ pairs by counting multiples, so the same weighted
summation applies. This proves Lemma~\ref{lem:nonzero}.

\section{The joining theorem}\label{app:join}

We prove a two-prime version of Pagano's joining theorem
\cite[Theorem~E.24]{P}. For the correlations in Appendix~\ref{app:equid}
it suffices to know the first marginal. We impose no distributional
hypothesis on the second.

\subsection{The two-prime action}

Let $p,q$ be distinct primes congruent to $1\bmod 8$,
$S=\{\infty,p,q\}$, $\Q_S=\R\times\Q_p\times\Q_q$ and
$\Z_S=\Z[1/pq]$. Take $G_1=\SL_2$, $G_2=\Sp_4$, the latter
with the standard pairing of the first two coordinates with the
last two. Put
\[
 X_i=\Gamma_i\backslash G_i(\Q_S),\qquad Y=X_1\times X_2 ,
\]
where $\Gamma_i$ are congruence subgroups of $G_i(\Z_S)$.
Take the product over $S$ of the metaplectic double covers of
$\Sp_4$ with their genuine Weil representations \cite{Weil,Rao},
and divide by the sign tuples of product $+1$. The resulting cover
has kernel $\{1,\zeta\}$. We assume that the cover splits over
$\Gamma_2$. Fix such a splitting and let $\wt X_2$ be the left
quotient by its image. Lemma~\ref{lem:weil-split} constructs
the splitting for the group used in Appendix~\ref{app:equid}.
Write $m_1$ for Haar probability on $X_1$.

For $v=p,q$ act by right translation by the element
\[
 a_v=\big(\diag(v^{-1},v),\ \diag(v^{-5},v^{-1},v^5,v)\big),
\]
embedded at all places of $S$. In the second coordinate lift the
dilations as in \eqref{eq:weil-actions} with
$D_v=\diag(v^{-5},v^{-1})$, of determinant $v^{-6}$.
Their commutator lies in the kernel and acts trivially in the
Weil representation, so they commute.
Write $A=\langle a_p,a_q\rangle$ on either space. A function on
$\wt X_2$ is called genuine if it changes sign under $\zeta$.

\begin{thm}\label{joining}
Let $\nu$ be an $A$-invariant, $A$-ergodic probability on
$X_1\times\wt X_2$ with marginals $m_1,\nu_2$. Then
$\nu=m_1\times\nu_2$ or $\nu$ is invariant under $(1,\zeta)$.
\end{thm}

\begin{cor}\label{corr}
For any $A$-invariant probability $\nu$ with marginals $m_1,\nu_2$,
any bounded measurable $E$ on $X_1$, and any genuine
Borel function $\Theta$ integrable for $\nu_2$, one has
\[
 \int E(x_1)\Theta(x_2)\,d\nu
        =\int E\,dm_1\int\Theta\,d\nu_2 .
\]
\end{cor}
\begin{proof}
Every positive power of $a_v$ acts ergodically on $(X_1,m_1)$.
Indeed, conjugation contracts each of the two root groups at $v$
in one time direction. By the Mautner argument an invariant $L^2$
function is therefore fixed by the group $\SL_2(\Q_v)$ they generate.
It lifts to a function of the other two factors invariant under
the projection of $\Gamma_1$. This projection is dense. For $v=p$,
both elementary groups in $\Gamma_1$ contain the parameters
$N\Z_S$ for some $N$ prime to $pq$. To approximate any point of
$\R\times\Q_q$, first match the second coordinate modulo $q^b$
and then adjust the first by $Nq^b\Z[1/p]$. Similarly for $v=q$.
Continuity of translations in $L^1_{\rm loc}$ now gives constancy.

By ergodicity of $m_1$, almost every ergodic component of $\nu$
projects to $m_1$. The theorem gives the identity on each such
component, since in the second case both integrals involving
$\Theta$ vanish. Integrating over components proves the corollary.
\end{proof}

\subsection{The entropy carried by the first coordinate}\label{entropy}

Write $\mu$ for the projection of $\nu$ in Theorem~\ref{joining}
to $Y$. It is $A$-ergodic. Let $\cF$ be the first-coordinate
$\sigma$-algebra on $(Y,\mu)$ and put
\[
            \cD=\bigvee_{b\ge1}\inv(a_q^b),
\]
where $\inv$ denotes the invariant $\sigma$-algebra modulo
null sets. The $A$-invariant factors $\cF,\cD$ are independent.
Indeed, the conditional expectation on $\cF$ of any bounded
$a_q^b$-invariant function is constant by ergodicity on $X_1$.
These functions are dense in $L^2(\cD)$ as $b$ runs through factorials.

We shall obtain both unipotent symmetries at $p$. The action
at $q$ allows us to keep the expansion at the real place bounded.
Choose $\sigma=\pm1$, put $t_p=a_p^\sigma$, $t_q=a_q^{-\sigma}$,
and let $T$ be right translation by $a=t_p^n t_q^m$, where
\[
           |n\log p-m\log q|\le1,\qquad 2n\log p>130.
\]
Such positive integers exist by rational approximation.
For $v=p,q$ let $W_v$ be the product of the unipotent radicals
in $\SL_2(\Q_v)$ and $\Sp_4(\Q_v)$ contracted by $a$, i.e.,
$a^{-j}wa^j\to1$ for $w\in W_v$ as $j\to\infty$. Write
\[
 K_{v,0}=W_v(\Z_v),\qquad K_{v,i}=t_v^{-i}K_{v,0}t_v^i
 \quad(i\in\Z).
\]
Let $\xi^{(v)}_i$ be the partition of $Y$ into right $K_{v,i}$-orbits,
and $\xi_{i,j}$ the partition into right $K_{p,i}K_{q,j}$-orbits.
These actions are free, since a rational lattice element with trivial
real component is the identity. We identify an orbit partition
with the pullback of the Borel $\sigma$-algebra of its quotient,
completed modulo $\mu$. Compactness gives standard Borel quotients
and Borel sections. All factors admit countably generated models
modulo null sets by separability of $L^2(\mu)$. Under the image
partition $T\xi$ a label $f$ for $\xi$ becomes $f\circ T^{-1}$.

For a refinement $\xi'$ of $\xi$ of bounded finite index, use a
finite measurable partition $\gamma$ to label the subatoms within
each atom. For any further factor $\mathcal E$, set
$H_\mu(\xi'\mid\xi\vee\mathcal E)=H_\mu(\gamma\mid\xi\vee\mathcal E)$.
Any two such labels determine each other given $\xi$. More generally,
when the conditioning factor contains $\xi$, we compute the entropy
of $\xi'$ using the same label. Thus all entropies below are those
of finite partitions, with natural logarithms.

Let $\rho_{i,j}$ denote the partition pulled back from $X_1$
by taking orbits of the first projection of $K_{p,i}K_{q,j}$.
Put
\[
 K=K_{p,0}K_{q,0},\qquad K_j=a^{-j}Ka^j,\qquad
 \zeta_j=T^j\xi_{0,0}=\xi_{nj,mj}.
\]
Here conjugation by $t_v$ normalizes the groups at the other prime.
For an $A$-invariant factor $\mathcal E$ write
\[
       B(\mathcal E)=H_\mu(\zeta_1\mid\zeta_0\vee\mathcal E).
\]
We shall prove that
\begin{equation}\label{eq:strict}
           B(\cD)-B(\cD\vee\cF)>2m\log q.
\end{equation}
Our purpose is to show that the orbit at $p$ and the invariant
data $\cD$ at $q$ cannot determine the first coordinate. If they
did, only the $q^{2m}$ new first-coordinate cosets at $q$ could
contribute to this difference, giving at most $2m\log q$.

\subsubsection{Comparison of finite partitions}

Label $\zeta_1$ within $\zeta_0$ by $\gamma$, and $\rho_{n,m}$
within $\rho_{0,0}$ by $\beta$ on the first space. Choose a Borel
origin on each larger orbit and number the cosets $uK_1$ in $K$
and their analogues on $X_1$. Thus the labels are constant on
whole smaller orbits. Include $\beta$ in $\gamma$, since $\beta$
is constant on each $\zeta_1$-orbit. Putting
$\alpha^{(N)}=\bigvee_{j=0}^{N-1}T^j\alpha$, we have by induction
$\zeta_0\vee\gamma^{(N)}=\zeta_N$ and
$\rho_{0,0}\vee\beta^{(N)}=\rho_{nN,mN}$. Thus the chain rule gives
\[
 H_\mu(\gamma^{(N)}\mid\zeta_0\vee\mathcal E)=NB(\mathcal E).
\]
On $X_1$ the $p^{2nN}q^{2mN}$ cosets in the second refinement
have equal conditional Haar probability. By independence,
\[
 H_\mu(\beta^{(N)}\mid\cD)=H_\mu(\beta^{(N)})
 \ge H_\mu(\beta^{(N)}\mid\rho_{0,0})
 =N(2n\log p+2m\log q).
\]
The remaining term in the chain rule for
$H_\mu(\gamma^{(N)}\mid\cD)$ is
$H_\mu(\gamma^{(N)}\mid\cD\vee\beta^{(N)})$. Since
$\beta^{(N)}$ is $\cF$-measurable, further conditioning on
$\zeta_0\vee\cF$ gives
\begin{equation}\label{eq:codinglow}
 \frac1N H_\mu(\gamma^{(N)}\mid\cD)
       \ge 2n\log p+2m\log q+B(\cD\vee\cF).
\end{equation}

For the reverse estimate we record a real coordinate and successive
cosets at the finite places. By martingale convergence choose a
finite $\zeta_0$-measurable partition $\eta$ with
\[
 H_\mu(\gamma\mid\eta\vee\cD)\le B(\cD)+\eps.
\]
Take its labels constant on whole $K$-orbits. For $0<\tau<1/4$,
Lusin's theorem gives a compact set $C$ of measure $>1-\tau$
on which $\gamma,\eta$ are continuous. There is an identity
neighborhood $\U$ such that whenever $x,x'=xbkb'\in C$,
$b,b'\in\U$ and $k\in K$, the $\eta$ labels agree and equal
$\gamma$ labels imply $k\in K_1$. Otherwise as $\U$ shrinks,
compactness and closedness of $K\setminus K_1$ give a
counterexample with $x'=xk$, contrary to the choice of labels
and freeness.

By local product decomposition, cover $C$ by finitely many charts
$x=z_i g u c$, with $z_i$ fixed, $g$ in a bounded real neighborhood,
$u\in K$ and $c$ near the identity in the opposite parabolics at
the finite places. Conjugation by $a^j$ keeps $c$ uniformly small
for $j\ge0$, since it contracts the opposite radicals and fixes the
diagonal tori. Choose the chart measurably. Record its index and
the cell of $g$ in a subdivision of diameter $c_0e^{-10N}$ in a
left-invariant metric from a weight basis. The real dimension is
$13$, so $O(e^{130N})$ cells suffice, at entropy cost $130N+O(1)$.
Since the absolute adjoint weights are at most $10$ and
$|n\log p-m\log q|\le1$, conjugation by $a^j$ is $e^{10j}$-Lipschitz.

Record also the digits of $u$, digit $D_j$ numbering $uK_j$ within
$uK_{j-1}$. Outside $C$ use dummy chart data and fixed digits.
For two points of $C$ sharing chart, cell and first $j$ digits,
$0\le j<N$, the displacement on the right after applying $T^{-j}$
has real and finite parts
\[
 a^jg^{-1}g'a^{-j},\qquad
 (a^jc^{-1}a^{-j})k(a^jc'a^{-j}),\qquad
 k=a^j(u^{-1}u')a^{-j}\in K .
\]
Taking $c_0$ and the neighborhoods for $c$ sufficiently small,
this displacement has the form $bkb'$ with $b,b'\in\U$.

At step $j$, $0\le j<N$, record the pair
$R_j=(D_{j+1},\gamma_j)$ consisting of the next digit and
the $\gamma$ label at $T^{-j}x$. Let $P_j$ be the factor
generated by $\cD$, the chart and cell, and $R_0,\ldots,R_{j-1}$.
On $G_j=\{x:x,T^{-j}x\in C\}$, the preceding data determine
$\eta_j=\eta(T^{-j}x)$, and together with $\gamma_j$ they
determine $D_{j+1}$. Indeed equal $\gamma_j$ labels force
$k\in K_1$, hence $u^{-1}u'\in K_{j+1}$. With $\mu_j$ the
normalized restriction to $G_j$ we get
\[
 \mu(G_j)H_{\mu_j}(R_j\mid P_j)
 \le\mu(G_j)H_{\mu_j}(\gamma_j\mid\eta_j\vee\cD)
 \le H_\mu(\gamma\mid\eta\vee\cD).
\]
For the last inequality condition additionally on $\ind_{G_j}$,
drop the nonnegative term from its complement and use invariance.
Since $\mu(G_j^c)\le2\tau$, first recording this indicator costs
at most the binary entropy $h_2(2\tau)$. Hence
\[
 H_\mu(R_j\mid P_j)\le B(\cD)+\eps+h_2(2\tau)
                 +2\tau\log\big([K:K_1]\,|\gamma|\big),
\]
where $|\gamma|$ counts the labels. The $R_j$ record all of
$\gamma^{(N)}$. Adding the cost of the chart and cell by the chain
rule, dividing by $N$ and letting $N\to\infty$ and then
$\tau,\eps\to0$ gives
\[
 \limsup_{N\to\infty}\frac1N H_\mu(\gamma^{(N)}\mid\cD)
                  \le130+B(\cD).
\]
Comparing with \eqref{eq:codinglow} gives
\[
 B(\cD)-B(\cD\vee\cF)\ge 2m\log q+(2n\log p-130)>2m\log q,
\]
as asserted in \eqref{eq:strict}.

\subsubsection{The contribution at one prime}

We claim that, modulo null sets,
\begin{equation}\label{eq:notcontained}
              \cF\not\subseteq\xi^{(p)}_0\vee\cD.
\end{equation}
Suppose otherwise. Label $\rho_{i,0}$ and $\rho_{i,j}$ relative to
$\rho_{0,0}$. For $i,j\ge0$ we have
\[
 H_\mu(\rho_{i,0}\mid\xi_{0,j}\vee\cD)
 =H_\mu(\rho_{i,j}\mid\xi_{0,j}\vee\cD)
 =H_\mu(\rho_{i,0}\mid\zeta_0\vee\cD).
\]
On a $\xi_{0,j}$-orbit the first $q$-coset at depth $j$ is fixed,
so by freeness the two labels distinguish the same $p$-cosets.
For the second equality, translation by $t_q^{-j}$ carries
$\rho_{i,j}$ to $\rho_{i,0}$ and $\xi_{0,j}$ to $\zeta_0$.
It also carries the reference partition $\rho_{0,0}$ to
$\rho_{0,-j}$. Since $\rho_{0,-j}\subseteq\rho_{0,0}\subseteq\zeta_0$
as factors, either reference gives the same conditional entropy.
As $j\to\infty$,
$\xi_{0,j}\uparrow\xi^{(p)}_0$, so the left side tends to zero by
our supposition and martingale convergence applied to the fixed
label for $\rho_{i,0}$. Here and below, compactness identifies
the intersection of the decreasing orbits. The successive quotient
maps separate the limiting orbits and hence generate the Borel
structure of their quotient.

Let $\lambda_j$ be the partition on the first space by the
first projection of $K_{q,j}$ alone, pulled back to $Y$.
We have just shown
\[
 \lambda_0=\bigvee_{i\ge0}\rho_{i,0}\subseteq\zeta_0\vee\cD.
\]
Since $T\lambda_j=\lambda_{j+m}$, also
$\lambda_m\subseteq\zeta_1\vee\cD$. Thus the entropies
$c_r=H_\mu(\lambda_{mr}\mid\zeta_0\vee\cD)$ are finite for
$r\ge0$, by labeling relative to $\lambda_0$. For $r\ge1$
the chain rule gives
\[
\begin{aligned}
 B(\cD)-H_\mu(\zeta_1\mid\zeta_0\vee\cD\vee\lambda_{mr})
 &=c_r-H_\mu(\lambda_{mr}\mid\zeta_1\vee\cD)\\
 &=c_r-c_{r-1}\le 2m\log q.
\end{aligned}
\]
Indeed, translation by $T^{-1}$ carries $\lambda_{mr}$ to
$\lambda_{m(r-1)}$, $\zeta_1$ to $\zeta_0$ and the reference
partition $\lambda_0$ to $\lambda_{-m}$. Since
$\lambda_{-m}\subseteq\lambda_0\subseteq\zeta_0\vee\cD$,
we may again label relative to $\lambda_0$, giving $c_{r-1}$.
Finally, $\lambda_{mr}$ adds only $q^{2m}$ labels within
$\lambda_{m(r-1)}$.
Letting $r\to\infty$ contradicts \eqref{eq:strict}, since
$\lambda_{mr}\uparrow\cF$.
This proves \eqref{eq:notcontained} for each choice of sign.

\subsection{From conditional probabilities to a symmetry}

Fix $v=p$ and either choice of $\sigma$, and write
$W=W_v$, $C_i=K_{v,i}$ and $t=t_v$. The $C_i$ decrease to the
identity and their union over all integers is $W$. Put
\[
 U_1^+(s)=I+sE_{12},\quad U_1^-(s)=I+sE_{21},\quad
 U_2^+(s)=I+sE_{24},\quad U_2^-(s)=I+sE_{42}
\]
in $\SL_2$ and $\Sp_4$, respectively. The latter groups act on
the second symplectic pair. We use the sign of $\sigma$, so the
indicated groups lie in $W$.

\begin{prop}\label{root}
For some $c\in\Q_v$ the measure $\mu$ is invariant under
\[
        \big(U_1^\pm(s),U_2^\pm(cs)\big),\qquad s\in\Q_v ,
\]
acting at $v$ alone.
\end{prop}

\subsubsection{Conditional probabilities on compact orbits}

Disintegrate $\mu$ over the $C_i$-orbits. Write $m_x^i$ for the
conditional probability on $xC_i$ expressed in coordinates
$u\mapsto xu$ with origin $x$. Freeness gives unique coordinates.
Using a Borel section, take the same probability on the orbit
for every origin. Thus if $x'=xw$ with $w\in C_i$, then
\[
              m_{x'}^i=(L_{w^{-1}})_*m_x^i ,
\]
where $L$ denotes left translation. For $i\le j$ the normalized
restriction of $m_x^i$ to $C_j$ equals $m_x^j$ for almost all $x$.
This is disintegration over a finite refinement and the denominator
is positive almost everywhere. All such relations may be imposed
simultaneously on an $A$-invariant conull set.

The map $x\mapsto m_x^i$ is $\cD$-measurable. Indeed, put
$\tau(w)=a_q^{-1}wa_q$. Since $\tau$ preserves $C_i$, equivariance
of disintegration gives, almost everywhere,
\[
 m_{xa_q}^i=\tau_*m_x^i,\qquad
 m_{xa_q^b}^i(B)=m_x^i(B)\quad\text{if }\tau^b B=B .
\]
For each compact open $B\subset C_i$ such a $b>0$ exists.
Indeed, conjugation by $t^i$ carries $B$ to a union of finitely
many residue classes in $C_0$, and $a_q$ has unit diagonal
entries at $v$. The power $b$ may depend on $B$. This is why
we took the join of the invariant factors of all powers of $a_q$.
Countably many such $B$ determine the probability.

For a typical $x$ define a closed subgroup $J_x$ of $W$ by
\[
 J_x\cap C_i=\{w\in C_i:(L_w)_*m_x^j=m_x^j
                                     \text{ for all }j\le i\}.
\]
Normalized restriction gives agreement on overlaps. Each
right-hand side is a closed subgroup of $C_i$, so $J_x$ is
closed since the $C_i$ are open and cover $W$. For a nonempty
compact set $B\subset C_i$ we have
\[
 J_x\cap B\ne\varnothing\quad\Longleftrightarrow\quad
 \min_{w\in B}\sum_{j\le i}2^{j-i}
       d_j\big((L_w)_*m_x^j,m_x^j\big)=0,
\]
where $d_j\le1$ metrizes weak convergence on probabilities on $C_j$.
The sum is continuous in $w$ by uniform convergence. Its minimum
is measurable in $x$, being the infimum over a fixed countable
dense subset of $B$.
By equivariance and the fact that $A$ translates the filtration,
\begin{equation}\label{equiv}
                    J_{xa}=a^{-1}J_xa\qquad(a\in A)
\end{equation}
almost everywhere.

Draw two conditionally independent points $x,x'$ given
$\xi^{(v)}_0\vee\cD$, using a countably generated model of
this factor and regular conditional probabilities on $Y$.
By \eqref{eq:notcontained} some first-coordinate event has positive
conditional variance, so the first coordinates differ with positive
probability. But almost surely $x'=xw$ for $w\in C_0$ and
$m_x^j=m_{x'}^j$ for all $j$ by $\cD$-measurability. Changing
origin for $j\le0$ gives $w\in J_x$. Thus $J_x$ has nontrivial
first projection on a set of positive measure.

\subsubsection{Extracting the common root group}

On the Lie algebra of $W$ the eigenvalues of $\Ad(t^{-1})$
are $v^2,v^4,v^6,v^{10}$. Indeed the second factor has weights
given by the difference, sum and doubles of $5,1$, and the
first adds a second copy of weight $2$.

For almost all $x$ there are integers $n_i\to\infty$ such that
\[
       w_i\in J_{xt^{-n_i}},\quad w_i\to w
                       \quad\Longrightarrow\quad w\in J_x .
\]
Indeed enumerate a basis of compact open balls in $W$. By
recurrence under $t^{-1}$ we may arrange that $J_{xt^{-n_i}}$
meets precisely the same balls as $J_x$ among the first $i$.
Now use closedness.

For $Z\in\log J_x$ write $Z_d$ for its component of weight $d$.
We claim that $\exp(\Q_v Z_d)\subset J_x$ for every $d$. Here
exponential and logarithm are finite polynomials. First take the
largest weight occurring in $Z$. For $b\in\Q_v$ and $i$ large,
$v^{dn_i}b\in\Z_v$, so integer powers and closedness give
$\exp(v^{dn_i}bZ)\in J_x$. Conjugating by $t^{n_i}$ gives elements
of $J_{xt^{-n_i}}$ by \eqref{equiv}. Their logarithms
$\sum_e b v^{(d-e)n_i}Z_e$ tend to $bZ_d$, proving the claim
for the top component. Now descend through the weights. Assuming
the claim for all larger weights of every logarithm, cancel
these components in increasing order by multiplying on the right
by the exponential of the negative of the current component.
Brackets add weights, so earlier cancellations and all weights
at most $d$ are unaffected. The top component argument now applies.

Let $V$ be the weight-$2$ plane. Its two directions commute, so
$V\cap\log J_x$ is a linear subspace by the preceding argument.
To test whether it meets a compact ball $B$ in $V$, apply the
minimum criterion above to $\exp(B)$, which lies in some $C_i$.
A countable basis of such balls determines the subspace measurably.
Since $A$ acts by scalars on $V$, \eqref{equiv} and ergodicity
make this subspace constant almost surely. Only weight $2$ has
a nonzero first projection. Hence the positive probability of a
nontrivial first projection of $J_x$ shows that the subspace contains
$Z=(E_1^\pm,cE_2^\pm)$ for some $c\in\Q_v$, where $E_i^\pm$ generate
$U_i^\pm$. Thus $\exp(\Q_v Z)\subset J_x$ almost surely.

Finally we pass from left invariance in these coordinates to
right invariance of $\mu$ (compare \cite[Lemma~E.16(ii), Step~3]{P}).
Fix $u\in\exp(\Q_v Z)$ and choose $C_i$ containing $u$. On a typical
$C_i$-orbit let $m$ be the coordinate probability for a fixed origin
and $J$ its left stabilizer in $C_i$. At $m$-almost every new origin
$z$ the stabilizer $z^{-1}Jz$ contains $u$. With $dj$ Haar
probability on $J$ we obtain
\[
 \int f(zu)\,dm(z)
   =\iint f(jzu)\,dj\,dm(z)
   =\iint f(jz)\,dj\,dm(z)
   =\int f(z)\,dm(z).
\]
The middle equality uses right invariance of $dj$ under $zuz^{-1}$.
Integrating over the orbits proves Proposition~\ref{root}.

\subsection{The metaplectic involution}

Applying Proposition~\ref{root} in both directions at $p$ gives
invariance of $\mu$ under
\[
 X_+(s)=(U_1^+(s),U_2^+(cs)),\qquad
 X_-(s)=(U_1^-(s),U_2^-(ds)),\qquad s\in\Q_p ,
\]
for some $c,d\in\Q_p$. If $cd=1$, the two groups generate the
graph of the homomorphism from $\SL_2(\Q_p)$ to $\Sp_4(\Q_p)$
acting trivially on the first symplectic pair and by
$g\mapsto\diag(c,1)g\diag(c,1)^{-1}$ on the second.

Suppose $cd\ne1$. In the closed stabilizer of $\mu$, let
$|r|_p\to\infty$ in $X_+(r)X_-(-s/r^2)X_+(-r)$. On the two
active pairs the matrices are
\[
 \begin{pmatrix}1-s/r&s\\-s/r^2&1+s/r\end{pmatrix},
 \qquad
 \begin{pmatrix}1-cds/r&c^2ds\\-ds/r^2&1+cds/r\end{pmatrix}.
\]
Multiplying the limit by $X_+(-cds)$ gives
$(U_1^+((1-cd)s),1)$, hence the full pure first root group.

We pass to the double cover as in \cite[Lemma~E.14]{P}.
The probability $\nu^+=(\nu+(1,\zeta)_*\nu)/2$ is the uniform
lift of $\mu$. Each additive root group preserving $\mu$ lifts
canonically to a group preserving $\nu^+$. Indeed, its preimage
is abelian since commutation defines a character in each variable
with values in $\{\pm1\}$ and the additive group is divisible.
Squaring either lift at half the parameter gives a continuous
splitting, unique by the same divisibility. By uniqueness, each
of our lifted groups is contracted in one time direction of $a_p$.
The density $d\nu/d\nu^+$ is bounded and $A$-fixed in $L^2(\nu^+)$.
The Mautner argument therefore gives invariance of $\nu$ under
each such lift, in particular under the two additive lifts
$\widehat X_+$ and $\widehat X_-$. Strong continuity follows by
approximation by continuous functions of compact support.

In the pure first case conjugate by an element of the generated
linear group projecting to the Weyl matrix on the first factor.
This gives the opposite pure root group. Lifting both as above,
$\nu$ is invariant under the full first $\SL_2(\Q_p)$. So are
almost all conditional measures on $X_1$ given the second coordinate,
by disintegration for a countable dense subgroup and continuity.
Their average $m_1$ is ergodic under this group by the proof of
Corollary~\ref{corr}. Thus almost every conditional measure is
$m_1$, giving independence.

In the graph case we compute the central sign as in
\cite[Lemma~E.14(v)]{P}. Write
$R(s)=\widehat X_+(s/c)$ and $L(t)=\widehat X_-(ct)$.
On the second symplectic pair these are the standard upper and
lower lifts. Their first projections are the corresponding elementary
matrices conjugated by $\diag(c^{-1},1)$.
Put
\[
 w(s)=L(s)R(-1/s)L(s),\qquad h(s)=w(s)w(-1).
\]
In each linear projection $h(s)$ has diagonal entries $s^{-1},s$
on the active pair, as is seen by multiplying the matrices.

By \eqref{eq:weil-actions}, on the second variable $L(t)$ acts by
$M_tf(x)=\psi_p(tx^2/2)f(x)$ and $R(t)$ by
$\mathcal F_p^{-1}M_{-t}\mathcal F_p$. The first variable is fixed.
The conductor of $\psi_p$ is $\Z_p$, of measure one. Thus
$\phi=\ind_{\Z_p}$ is its own Fourier transform, and both lifts
fix $\phi$ for $t\in\Z_p$ since $p$ is odd. Hence $w(s)$ fixes
$\phi$ for every unit $s$. For $u\in\Z_p^\times$ we obtain
\[
 (h(pu)\phi)(0)=\int_{\Z_p}\psi_p(z^2/(2pu))\,dz
             =\frac1p\sum_{z\bmod p}\psi_p(z^2/(2pu))=:C(u).
\]
If $b$ is a nonsquare unit, then $C(b)=-C(1)$ by separating
squares and nonsquares. Also $|C(1)|^2=1/p$, by the substitution
$(z,z')\mapsto(z-z',z+z')$ in the double sum.
Thus $h(p)h(b)$ and $h(pb)$ act differently on $\phi$, though
they have the same linear projection. Their quotient is
therefore $(1,\zeta)$. This proves
Theorem~\ref{joining}.\hfill$\square$

\section{Proof of the quintic equidistribution estimate}\label{app:equid}

We prove Theorem~\ref{thm:PG}. The realization on homogeneous spaces,
the use of Dickson polynomials and the reduction to a correlation
are due to Pagano \cite{P}. Write $M_0$ for the modulus $N$ in
that theorem. The auxiliary modulus $M$ below will be a multiple
of $M_0$ chosen in Section~\ref{reduction}. As before,
$\eM_k(x)=\exp(2\pi i x/k)$.

\subsection{The first marginal}\label{first}

We count the matrices of \cite[Proposition~E.11, Steps~1 and~3]{P}.
An upper bound suffices, so we may discard both primitivity
conditions on their columns.

Let $20\mid M$, $(d,M)=1$ and $N_2=8M^2$, with $M,d$ positive.
Choose distinct primes $p,q\equiv1\bmod dN_2$, and use the
notation of Appendix~\ref{app:join}. Let $\Gamma_1$ consist of
the matrices in $\SL_2(\Z_S)$ congruent to the identity modulo
$N_2$ and to a lower unipotent matrix modulo $d$. For a fixed
unit class $\kappa\bmod M$ put
\[
 \mathcal K_d(H)=\{H\le k<2H:k\equiv\kappa\bmod M,\quad
              d\mid k,\quad (k,pq)=1\},\qquad
 Z_{d,H}=\sum_{k\in\mathcal K_d(H)}\varphi(k).
\]
We have $Z_{d,H}\asymp_{d,M,p,q}H^2$, as in
\cite[Lemma~C.33(iii)]{P}. Indeed, on each allowed class modulo
$dMpq$ the factors of $\varphi(k)/k$ at primes of $dMpq$ are fixed.
Expand the remaining product as
$\sum_{l\mid k,\ (l,dMpq)=1}\mu_{\rm Mob}(l)/l$. Summing $k$ in
progressions gives a positive main term proportional to
$H^2\prod_{\ell\nmid dMpq}(1-\ell^{-2})$ and error
$O_{d,M,p,q}(H\log H)$.

For $k\in\mathcal K_d(H)$ and $\xi\in(\Z/k\Z)^\times$ choose
an integer lift $\wt\xi\equiv0\bmod 10N_2$, possible since
$(k,10N_2)=1$. Define $z_{k,\xi}\in X_1$ by
\begin{equation}\label{slpoint}
 g_\infty=k^{-1/2}\begin{pmatrix}k&0\\-\wt\xi&1\end{pmatrix},
 \qquad
 g_v=\begin{pmatrix}1&0\\-\wt\xi/k&1\end{pmatrix}
                  \quad(v=p,q).
\end{equation}
Since $(k,pq)=1$, we have $\Z_S/k\Z_S=\Z/k\Z$. Adding
$10N_2kz$ to the lift for $z\in\Z_S$ multiplies the matrices on the
left by the lower unipotent with entry $-10N_2z$ in $\Gamma_1$.

\begin{prop}\label{marginal}
The uniform probabilities on the $Z_{d,H}$ points \eqref{slpoint},
counted with multiplicities, tend to $m_1$.
\end{prop}
\begin{proof}
Right translation by $a_v$ sends $z_{k,\xi}$ to $z_{k,v^{-2}\xi}$.
Indeed, moving the diagonal to the left replaces the lift by
$v^{-2}\wt\xi\in10N_2\Z_S$, and the diagonal belongs to $\Gamma_1$
since $v\equiv1\bmod dN_2$. Thus these probabilities are $A$-invariant.

For $b\ge0$ put $Q=N_2(pq)^b$ and pass to the quotient by
the principal compact subgroups of depth $b$ at $p,q$, taking
the full integral groups at depth zero. The quotient is
$\Gamma_*\backslash\SL_2(\R)$, where $\Gamma_*$ consists of
the matrices in $\SL_2(\Z)$ congruent to the identity modulo
$Q$ and lower unipotent modulo $d$. Indeed, $\Gamma_1$ projects
densely to the two finite factors, since its two elementary
unipotent subgroups contain the parameters $dN_2\Z_S$, dense in
$\Q_p\times\Q_q$ by the Chinese remainder theorem. Intersecting
with the indicated compact groups gives $\Gamma_*$.

At depth zero the inverse lattice is $k^{-1/2}L_{k,\xi}$, where
\[
 L_{k,\xi}=\{(r,t)\in\Z^2:t\equiv\xi r\bmod k\}.
\]
For later use, the number of quadruples $(k,\xi,r,t)$ with
$H\le k<2H$, $\xi$ a unit, $(r,t)\in L_{k,\xi}$,
$0<|r|,|t|\le R\sqrt H$ and $(r,k)=g$ is
\begin{equation}\label{eq:slope-count}
 \ll \frac Hg\left(\frac{R\sqrt H}g\right)^2g
       =\frac{R^2H^2}{g^2}.
\end{equation}
Indeed $g$ divides $k,r,t$ and $r\xi\equiv t\bmod k$ has
at most $g$ solutions. A nonzero vector of maximum norm
$<\delta<1$ in $k^{-1/2}L_{k,\xi}$ has both coordinates
nonzero since $\xi$ is a unit. Taking $R=\sqrt2\,\delta$ and
summing over $g$ gives an exceptional proportion $O(\delta^2)$.
Mahler's criterion gives tightness, since the real congruence
cover is finite and projection by a compact group is proper.

Fix $b$ and take $\wt\xi\equiv0\bmod 10N_2(pq)^b$ in
\eqref{slpoint}, so the finite components lie in the compact
groups by which we quotient. Put $G=\SL_2(\R)$. For
$0\le F\in C_c(\Gamma_*\backslash G)$ write
$F(\Gamma_*g)=\sum_{\gamma\in\Gamma_*}f(\gamma g)$ with
$0\le f\in C_c(G)$, by a partition of unity on finitely many
injective charts. In the resulting sum the integral matrices
\[
 B=\gamma\begin{pmatrix}k&0\\-\wt\xi&1\end{pmatrix}
 \quad\text{have row lattice}\quad
 \{(x,y)\in\Z^2:x+\xi y\equiv0\bmod k\}.
\]
They are distinct, since the determinant recovers $k$, the row
lattice recovers $\xi\bmod k$, and then $\gamma$ is determined.
Retain only $H\le\det B<2H$ and the three congruences
$B_{12}\equiv B_{21}\equiv0$, $B_{22}\equiv1\bmod Q$.
Leaving $B_{11}$ free avoids fixing $k$ modulo $N_2$.
Dividing the enlarged sum of $f(B/\sqrt{\det B})$ by $H^2$
gives a Riemann sum with limit
\[
 \frac1{Q^3}\int_{1\le\det X<2} f(X/\sqrt{\det X})\,dX
             =\frac c{Q^3}\int_G f(g)\,dg .
\]
Indeed the grid for $B/\sqrt H$ has cell volume $Q^3/H^2$, the
integrand has bounded support and the two determinant level sets
are null. The equality follows by left invariance, with $c$
absolute if $dg$ gives $\SL_2(\Z)$ covolume one.

Writing $m_*$ for Haar probability on the quotient, we have
\[
 \int_G f\,dg=[\SL_2(\Z):\Gamma_*]\int F\,dm_*,
 \qquad [\SL_2(\Z):\Gamma_*]\le|\SL_2(\Z/dQ\Z)|\le(dQ)^3 .
\]
Thus every limit is bounded by a constant times Haar measure,
uniformly in $b$, since $Z_{d,H}\asymp H^2$. Averaging continuous
compactly supported tests over the shrinking compact groups gives
the same domination on $X_1$. The density is $A$-invariant, hence
constant by the proof of Corollary~\ref{corr}.
\end{proof}

\subsection{A uniform second moment}\label{moment}

To allow simultaneous dilation of the argument and the phase, fix
positive integers $k,L,a,b$ with $(k,10Lab)=1$. Let
$a_0\in(\Z/L\Z)^2$, $\xi\in(\Z/k\Z)^\times$ and $\alpha=a/b$. Put
\[
 B_z=\begin{pmatrix}z^5&-z^3/4\\-z^3/4&z/20\end{pmatrix},
 \qquad \delta_0=\sqrt{\alpha/k}.
\]
For $\Phi\in\mathcal S(\R^2)$ put
\[
 T^{a,b}_\Phi(k,\xi)=\delta_0\sum_{w\equiv a_0\bmod L}
 \Phi(\delta_0 w)\eM_k(-\alpha w^t B_\xi w),
 \qquad T_\Phi=T^{1,1}_\Phi .
\]
All divisions in the phase are taken modulo $k$. We use the
norm $\|\Phi\|_*$ of Appendix~\ref{app:bounds}.

\begin{lemma}\label{second}
Uniformly in $a,b,L,a_0$ we have
\begin{equation}\label{eq:dilate}
 |T^{a,b}_\Phi(k,\xi)|\ll \sqrt{ab}\,\|\Phi\|_*
                 \big(1+\lambda(k,\xi^{-1})^{-1}\big).
\end{equation}
In particular,
\begin{equation}\label{msall}
 \sum_{\substack{H\le k<2H\\(k,10L)=1}}
        \sum_{\xi\in(\Z/k\Z)^\times}|T_\Phi(k,\xi)|^2
 \ll H^2\|\Phi\|_*^2 .
\end{equation}
\end{lemma}
\begin{proof}
Following \cite[Theorem~C.31]{P}, expand the class indicator as
\[
 \ind_{w\equiv a_0\bmod L}
 =L^{-2}\sum_{\tau\in(\Z/L\Z)^2}\eM_L\big(\tau^t(w-a_0)\big).
\]
Each character changes only the affine part of the phase. Take
a symmetric integral lift $A$ of $\alpha B_\xi\bmod k$ and apply
\eqref{eq:quadraticbound} with quadratic part $-w^tAw/k$ and
$L_1=L_2=\delta_0^{-1}$. Multiplying by $\delta_0$ and averaging
gives $|T^{a,b}_\Phi|\ll\|\Phi\|_*(1+\mu^{-1})$, where $\mu$ is
the first minimum in the maximum norm of
\begin{equation}\label{eq:theta-lattice}
 \left\{\left(\delta_0 z,\frac{r}{k\delta_0}\right):
 z,r\in\Z^2,\quad r\equiv 2\alpha B_\xi z\bmod k\right\}.
\end{equation}
Here we have changed the signs of the last two coordinates of
\eqref{eq:weyllattice}, which preserves the maximum norm.
For $u,s\in\Z^2$ direct substitution gives
\begin{equation}\label{injection}
 s\equiv2B_\xi u\bmod k
 \quad\Longrightarrow\quad
 (-2u_1,-2s_1,20s_2,u_2)\in\Gamma_{k,\xi^{-1}}.
\end{equation}
Indeed the two cubics at $\xi^{-1}$ become
$20s_2\xi^{-3}-2u_2\xi^{-2}+10u_1$ and
$10s_1\xi^{-3}+40s_2\xi^{-1}+u_2$, both zero modulo $k$.
Take $u=az$ and $s=br$. Then \eqref{injection} gives an
injective map, and $a/\delta_0=bk\delta_0=\sqrt{abk}$.
Thus $\lambda(k,\xi^{-1})\le20\sqrt{ab}\,\mu$, proving
\eqref{eq:dilate}. For $a=b=1$ we square and sum, using
\eqref{invbound} at scales $H$ and $2H$. This gives \eqref{msall}.
\end{proof}

\subsection{Reduction to a correlation}\label{reduction}

Take $M$ as in Section~\ref{first}, $W\in C_c^\infty(\R_{>0}^2)$ and
$\Phi\in\mathcal S(\R^2)$. Fix $(r_0,t_0)$ and
$a_0=(h_0,\lambda_0)^t$ modulo $M$. For $(k,M)=1$ and
$\xi\in(\Z/k\Z)^\times$ write $\wt\Theta(k,\xi)=T_\Phi(k,\xi)$
with $L=M$ and class $a_0$, so the phase is $\eM_k(-\cQ_\xi(h,\lambda))$.
For $d\mid k$ let $N_k^{(d)}(\xi;W)$ be the sum of
$W(r/\sqrt k,t/\sqrt k)$ over positive pairs in $L_{k,\xi}$
primitive in that lattice, congruent to $(r_0,t_0)\bmod M$
and satisfying $d\mid r$.

\begin{prop}\label{reduce}
To prove \eqref{eq:key} it suffices to show that
\begin{equation}\label{target}
 \sum_{k\in\mathcal K_d(H)}\ \sum_{\xi\in(\Z/k\Z)^\times}
 N_k^{(d)}(\xi;W)\wt\Theta(k,\xi)=o(H^2)
\end{equation}
for all fixed data as above, every $d\ge1$ prime to $M$,
every unit class $\kappa\bmod M$ and all sufficiently large
distinct primes $p,q\equiv1\bmod dN_2$.
\end{prop}

\begin{proof}
We adapt the reductions of \cite[Lemmas~C.32--C.33]{P},
using rational dilations of primitive slopes to handle $c_x$.

\emph{Removing the multipliers.}
We can assume $c_x>0$ by complex conjugation, since
$\cQ_{-\xi}=-\cQ_\xi$ and the weight may also be conjugated.
Take $B$ to be the product of the positive denominators of
$c_h,c_\lambda$. Put $A_h=B^5c_h$, $A_\lambda=Bc_\lambda$
and write $c_x/B^2=a/b$ in lowest terms. Then
\[
 \cQ_{c_x t/r}(c_hh,c_\lambda\lambda)
 =\cQ_{at/(br)}(A_hh,A_\lambda\lambda).
\]
All of $a,b,A_h,A_\lambda$ are nonzero integers supported on
the primes of $M_0$, hence units modulo $k$.

Replace $(r,t)$ by the positive primitive representative $(R,T)$
of $(br,at)$. This bijection of positive primitive pairs has inverse
\[
 (r,t)=(aR/g,bT/g),\qquad g=\gcd(aR,bT)=\gcd(aR,bT,ab),
\]
since $g$ divides $abR,abT$. Then $T/R=at/(br)$ and
$(rt,k)=1$ if and only if $(RT,k)=1$. Replace $(h,\lambda)$
by $(A_hh,A_\lambda\lambda)$ and take $M=ab|A_h A_\lambda|M_0$,
with the same prime divisors as $M_0$. Split the new pairs and
$k$ into classes modulo $M$, keeping $k$ a unit. Each class fixes
$g$, decides divisibility by $A_h,A_\lambda$ in the respective
coordinates and determines the original residues modulo $M_0$.
The inverse substitutions rescale the first four arguments of
$\Psi$ by $a/g,b/g,1/A_h,1/A_\lambda$, preserving its support
and decay conditions. We may therefore take $c_x=c_h=c_\lambda=1$.

\emph{Separating the weight.}
Return to the names $r,t,h,\lambda$. For $k\equiv\kappa\bmod M$
let $N_k(\xi;W)$ count the positive vectors in $L_{k,\xi}$ in
the prescribed classes with $(r,t)=(rt,k)=1$, weighted by
$W(r/\sqrt k,t/\sqrt k)$. Each determines $\xi=t/r\bmod k$.
Writing $t=\wt\xi r+km$, the coprimalities become $(r,k)=1$ and
$(r,m)=1$. The latter is primitivity in $L_{k,\xi}$ by the basis
$(1,\wt\xi),(0,k)$. Since $k^{-1/2}L_{k,\xi}$ is unimodular, the
number of primitive vectors in the support is bounded in terms
of that support by the row count in Lemma~\ref{lem:sieve}.

Write $H^{-1/2}\Psi(u)=k^{-1/2}\Psi_1(u)$, where
$\Psi_1(u)=\sqrt{u_5}\Psi(u)$ for $u_5>0$, extended by zero, and
$u_5=k/H$. The partial Fourier transform $\Phi_\nu(u_3,u_4)$ of
$\Psi_1$ in $u_1,u_2,u_5$ at $\nu\in\R^3$ is jointly Schwartz.
In particular $\|\Phi_\nu\|_*\ll_A(1+\|\nu\|)^{-A}$ for every $A>0$.
By Fourier inversion,
\[
 \Psi_1(u)=\int_{\R^3} W_\nu(u_1,u_2)\Phi_\nu(u_3,u_4)
                                      G_\nu(u_5)\,d\nu ,
\]
where $W_\nu,G_\nu$ are $\eM_1(\nu_1u_1+\nu_2u_2),\eM_1(\nu_3u_5)$
times fixed smooth cutoffs of compact support in the positive
quadrant and half-line, equal to one on the corresponding
projections of the support. Rapid decay permits interchange with
the sums for fixed $H$. Suppressing $\nu$, we obtain
\[
 \sum_{H\le k<2H}G(k/H)a(k),\qquad
 a(k)=\sum_{\xi\in(\Z/k\Z)^\times}N_k(\xi;W)\wt\Theta(k,\xi),
\]
where $a(k)=0$ outside the prescribed class. By the primitive count,
Cauchy--Schwarz and \eqref{msall}, the absolute value of the sum
over $k$ is $\ll H^2\|\Phi_\nu\|_*$ uniformly in $\nu$. Thus
dominated convergence applies after division by $H^2$.
For each fixed product it suffices to prove
$\sum_{H\le k<2H}a(k)=o(H^2)$. Indeed summing the dyadic
intervals below $y$ gives $\sum_{k<y}a(k)=o(y^2)$, and partial
summation restores $G(k/H)$.

\emph{Sieving by small primes.}
For $T\ge2$ put $P_T=\prod_{\ell\le T}\ell$, over primes.
Impose $(r,k)=1$ just at these primes. Inclusion--exclusion
replaces $N_k(\xi;W)$ by
\[
 \sum_{d\mid(k,P_T)}\mu_{\rm Mob}(d)N_k^{(d)}(\xi;W).
\]
The difference is bounded by $O_W(1)$ and vanishes unless
there is a pair in the support with $g=(r,k)>T$.
By \eqref{eq:slope-count} the number of such $(k,\xi)$ is
$\ll_W H^2\sum_{g>T}g^{-2}\ll_W H^2/T$. Cauchy--Schwarz and
\eqref{msall} thus bound the error in the sum by
$O_{W,\Phi,M}(H^2/\sqrt T)$.

Each contributing $d\mid P_T$ satisfies $(d,M)=1$. Removing
$k$ divisible by $p$ or $q$ discards $O(H^2(p^{-1}+q^{-1}))$
pairs $(k,\xi)$. By the same bounds the cost in the correlation
is $O_{W,\Phi,M}(H^2(p^{-1}+q^{-1})^{1/2})$.
The remaining sum is \eqref{target}. Take $H\to\infty$ first,
then let $p,q$ grow in the stated progression, possible by
Dirichlet's theorem. This proves the required vanishing for
each fixed $d$, and letting $T\to\infty$ completes the proof.
\end{proof}

\subsection{The mean of the theta sum}\label{meansec}

Pagano observed that the phase is a Dickson polynomial in
$\xi$ \cite[Proposition~C.34]{P}. We sum exactly at the primes
where this polynomial permutes the residue field. The resulting
dilations are precisely those allowed in Lemma~\ref{second}.

\begin{prop}\label{mean}
As $H\to\infty$,
\[
 \sum_{k\in\mathcal K_d(H)}
 \left|\sum_{\xi\in(\Z/k\Z)^\times}\wt\Theta(k,\xi)\right|
 \ll_{M,\Phi} H^2(\log H)^{-1/3}.
\]
\end{prop}

\begin{proof}
Write $k=Dj$, where $D$ is the product of the primes
$\ell\equiv\pm2\bmod5$ dividing $k$
exactly once. Thus $(D,j)=1$. At such a prime, if
$w=(h,\lambda)^t$ is nonzero modulo $\ell$, the polynomial
$\cQ_\xi(w)$ permutes $\F_\ell$ and fixes zero. This is clear
when $\ell\mid h$. Otherwise, writing $c=\lambda/(10h)$, we have
\[
 \cQ_\xi(w)=h^2(\xi^5-5c\xi^3+5c^2\xi)=h^2(y^5+z^5),
\]
where $y,z$ are the roots of $T^2-\xi T+c$ in $\F_{\ell^2}$. Their fifth
powers are determined as an unordered pair by their sum and
product. Since $(5,\ell^2-1)=1$, these determine $y,z$ and
hence $\xi$. This proves the assertion.

For fixed $w$, sum first over the components of $\xi$ modulo
$D$. Each local character has full order. The resulting factor is
\[
 \prod_{\ell\mid D}(\ell\,\ind_{\ell\mid w}-1)
          =\sum_{ab=D}\mu_{\rm Mob}(b)\,a\,\ind_{a\mid w},
\]
where divisibility refers to both coordinates. Put $w=au$.
Modulo $j$ the multiplier of the quadratic form becomes
$a^2/D=a/b$, and $a/\sqrt k=\sqrt{a/(bj)}$. Consequently
\[
 \sum_{\xi\in(\Z/k\Z)^\times}\wt\Theta(k,\xi)
 =\sum_{ab=D}\mu_{\rm Mob}(b)\sum_{\xi\in(\Z/j\Z)^\times}
                                   T^{a,b}_\Phi(j,\xi),
\]
where the right side uses $L=M$ and the class $a^{-1}a_0\bmod M$.
Modulo one there is a single class.

Let $F(j)$ indicate that no prime $\ell\equiv\pm2\bmod5$
divides $j$ exactly once. For $X\ge2$ put $s=1+1/\log X$.
By \eqref{eq:multbound},
\[
 \sum_{j\le X} F(j)
 \ll\frac X{\log X}\sum_{m\le X}\frac{F(m)}m
 \ll\frac X{\log X}\big(\zeta(s)L(s,\chi_5)\big)^{1/2}
 \ll\frac X{\sqrt{\log X}} .
\]
Indeed the harmonic sum is bounded by $e\sum_m F(m)m^{-s}$.
In the logarithms of the Euler products the prime terms agree
away from five and the remaining terms are absolutely summable.
The quadratic character $\chi_5$ modulo five has bounded partial sums.

Fix $ab=D$ and put $X=2H/D>1$. There are
$O(X^2/\sqrt{\log(2X)})$ pairs $(j,\xi)$ with $j\le X$,
$(j,MD)=1$, $F(j)=1$ and $\xi$ a unit modulo $j$. For $t\ge10$,
the number with $\lambda(j,\xi^{-1})^{-1}>t$ is
\[
                    \ll X^{3/2}/t+X^2/t^3 .
\]
Indeed on $Y/2<j\le Y$ a vector of length at most $\sqrt Y/t$
exists. Apply \eqref{eq:mincount} with $\Lambda\ll1$ and sum
over these intervals, since inversion permutes the units.
The count vanishes for $t>\sqrt X$. Integrating from
$T=12(\log(2X))^{1/6}$ and using the pair count below $T$ gives
\[
 \sum_{j,\xi}\big(1+\lambda(j,\xi^{-1})^{-1}\big)
 \ll \frac{TX^2}{\sqrt{\log(2X)}}+X^{3/2}\log(2X)+X^2T^{-2}
 \ll X^2(\log(2X))^{-1/3}.
\]
By \eqref{eq:dilate} each factorization thus contributes
$O_\Phi(\sqrt D\,X^2(\log(2X))^{-1/3})$.
For $D\le\sqrt H$ use $\log(2X)\gg\log H$ and the convergence
of $\sum_D\tau(D)D^{-3/2}$. For $D>\sqrt H$ the contribution
after division by $H^2$ is
$\ll\sum_{D>\sqrt H}\tau(D)D^{-3/2}\le H^{-1/8}\zeta(5/4)^2$.
\end{proof}

\subsection{The arithmetic points on the double cover}\label{sec:weil}

We realize $\wt\Theta(k,\xi)$ as in \cite[\S\S E.4--E.5]{P}, using
Poisson summation to fix the signs of the lifts. Put $L=M$ and take
$\Gamma_2$ to be the principal subgroup of level $N_2=8L^2$ in
$\Sp_4(\Z_S)$.

\subsubsection{The lattice functionals}

Write
\[
 n_-(B)=\begin{pmatrix}I&0\\ B&I\end{pmatrix},\qquad
 n_+(B)=\begin{pmatrix}I&B\\ 0&I\end{pmatrix},\qquad
 m(D)=\diag(D,D^{-t}),
\]
where $B$ is symmetric and $D$ is invertible. Take the character
$\psi$ of $\mathbb A_\Q/\Q$ with $\psi_\infty(x)=\eM_1(x)$ and
finite local conductors $\Z_\ell$. Use self-dual measures and
Fourier kernels $\psi_v(-y^tx)$. We use the local Weil
representation $\omega_v$ on $\mathcal S(\Q_v^2)$ in the
polarization where $n_-$ acts by multiplication. Its formulas
for the unipotent lifts and for $\det D$ a square are
\begin{equation}\label{eq:weil-actions}
\begin{aligned}
 \omega_v(\wt n_-(B))f(x)&=\psi_v(x^tBx/2)f(x),\\
 \omega_v(\wt n_+(B))&=\mathcal F_v^{-1}
       \omega_v(\wt n_-(-B))\mathcal F_v,\\
 \omega_v(\wt m(D))f(x)&=|\det D|_v^{-1/2}f(D^{-1}x).
\end{aligned}
\end{equation}
Here $\mathcal F_v$ is Fourier transformation. These are the
Schr\"odinger formulas of \cite[Ch.~I]{Weil} and
\cite[Lemma~3.2, Definition~5.2 and Theorems~5.3 and~A.4]{Rao}.
In the latter row convention take $g^{-t}=JgJ^{-1}$ and
$\psi_v^{-1}$, where $J$ is the symplectic Weyl matrix. Thus
$n_-(B)$ becomes $n_+(-B)$ and $m(D)$ acts on the row variable
by $D^{-t}$. The normalized Weil index of a square is one.
The last formula specifies the lift, as the central involution
acts by $-1$.

Write $\omega_S=\bigotimes_{v\in S}\omega_v$. For every class
$a\in(\Z/L\Z)^2$ define
\[
 \mathcal L_a(f)=
 \sum_{\substack{w\in\Z_S^2\\w\equiv a\bmod L\Z_S^2}} f(w),
 \qquad f\in\mathcal S(\Q_S^2).
\]
This equals the sum over $\Q^2$ of the adelic function
$f\otimes\bigotimes_{\ell\notin S} F_{\ell,a}$, where
$F_{\ell,a}=\ind_{a+L\Z_\ell^2}$. Here $L$ is prime to $pq$.

\begin{lemma}\label{lem:weil-split}
Each $\gamma\in\Gamma_2$ has a unique lift $s(\gamma)$ preserving
all the $\mathcal L_a$. These lifts give a splitting. They include
$\wt n_{-,S}(C)$ for $C\in N_2\Sym_2(\Z_S)$ and
$\wt m_S(D_v)$ for $D_v=\diag(v^{-5},v^{-1})$, $v=p,q$.
The subscript $S$ places the indicated lift at every place of $S$.
\end{lemma}

\begin{proof}
We recall why the $n_\pm$ generate $\Sp_4$ over $\Q$ and over
each $\Z_\ell$. In a symplectic matrix
$\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$
the first two columns have rank two, also over the residue field
in the local case. Their two minors on symplectic pairs of rows
sum to zero by isotropy. Thus one can choose independent rows
from distinct pairs, since if one pair is independent so is the
other. Signed interchanges within pairs, products of elementary
upper and lower unipotents, therefore make $A$ invertible. Now use
\[
 \begin{pmatrix}A&B\\ C&D\end{pmatrix}
 =n_-(CA^{-1})\,m(A)\,n_+(A^{-1}B),
\]
where both parameters are symmetric by the symplectic equations.
Every invertible $A$ is a product of invertible symmetric
matrices by elimination, since multiplying a shear by the
interchange matrix makes it symmetric. For symmetric invertible
$T$, the product $w(T)=n_+(T)n_-(-T^{-1})n_+(T)$ satisfies
$w(T)w(-I)=m(T)$. This proves the generation assertion.

At each $\ell\notin S$ some lift of $\gamma$ fixes every
$F_{\ell,a}$. For $\ell\nmid 2L$ this follows by generation, since
integral $n_\pm$ fix $\ind_{\Z_\ell^2}$ by \eqref{eq:weil-actions}
and self-duality. For $\ell\mid 2L$ use the displayed factorization
of $\gamma\equiv I\bmod8L^2\Z_\ell$. Both unipotent parameters
are divisible by $8L^2$. The supports of $F_{\ell,a}$ and its
Fourier transform lie in $\Z_\ell^2$ and $L^{-1}\Z_\ell^2$,
respectively, the latter by invariance under $L\Z_\ell^2$.
Hence the two quadratic characters are trivial there. Also
$A\equiv I\bmod8L^2\Z_\ell$ preserves each class and $\det A$
is a square unit, including at two since it is $1\bmod8$.
The product of the three lifts therefore suffices.

Write $\gamma$ as a word in rational $n_\pm$ and lift each letter
canonically at every place. The operators preserve the sum over
$\Q^2$ of an adelic Schwartz function, by triviality of $\psi$ on
$\Q$ for $n_-$ and by Poisson summation and \eqref{eq:weil-actions}
for $n_+$. Outside $S$ the word acts on all $F_{\ell,a}$ by the
same sign $\eps_\ell$, since the lifts differ only by the central
involution. Almost everywhere the letters are integral and
$\ell\nmid 2L$, so $\eps_\ell=1$. Multiplying the lift at $S$ by
$\prod_{\ell\notin S}\eps_\ell$ therefore preserves every $\mathcal L_a$.
Uniqueness follows from $\mathcal L_0\ne0$ and implies
multiplicativity. The image is discrete since its projection is.

For $n_-(C)$ as in the statement the phases outside $S$ are
trivial on integral vectors, giving the claimed lift. Finally
$m(D_v)\in\Gamma_2$ since $v\equiv1\bmod dN_2$. Its determinant
on the first two coordinates is $v^{-6}$, a square, and
$\prod_{u\in S}|v^{-6}|_u=1$. The change $w\mapsto D_v^{-1}w$
permutes each congruence class in $\Z_S^2$. This verifies
the last assertion directly.
\end{proof}

\subsubsection{Evaluation and the two translations}

Use this splitting to form $\wt X_2$. Define
\[
 \Theta(s(\Gamma_2)\wt g)=
 \mathcal L_{a_0}\big(\omega_S(\wt g)
       (\Phi\otimes\ind_{\Z_p^2}\otimes\ind_{\Z_q^2})\big).
\]
Lemma~\ref{lem:weil-split} makes $\Theta$ well defined and the central
sign makes it genuine. At $p$ and $q$ a neighborhood of the
identity fixes the test vector. Indeed, in the factorization
$n_-m n_+$ above, sufficiently small unipotent parameters give
trivial phases on the compact supports of the vector and its
Fourier transform, respectively. For $A$ near $I$, $\det A$ is
a square unit and $\wt m(A)$ fixes the vector.
Thus the finite factors are locally constant in $\wt g$ and
locally restrict $w$ to a fixed lattice $p^{-b}q^{-b}\Z^2$.
At infinity the same factorization and \eqref{eq:weil-actions}
give continuity in the Schwartz seminorms. The sum therefore
converges locally uniformly and $\Theta$ is continuous.

For $k\in\mathcal K_d(H)$ and $\xi\in(\Z/k\Z)^\times$ use
the same integer lift $\wt\xi\equiv0\bmod 10N_2$ as in
\eqref{slpoint}. Put
\begin{equation}\label{eq:theta-point}
 y_{k,\xi}=s(\Gamma_2)\wt n_{-,S}(-2B_{\wt\xi}/k)
                       \wt m_\infty(\sqrt k\,I).
\end{equation}
The second lift is supported at infinity alone. Since $20B_z$ has
integral polynomial entries, changing $z\in\Z_S$ by an element of
$10N_2k\Z_S$ changes $-2B_z/k$ by an element of $N_2\Sym_2(\Z_S)$.
Thus the point is independent of the lift.

Since $20\mid\wt\xi$, the matrix $B_{\wt\xi}$ is integral.
At $p,q$ the indicators restrict $w\in\Z_S^2$ to $\Z^2$ and
the phases are trivial since $(k,pq)=1$. At infinity the summand is
\[
 k^{-1/2}\Phi(w/\sqrt k)\eM_k(-w^tB_{\wt\xi}w).
\]
The reduction of $B_{\wt\xi}$ modulo $k$ is $B_\xi$, giving
\begin{equation}\label{eq:theta-evaluation}
                  \Theta(y_{k,\xi})=\wt\Theta(k,\xi).
\end{equation}

The second component $\wt m_S(D_v)$ of $a_v$ commutes with the
real dilation by \eqref{eq:weil-actions}. Conjugating
$\wt n_{-,S}(B)$ by it on the right sends $B$ to $D_v^tBD_v$,
by uniqueness of the unipotent splitting. Since
$D_v^tB_zD_v=B_{v^{-2}z}$ and $\wt m_S(D_v)\in s(\Gamma_2)$,
\[
                       y_{k,\xi}a_v=y_{k,v^{-2}\xi}.
\]
Indeed $v^{-2}\wt\xi$ and the chosen lift of $v^{-2}\xi$ agree
modulo $k$ and both lie in $10N_2\Z_S$. Thus the uniform measure
on the pairs $(z_{k,\xi},y_{k,\xi})$, with multiplicities,
is $A$-invariant.

\subsection{The limiting correlation}\label{application}

We prove \eqref{target}. On the real quotient at depth zero in
Section~\ref{first} define
\[
 E(g)=\sum_{\substack{(r,u)\in\Z^2,\ (r,u)=1,\ d\mid r\\
            r\equiv r_0,\ u\equiv\kappa^{-1}t_0\bmod M}}
                  W\big(g^{-1}(r,u)^t\big).
\]
Here $W$ is extended by zero, and the congruences are preserved
by the real congruence group since it is the identity modulo $M$
and lower unipotent modulo $d$. The sum is locally finite,
hence continuous, and bounded by the primitive-vector count
in the proof of Lemma~\ref{lem:sieve}. Pull it back to $X_1$.
The finite components of \eqref{slpoint} are integral and
\[
   g_\infty^{-1}(r,u)^t=k^{-1/2}(r,\wt\xi r+ku)^t.
\]
The columns of $\sqrt k\,g_\infty^{-1}$ are a basis of
$L_{k,\xi}$. Since $\wt\xi r+ku\equiv\kappa u\bmod M$,
we have $E(z_{k,\xi})=N_k^{(d)}(\xi;W)$.

Let $\nu_H$ be the uniform probability on the pairs
\eqref{slpoint} and \eqref{eq:theta-point}, with multiplicities.
By \eqref{eq:theta-evaluation} the left side of \eqref{target}
divided by $Z_{d,H}$ is $\int E\Theta\,d\nu_H$.
By Proposition~\ref{marginal} the first marginals tend to $m_1$.
We check tightness of the second marginals, following
\cite[Proposition~E.11]{P}. The linear point has integral
finite components. At infinity its inverse lattice is
\[
 \frac1{\sqrt k}\{(z,r)\in\Z^2\times\Z^2:
                         r\equiv2B_\xi z\bmod k\},
\]
precisely \eqref{eq:theta-lattice} with $a=b=1$. Thus if its
first minimum is $<\delta$, then $\lambda(k,\xi^{-1})<20\delta$
by \eqref{injection}. Applying \eqref{invbound} at scales $H$
and $2H$ and using $Z_{d,H}\asymp H^2$ gives an exceptional
proportion $O(\delta^2)$.

To apply Mahler's criterion, suppose that $g_i\in\Sp_4(\R)$
have inverse lattices bounded away from the cusp. Pass to a
subsequence with $\gamma_i g_i$ convergent for
$\gamma_i\in\SL_4(\Z)$. Then
$(\gamma_i g_i)^{-t}J(\gamma_i g_i)^{-1}=\gamma_i^{-t}J\gamma_i^{-1}$
is integral and eventually constant. Hence
$\gamma_{i_0}^{-1}\gamma_i\in\Sp_4(\Z)$ for large $i$ and fixed
sufficiently large $i_0$. Passing to the finite-index real
congruence subgroup preserves compactness. Its elements preserve
the integral compact groups at $p,q$, and the double cover is
proper. This proves tightness.

The joint measures are therefore tight. Along any weakly convergent
subsequence $\nu_{H_i}\to\nu$, the limit is $A$-invariant with
first marginal $m_1$.
By \eqref{eq:theta-evaluation},
Lemma~\ref{second} and Proposition~\ref{mean},
\[
 \sup_{H\ {\rm large}}\int|\Theta|^2\,d\nu_H<\infty,\qquad
                         \int\Theta\,d\nu_H\longrightarrow0.
\]

\begin{samepage}
The limit inherits the second moment bound by truncation.
Put $\Theta_R=\Theta\min(1,R/|\Theta|)$, with value zero at zeros.
This bounded continuous function is genuine, and
$|\Theta-\Theta_R|\le|\Theta|^2/R$. Thus truncation costs $O(1/R)$
in the integrals of both $\Theta$ and $E\Theta$ for the sequence
and its limit. We conclude that $\int\Theta\,d\nu=0$ and
\[
 \lim_{i\to\infty}\int E\Theta\,d\nu_{H_i}=\int E\Theta\,d\nu
                =\int E\,dm_1\int\Theta\,d\nu=0
\]
by Corollary~\ref{corr}. Since this holds for every such limit,
\eqref{target} follows, and Proposition~\ref{reduce} proves
\eqref{eq:key}. The rate in Proposition~\ref{mean} concerns the
unweighted mean in $\xi$. The joining argument here gives
qualitative convergence for the correlation.
\end{samepage}

\newpage
\subsection*{Acknowledgments}

This work was initiated while the authors were attending a workshop on Arithmetic Statistics in December 2025 at the Lodha Mathematical Sciences Institute (LMSI); we are grateful to LMSI for its kind hospitality and for providing a wonderful environment in which to work. This work represents a human--AI collaboration between the named authors and Claude and GPT.   We are very thankful to Levent~Alp\"oge, Peter Sarnak, Christopher Skinner, and Arul Shankar for helpful conversations. We also thank the National Science Foundation for its continuing support (Grant DMS-2302590).


\begin{thebibliography}{99}
\small
\bibitem{B1} M. Bhargava,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v159-n1-p03.pdf}
{Higher composition laws I. A new view on Gauss composition, and
quadratic generalizations},
\emph{Ann. of Math.} (2) \textbf{159} (2004), 217--250.

\bibitem{BV} M. Bhargava and I. Varma,
\href{https://doi.org/10.1112/plms/pdv062}{The mean number of
$3$-torsion elements in the class groups and ideal groups of
quadratic orders}, \emph{Proc. London Math. Soc.} (3) \textbf{112}
(2016), 235--266.

\bibitem{CL} H. Cohen and H. W. Lenstra, Jr.,
Heuristics on class groups of number fields, in \emph{Number Theory}
(Noordwijkerhout, 1983), Lecture Notes in Math. \textbf{1068},
Springer, Berlin, 1984, 33--62.

\bibitem{DH} H. Davenport and H. Heilbronn,
\href{https://www.math.toronto.edu/~ila/DH2.pdf}
{On the density of discriminants of cubic fields. II},
\emph{Proc. Roy. Soc. London Ser. A} \textbf{322} (1971), 405--420.

\bibitem{P} C. Pagano,
\href{https://github.com/google-deepmind/superhuman/blob/main/cohen_lenstra/average_5_torsion.pdf}
{The average $5$-torsion in class groups of imaginary quadratic fields},
preprint, December 3, 2026, with the
\href{https://github.com/google-deepmind/superhuman/tree/main/cohen_lenstra}
{accompanying Lean formalization}. Section and page numbers refer to
this version.
\bibitem{Rao} R. Ranga Rao,
\href{https://msp.org/pjm/1993/157-2/pjm-v157-n2-p09-s.pdf}{On some explicit formulas in the theory of Weil representation},
\emph{Pacific J. Math.} \textbf{157} (1993), 335--371.
\bibitem{Weil} A. Weil,
\href{https://doi.org/10.1007/BF02391012}{Sur certains groupes
d'op\'erateurs unitaires}, \emph{Acta Math.} \textbf{111} (1964),
143--211.
\end{thebibliography}
\end{document}